\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amsthm,amssymb,mathtools,mathrsfs,bm,enumitem,booktabs,microtype}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}
\hypersetup{
 pdftitle={Diffusion Order and the Critical Ellipticity Ratio in Silvestre's Nonlocal Kinetic Krylov--Safonov Conjecture},
 pdfauthor={Kaiwen Jin}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\numberwithin{equation}{section}
\allowdisplaybreaks
\title{Diffusion Order and the Critical Ellipticity Ratio\\
in Silvestre's Nonlocal Kinetic\\
Krylov--Safonov Conjecture}
\author{Kaiwen Jin\thanks{\texttt{yui.ui.siki@gmail.com}}}
\date{January 2, 2027}
\begin{document}
\maketitle

\begin{abstract}
Silvestre's nonlocal kinetic Krylov--Safonov conjecture asks whether
velocity jumps of order $2s$, even in the increment and with measurable
uniformly elliptic rates, imply an interior H\"older estimate for
kinetic transport. For classical solutions we use pointwise suprema
of the solution and source. In every dimension $d$ and for each fixed
$0<s<1$, we prove that this estimate holds exactly when the ellipticity
ratio is below a lower semicontinuous threshold $K_d(s)>1$. The threshold is finite
for $s<(7+\sqrt{217})/28$ in dimension one and for $s<5/6$ in higher
dimensions. It is infinite for $s$ sufficiently close to one, with
an explicit interval depending only on $d$. At every failure, including
a finite threshold, bounded solutions with zero forcing retain almost
their full oscillation across arbitrarily short spatial distances.
For each dimension one coefficient shape, smooth for nonzero jump
increments, detects all failures when bounded forcing is allowed. The proof relates spatial oscillation to
concentration of kinetic jump laws. At low orders we construct this
concentration on successive lattices. Near order two an entropy bound
limits concentration enough to control occupation in time and position.
\end{abstract}

\section{Introduction}

In a kinetic equation, diffusion acts on the velocity while the position
changes by transport. Can two particles starting at the same velocity
and very close positions still be distinguished by a bounded observation
of position after one unit of time? For velocity jumps with measurable
rates, the answer depends on both the order of diffusion and the ratio
between the upper and lower bounds on the rates.

Silvestre's nonlocal kinetic Krylov--Safonov conjecture
\cite[\S8.2, Conjecture 8.2]{Sil} asks for a uniform interior
H\"older estimate under ellipticity and evenness in the jump increment.
An earlier paper \cite{Jin} gives a counterexample at $d=10^{18}$
and $s=1/200$. Here we prove that failure occurs even in one dimension,
and that in every fixed dimension sufficiently high orders give the
estimate at every finite ellipticity ratio. We give both arguments
in full.

We follow the fixed-order formulation of \cite{AIM}, allowing the
constants to depend on $s$. The list of dependencies in \cite{Sil}
omits $s$. Our counterexamples disprove both general assertions at
fixed parameters, also with essential suprema on the right. Our positive results
use pointwise bounds and a classical equation at every interior point,
with the top-time convention specified below.

\subsection{The equation and the estimate}\label{core:setup}
Throughout, $B_r$ is the open ball in $\R^d$ about zero and $d\ge1$ is an integer.
Put $p=2s\in(0,2)$ and fix $0<\lambda\le\Lambda<\infty$. Use
\[
 D=[0,1]\times B_1\times\R^d,\quad Q=(0,1]\times B_1\times B_1,\quad
 U=(1/2,1)\times B_{1/2}\times B_{1/2}.
\]
Write $z=(t,x,v)$, $T=\partial_t+v\cdot\nabla_x$, $d\mu_p(w)=|w|^{-d-p}dw$.
The multiplier $a(z,w)$ is measurable, even in $w$, and belongs to $[\lambda,\Lambda]$ at each state and each nonzero increment. We impose no symmetry interchanging the velocities. The equation on $Q$ is
\begin{equation}\label{core:eq}
 Tf=L_p^a f+h,\qquad
 L_p^a f(z)=\lim_{e\downarrow0}\int_{|w|>e}
 [f(t,x,v+w)-f(z)]a(z,w)\,d\mu_p(w).
\end{equation}
The real functions $f$ on $D$ and $h$ on $Q$ are bounded. We require $f,\partial_tf,\nabla_x f$ continuous on $Q$, using the left derivative at time one. Each truncation must be an ordinary Lebesgue integral and the radial limit must exist and give the equation at every point. No velocity derivative is assumed. No initial or lateral value is prescribed. We use pointwise suprema. Even if measurability in the equation uses completed Lebesgue measure, the auxiliary laws below will have Borel rates.

Denote by $H(d,s,\lambda,\Lambda)$ the existence of $0<\alpha<1$ and $C<\infty$, depending only on these parameters, for which every such triple $a,f,h$ satisfies
\begin{equation}\label{core:estimate}
 \sup_U |f|+\sup_{\substack{z,z'\in U\\ z\ne z'}}
 \frac{|f(z)-f(z')|}{|z-z'|^\alpha}
 \le C\left(\sup_D|f|+\sup_Q|h|\right).
\end{equation}
Distances here are Euclidean. For the version with a single prescribed multiplier the constants may depend also on that multiplier. We write $K=\Lambda/\lambda$.
When we specify the dimension separately, $H$ at $(p,\lambda,\Lambda)$ means $H(d,p/2,\lambda,\Lambda)$.
We use the same convention at $(p,1,K)$.

\subsection{Tests with position data}
The following experiment isolates the loss of spatial regularity. Evolve a function
of position alone for one unit of time and compare the values seen from two points
with zero velocity.

On a full phase space slab, a \emph{test multiplier} $c$ is continuous in $(t,x,v,w)$ for $w\ne0$, even in $w$, in the same bounds, with bounded continuous phase derivatives of all positive orders, and $c=\lambda$ for $0<|w|<\eta_c$ for some $\eta_c>0$. The phase variables are $x,v$. The constants for the derivatives and $\eta_c$ are individual to each test. Test data take values in $[0,1]$ and belong to $C_c^\infty(\R^{2d})$ in $(x,v)$ or, in the position version, to $C_c^\infty(\R^d)$ in $x$ alone. Let $W_p(r)$ be the supremum of
\[
 |u(1,0,0)-u(1,y,0)|,\qquad 0<|y|<r,
\]
over $y$, test multipliers on $[0,1]$, and solutions of $Tu=L_p^c u$ with position test data at zero. The pair of bounds is implicit. We use the bounded solution with bounded continuous phase derivatives of every order and continuous time derivative locally up to one-sided endpoints. Lemma~\ref{core:smooth} gives existence and uniqueness. Auxiliary constants in estimates can change from line to line.

\subsection{Main results}

A common dilation of the two ellipticity bounds changes the time scale.
The parameter that governs existence of a uniform estimate at a fixed order
is their ratio. We first describe what happens at the boundary of the set
of admissible ratios.

\begin{theorem}[Critical ellipticity ratio]\label{th:critical}
For each $d$ there is a lower semicontinuous function
$K_d:(0,1)\to(1,\infty]$ such that
\[
 H(d,s,\lambda,\Lambda)\quad\Longleftrightarrow\quad
 \Lambda/\lambda<K_d(s).
\]
Each triple $(s,\lambda,\Lambda)$ for which the estimate holds has a
relative neighborhood on which a single positive exponent and constant
work. Moreover $K_{d+1}(s)\le K_d(s)$.

If $K<K_d(s)$, then $W_p(r)=O(r^\alpha)$ as $r\downarrow0$ for
some $\alpha>0$. If $K\ge K_d(s)$, then $W_p(r)=1$ for every $r>0$.
In this latter case there are classical solutions $0\le f_n\le1$,
smooth in $(x,v)$, with $h_n=0$ and the same bounds $\lambda,\Lambda$,
such that
\begin{equation}\label{eq:witness}
 f_n(t_n,0,0)-f_n(t_n,y_n,0)\longrightarrow1,\qquad
 t_n\in(1/2,1),\quad 0<|y_n|<1/2,\quad y_n\to0 .
\end{equation}
\end{theorem}

Thus a finite critical ratio belongs to the failure set. Even the
existence of a common modulus of continuity in position for the test class
would imply the full estimate. The next two results show that both finite
and infinite critical ratios occur in every dimension. Define
\[
 L_d=\begin{cases}
 (7+\sqrt{217})/28,& d=1,\\
 5/6,& d\ge2,
 \end{cases}
 \qquad
 U_d=\left(1+\frac{2^{-27}}{d^2\log 2}\right)^{-1}.
\]

\begin{theorem}[Failure at large ratios]\label{th:low}
For every $d\ge1$ and $0<s<L_d$, we have $K_d(s)<\infty$.
\end{theorem}

\begin{theorem}[Regularity near order two]\label{th:high}
For every $d\ge1$ and $U_d\le s<1$, we have $K_d(s)=\infty$.
For each fixed $d$ and $0<s<1$, every exponent in
\eqref{core:estimate} for the class with $(\lambda,\Lambda)=(1,K)$
satisfies $\alpha\le C(d,s)/K$ for all sufficiently large $K$.
\end{theorem}

The interval in Theorem~\ref{th:high} is narrow, but its size is
independent of the ellipticity ratio. The exponent necessarily deteriorates
as that ratio increases. We obtain the interval from an entropy criterion
stated in Theorem~\ref{high:main}.

The multipliers in \eqref{eq:witness} may vary with $n$. There is also
a single family of multipliers, affine in $K$ and independent of $s$,
that detects every failure. Here we allow bounded forcing.

\begin{theorem}[A single coefficient shape]\label{th:shape}
For each $d$ there exists a smooth function
\[
 A_d:\mathbb R\times\mathbb R^{2d}\times
      (\mathbb R^d\setminus\{0\})\longrightarrow[0,1]
\]
even in $w$, such that for every $0<s<1$ and $1<K<\infty$
the estimate with the single multiplier
\[
                  a(t,x,v,w)=1+(K-1)A_d(t,x,v,w)
\]
holds if and only if $K<K_d(s)$. At each failing parameter there
are solutions with uniformly bounded $\sup_D|f_n|+\sup_Q|h_n|$ and
spatial gaps greater than $0.8$ at distances tending to zero in $U$,
all at a common time and at velocity zero.
\end{theorem}

No smoothness at $w=0$ is asserted. This is an existence statement about
one shape. It gives no classification of arbitrary individual coefficients.

For the order variable the conclusions are less precise. The first order
at which the critical ratio can become infinite, in the sense of an
infimum, and the supremum of the orders at which it is finite satisfy
\[
 L_d\le \inf\{s:K_d(s)=\infty\}
       \le \sup\{s:K_d(s)<\infty\}\le U_d.
\]
Both middle quantities are nondecreasing in $d$. We do not know
whether they coincide, nor do we claim sharpness of $L_d$ or $U_d$.

\subsection{Related estimates}

The distinction between the two symmetries of the kernel matters for
the energy method. In destination variables $v'=v+w$, evenness equates
the rates to $v+w$ and $v-w$ from $v$. Interchange symmetry equates the
rates from $v$ to $v'$ and back. The H\"older theorem of Imbert and
Silvestre \cite[Theorem 1.5]{IS} allows nonsymmetric kernels but
requires, among other conditions, a bound on the principal value of
the integral of the difference of these latter rates
\cite[(1.6)]{IS}. No such bound occurs in \eqref{core:eq}.

Occupation estimates provide a different way of transferring information
between regions of phase space. Hao and Zhang use such estimates in the
local second-order kinetic problem, in particular to reach a set of
large relative measure \cite[Lemma 2.14]{HZlocal}. For kinetic jump
processes they bound occupation against functions of time, position and
velocity \cite[Theorem 1.3]{HZjump}. Their assumption (1.10) controls
the deviation of the jump intensity from a directional profile near zero.
For an isotropic stable reference measure the radial weight in this
bound is $r^{-1-\beta}\,dr$ for some $\beta>0$. The range and symmetry
assumptions here impose no such control. The size of the ball on which
a test multiplier is constant, for example, can depend on the test.
The work announced in \cite[ref.~12]{HZjump} is listed there as in
preparation. Our proof of regularity uses an occupation estimate only
for functions of time and position, derived in Section~\ref{high:projection}.

\subsection{How the proofs fit together}

Suppose that no H\"older exponent works. Close points with a large
H\"older quotient need not initially have an appreciable difference in
value. Section~\ref{core:pair} uses a sequence of small exponents to
magnify the difference while making the source negligible. The two
values now approach opposite extremes of the range. Even jumps from a
point near an extreme restrict the values at other velocities. This
permits a comparison at equal times and velocities.

Section~\ref{sec:smooth} makes the comparison into a test on a fixed
time interval. A solution with a smoothly chosen multiplier follows
the two extreme values. Averaging in velocity then gives data depending
only on position that still distinguish the two starting points.
To vary the order one must compare kernels whose quotient is unbounded
near zero. Section~\ref{ratio:section} makes the comparison at a fixed
accuracy and uses the small-jump second moment at a contact point.
The resulting stability of a positive exponent, together with scaling
and inclusion of coefficient classes, proves the ratio criterion.

At low orders we construct jump laws directly. A jump can be used to
move the velocity close to a lattice while keeping its distribution
symmetric about the previous velocity. With the right timing, a sequence
of such jumps also constrains the position. The issue is how many of
these constraints survive later jumps. Section~\ref{low:start} counts
them, separates a law from a small translate, and replaces the two
history-dependent rates by a common coefficient. The control of the
overlap is quantitative because the jump rates grow with the number
of scales.

At high orders we instead bound the concentration of every admissible
truncated motion. For velocity resolution $r$ the natural position
resolution is $r^{1+p}$. Section~\ref{high:chapter} shows that a loss
of less than one unit of entropy dimension on these grids suffices.
Averaging along flights supplies the missing power in the estimate of
occupation in time and position. This yields propagation of a positive
lower bound, incompatible with the two extremes above. To control the
entropy loss near order two, we use the matrices of observed jump
increments to compare successive flights with Gaussian laws.

The common ingredients for the two constructions are in
Section~\ref{sec:tools}. For the precise conclusions,
Theorem~\ref{th:critical} follows from Propositions~\ref{ratio:joint}
and~\ref{ratio:threshold}, Corollary~\ref{ratio:tests} and
Lemma~\ref{core:lift}. Proposition~\ref{low:result} and the dimension
argument of Section~\ref{core:combine} give Theorem~\ref{th:low}.
Theorem~\ref{high:main} and Proposition~\ref{ratio:exponent} give
Theorem~\ref{th:high}. Section~\ref{shape:section} proves
Theorem~\ref{th:shape} by using oscillations in velocity to distinguish
different parameters within a single multiplier. We use natural
logarithms throughout.

\section{Integration and finite jump laws}
\label{sec:tools}
We will represent truncated operators by motions with finitely many jumps.
A mark is the velocity increment at a jump. We call the measure of jump
rates at a given time and state a row. In a construction it may initially
depend on the whole past. To produce an equation we will have to replace it
by a row depending only on time and state.

\subsection{Elementary facts about the measures}\label{core:int}
For Lebesgue integration we use \cite[Theorems 1.4.44, 1.4.49 and 1.7.15]{Tao}.
For increasing nonnegative measurable functions, the integral of the limit
is the limit of the integrals, possibly infinite. For measurable complex
functions converging almost everywhere to a measurable limit under an
integrable majorant in modulus, the integrals converge to the integral of
the limit. On a product of two $\sigma$-finite measure spaces a nonnegative
product-measurable function has measurable partial integrals and the two
iterated integrals agree with the product integral. We give some further
details on the elementary conventions in Appendix~\ref{ap:elementary}. Signed interchanges below use absolute integrability. Product Borel sets coincide with the Borel sets in our finite products by countable bases. To extend integral identities from rectangles for two finite measures, observe that the sets of equality form a class containing the whole space, closed under nested differences and countable disjoint unions. In the smallest such class containing the rectangles, first fix a rectangle and consider members whose intersection with it belongs to the class. They have the same closure properties. Then fix any member and repeat. This gives closure under intersections, hence under countable unions by disjointification. This argument applies to any generating family closed under finite intersections. For nonnegative Borel functions the extension follows by increasing simple functions. When kernels depend measurably on parameters, the same argument starting on rectangles gives measurability of partial integrals, first for kernels of bounded mass and then by exhaustion. All Euclidean weighted measures below have countable finite covers away from a possible singularity.

Write $\omega_d=d|B_1|$. Lebesgue scaling on annuli gives radial density $\omega_d r^{d-1}$, by taking differences of ball volumes. In particular, for $b>0$,
\begin{equation}\label{core:polar}
 \int_{|w|>b}d\mu_p=\omega_d b^{-p}/p,\qquad
 \int_{|w|\le b}|w|^q\,d\mu_p=\omega_d b^{q-p}/(q-p)\quad(q>p).
\end{equation}
On cones the same difference gives angular measure equal to $d$ times cone volume inside $B_1$. Applying the rectangle argument in radius and direction gives the corresponding polar formula. We write
\[
 D_w g(t,x,v)=g(t,x,v+w)+g(t,x,v-w)-2g(t,x,v).
\]
Evenness replaces each truncated increment by $\tfrac12D_wg$ under the integral. For a bounded smooth function the latter is absolutely integrable if the velocity Hessian is bounded, by Taylor's formula on segments and \eqref{core:polar}.

Here are two projection facts we will use in the construction of examples. For finite Borel measures on Euclidean space with $0\le\nu\le\mu$, there is a Borel function $b\in[0,1]$ with $\nu=b\mu$. Take the partition generated by the first $n$ members of a countable basis of open boxes and use atom mass ratios $b_n=\nu(A)/\mu(A)$, taking zero at zero denominators. For $m\ge n$ equality of the integrals on earlier atoms gives
\[
 \int (b_m-b_n)^2\,d\mu=\int b_m^2\,d\mu-\int b_n^2\,d\mu.
\]
The squared norms increase to a finite limit. A subsequence with successive squared distances at most $2^{-4k}$ has summable absolute differences in integral by Cauchy--Schwarz and therefore converges almost everywhere. Use its limit where defined and zero elsewhere. Dominated convergence and the preceding extension argument prove the assertion.

Also any Borel function into $[0,1]$ admits smooth compactly supported approximations in $L^1(\mu)$ taking values in $[0,1]$. For bounded open boxes use products of smooth steps rising just inside each endpoint, tending pointwise to the indicator. Such steps are obtained from $b(t)=\exp(-1/t)$ for $t>0$, zero otherwise, by $b(t)/(b(t)+b(1-t))$. Smoothness at zero follows by exponential decay against every power of $1/t$. Finite unions use $1-\prod(1-f_i)$, intersections use products and complements use $1-f_i$ with a cutoff on growing boxes. These operations preserve approximation by the triangle inequality and bounded convergence. Countable unions are reduced to finite ones by convergence of their indicators. The approximable sets thus include all Borel sets. Average approximations of the $n$ level sets at heights $j/n$, $1\le j\le n$, with error tending to zero, using rounding error at most $1/n$. For measures invariant under sign reversal of an increment we may average with the reflection to preserve evenness.

\subsection{Flights and compensation}\label{core:law}
Use elapsed time in a bounded interval, with piecewise constant velocity $V$ and position satisfying $X'=\pm V$ between events. For backward observations of \eqref{core:eq} the sign is negative. A finite set of labels may specify different updates, including a joint update of several paths. We allow Borel rate kernels $\pi_u(dj,dw)$ depending on time and the pre-event history, with total rate $m_u$ bounded by some $M$ for this construction. Dependence on a parameter, such as a positive lower jump cutoff, is allowed in $M$. A prescribed deterministic switch can be included in the flights.

After any history ending at time $a$, along its continuation with no further marks use survival and next-event measures
\[
 S(a,t)=\exp\!\left(-\int_a^t m_u\,du\right),\qquad
 S(a,t)\pi_t(dj,dw)\,dt .
\]
The probability of no further event is the survival to the horizon. These sum to mass one. Indeed expansion of the exponential on ordered simplexes gives $1-S(a,t)=\int_a^t S(a,u)m_u\,du$, by absolute convergence and permutation symmetry of the product of rates along this flight. Iterating yields a probability on finite ordered lists. The mass reaching at least $k$ events in length $l$ is at most $(Ml)^k/k!$ by dropping all survival factors and integrating the bounded rates in reverse order. There are no ties with fixed times. The construction gives Borel dependence on the initial state and on Borel parameters. At a deterministic intermediate time the survival factor splits multiplicatively, so the continuation uses the same rule with the past retained. For laws determined by current time and state only this gives restart from the state there. In particular, conditional integrations used at deterministic times can be read as iterated integrals over past lists and then future lists.

For any nonnegative or integrable contribution $G$ depending only on the past, the proposed time, label and mark,
\begin{equation}\label{core:compensate}
 \E\sum_{\rm events}G(u,j,w)
 =\E\int\!\int G(u,j,w)\,\pi_u(dj,dw)\,du .
\end{equation}
In the ordered integrals, distinguish the event being summed. Its later lists integrate to one. The earlier lists including survival to $u$ have precisely the law before $u$, which proves the identity. A stop includes its triggering event by using the indicator of no prior stop. Summing changes on flights and \eqref{core:compensate} on marks gives the integral of the flight derivative plus the jump operator in expectation whenever the terms are integrable. In particular this applies to bounded tests with bounded material derivative at finite total rate, and with local bounds when stopped on a compact set.

For an even marginal increment rate bounded above by $\Lambda\,d\mu_p$ we have on an interval of length $l$
\begin{equation}\label{core:tail}
 \Pp\!\left(\sup_u |V_u-V_{\rm start}|\ge b\right)\le C(d,p)\Lambda l b^{-p}.
\end{equation}
Indeed the expected number of jumps larger than $b$ is at most $\Lambda l\omega_d b^{-p}/p$. Stop the sum of the smaller jumps at first crossing of radius $b$. In its squared norm the terms twice the scalar product with the preceding sum integrate to zero by \eqref{core:compensate} and marginal evenness, and the expected sum of squares is at most $\Lambda l\omega_d b^{2-p}/(2-p)$. Divide by $b^2$. This argument also bounds the crossing probability for any symmetric subrange by its integrated second moment divided by the squared threshold. It works after a deterministic restart and with an earlier stop. The displacement relative to the starting flight is at most $l$ times the velocity supremum relative to its start. Under a change of velocity scale $r$, elapsed time scale $r^p$ and position scale $r^{1+p}$, with translation by the starting flight, the rescaled rate has the same multiplier bounds since $r^p\,d\mu_p(rw)=d\mu_p(w)$ in change-of-variables notation. The cutoff scales by $r^{-1}$, as is also seen directly in the ordered densities.

\section{From loss of an exponent to a spatial gap}\label{core:pair}
Failure of a power bound could a priori occur with oscillations tending to zero.
We first magnify a pair with a large weighted quotient. A very small exponent
keeps the oscillation on the enlarged cylinder close to the gap at this pair.
The next step uses the lower jump bound to change the two velocities and
match the observation times.

\begin{proposition}\label{core:pairprop}
If $H$ fails at the given parameters, there are Borel profiles $0\le g_n\le1$ with the interior regularity of \eqref{core:eq}, satisfying the equation on $Q$ with the same bounds, with a Borel increment row at each point and residual tending uniformly to zero. They satisfy
\[
 g_n(1,0,0)\to1,\qquad g_n(1-e_n,x'_n,v'_n)\to0,\qquad
 (e_n,x'_n,v'_n)\to(0,0,0),\quad e_n\ge0 .
\]
One may instead arrange the two observations to have the same time $t_n\in(1/2,1)$ tending to one and the same zero velocity, at positions $0$ and $y_n$ with $0<|y_n|\to0$. In this intermediate assertion the choice of rows need not be jointly measurable.
\end{proposition}

\subsection{A weighted quotient}\label{core:quotient}
Assume $H$ fails. For two triples ordered with \(t\ge t'\), put
\[
 d_p(z,z')=\max\{(t-t')^{1/p}, |v-v'|,
       |x-x'-(t-t')v|^{1/(1+p)}\}.
\]
For equal times either order gives the same number. Put
\[
 W=(1/4,1]\times B_{3/4}^2,\quad \kappa=\min(1,p),\quad
 m(z)=\min(t-1/4,3/4-|x|,3/4-|v|)^{1/\kappa}.
\]
On $U$ the margin is at least \(4^{-1/\kappa}\). On $U$ at Euclidean distances \(\Delta\le1\) we have \(d_p\le2\Delta^{1/(1+p)}\) since the position residual is at most \(3\Delta/2\). Thus any uniform weighted bound at any fixed exponent \(0<\alpha<\kappa\) with denominator \(d_p^\alpha\) on $W$ would yield a Euclidean estimate on $U$, using boundedness for larger distances. We may restrict to \(\sup_D |f|+\sup_Q|h|\le1\) by division, as zero data give the zero function.

For each solution set $f$ to zero at velocities outside the open unit ball, leaving all its tested values and derivatives unchanged. At a fixed point of $W$, when \(0<|w|<1/8\) the two velocity differences for $w$ and \(-w\) are continuous in $w$. The products of these differences with the respective multipliers are Lebesgue measurable by the assumed truncations on a countable exhaustion, after removing the radial weight. Wherever either difference is nonzero the ratio determines the common multiplier measurably by using a nonzero difference. Where both are zero choose \(\lambda\). This is an even Lebesgue measurable function. Take a Borel representative within the same bounds and evenize it, for instance by averaging with its reflection. Such a representative follows by choosing Borel sublevel sets modulo null sets at all rational thresholds, recovering the function off their common null discrepancy and clipping to the bounds. This preserves the truncated integrals on this small ball for every positive lower cutoff. For \(|w|\ge1/8\) use the constant multiplier \(\lambda\) for the altered $f$. The change in the full tail is at most
\[
             4\|f\|_{\infty,D}\Lambda \omega_d8^p/p
\]
by bounding each absolutely convergent tail separately. Define the altered right hand side on $W$ by the actual residual. Thus the source bound used for normalization can be increased by this fixed multiple of the data. No measurable joint selection among the new pointwise representatives is required.

This preliminary change preserves the values tested in the following quotient. From now on the normalized profiles have absolute value at most one and their new residual on $W$ is bounded by a parameter-dependent constant $C_*$.
Fix \(\alpha_n=\kappa/(4n)\) for \(n\ge2\). For each $n$ there is a normalized profile and a number \(\varepsilon_n>0\) such that
\begin{equation}\label{core:pair1}
A_n=\sup_{\substack{z,z'\in W,\ t\ge t'\\z\ne z'}}
 \min(m(z),m(z'))^{\alpha_n}
 \frac{|f_n(z)-f_n(z')|}{(d_p(z,z')+\varepsilon_n)^{\alpha_n}}>n .
\end{equation}
Indeed first find a pair whose unregularized quotient exceeds \(2n\), then reduce the added term. Each \(A_n\) is now finite even with no velocity modulus. Select a pair \(z_n,z_n'\) giving at least \((1-1/n)A_n\), with later point \(z_n=(t_n^0,x_n^0,v_n^0)\). Write \(m_n\) for the minimum margin, \(r_n\) for its oriented distance, \(a_n>0\) for its absolute value gap. Then
\begin{equation}\label{core:pair2}
a_n\ge (1-1/n)A_n ((r_n+\varepsilon_n)/m_n)^{\alpha_n},\qquad
 a_n\le2,\qquad r_n/m_n\longrightarrow0.
\end{equation}
For the last assertion the base is bounded by \((2/((1-1/n)A_n))^{1/\alpha_n}\). No lower bound on \(r_n/\varepsilon_n\) is needed.

Choose
\[
 L_n=\min\left(e^{1/\sqrt{\alpha_n}},(m_n/r_n)^{1/4},
                    A_n^{1/(2p)}\right),\qquad q_n=L_n r_n .
\]
Then \(L_n\to\infty,\ L_n^{\alpha_n}\to1,\ q_n L_n/m_n\to0\), and \(L_n^p/A_n\to0\). Drop initial terms so \(L_n>20\). With $n$ suppressed, change coordinates by
\begin{equation}\label{core:pair3}
Z(t,x,v)=
 (t_n^0+q^p(t-1),\
 x_n^0+q^p(t-1)v_n^0+q^{1+p}x,\
 v_n^0+qv).
\end{equation}
On the full set \([0,1]\times\overline B_1\times\overline B_L\), changes in time, position and velocity from \(z_n\) are bounded by \(C(qL)^\kappa=o(m_n^\kappa)\). The time never exceeds \(t_n^0\). Consequently the image is compactly contained in $W$ in the relative topology up to the top time, with margins at least \((1-o(1))m_n\). For all $v$, the image of $D$ is in $D$. Both old points pull back into the displayed compact set. The first gives \((1,0,0)\). The second has time in \([1-L^{-p},1]\), position of norm at most \(L^{-1-p}\), and velocity of norm at most \(1/L\), by the definition of \(r_n\).

Write \(u=f_n\circ Z\). Oriented distances are multiplied by $q$ under $Z$, directly by subtracting the drift of the later point. On the displayed set these new-coordinate distances are at most \(C L\), since both velocities are bounded by $L$ and time differences by one. Therefore the oscillation \(b_n\) of $u$ there satisfies
\begin{equation}\label{core:pair4}
1\le b_n/a_n\le
 (1-1/n)^{-1}(1-o(1))^{-\alpha_n}
 \left(\frac{C L_n^2 r_n+\varepsilon_n}{r_n+\varepsilon_n}\right)^{\alpha_n}
 \longrightarrow1.
\end{equation}
Here \(C\ge1\) is independent of $n$. This uses \eqref{core:pair1} and \eqref{core:pair2}, bounding the ratio inside the power by \(C L_n^2\). Extremes are attained by interior continuity and compactness. With \(c_n\) the minimum there, define
\[
 g_n=(u-c_n)/b_n\quad (|v|\le L_n),\qquad g_n=0\quad (|v|>L_n).
\]
These are Borel on $D$, bounded between zero and one. The values at the two pulled-back points differ in absolute value by \(a_n/b_n\to1\). Replacing \(g_n\) by \(1-g_n\) if needed after the equation check, we can take the later point to have the larger value.

\subsection{The rescaled residual}\label{core:residual}

Use the multiplier \(a(Z(t,x,v),qw)\), where $a$ denotes the modified row on $W$ chosen in Section~\ref{core:quotient} before rescaling. On $Q$ the transport derivative of $u$ equals \(q^p(T f_n)\circ Z\). Substituting \(w'=qw\) in Lebesgue truncations gives the same factor \(q^p\) on the generator, with original lower cutoff \(q\eta\). Thus the source before the exterior alteration and after division is bounded by
\[
 C_*q^p/a_n\le
 \frac{C_*L_n^p}{(1-1/n)A_n}m_n^p (r_n/m_n)^{p-\alpha_n}=o(1).
\]
Only \(|v+w|>L\) can incur an alteration in $Q$, so \(|w|>L-1\). Let \(D_n=m_n/(4q_n)\), which satisfies \(D_n/L_n\to\infty\). Up to \(|w|=D_n\), the two arguments of $f$ in this difference belong to $W$ with margin at least \(c m_n\) for a fixed \(c>0\). Indeed their unpowered margins are at least \((1-o(1))m_n^\kappa-m_n/4\), and \(m_n\le m_n^\kappa\). Using \eqref{core:pair1} and \eqref{core:pair2}, the absolute difference before the alteration, divided by \(b_n\), is bounded by
\[
 C\left(\frac{q_n|w|+\varepsilon_n}{r_n+\varepsilon_n}\right)^{\alpha_n}
 \le C (L_n |w|)^{\alpha_n}
\]
on this range. The altered value differs from the central value by at most one. By \eqref{core:polar} the resulting cost in the generator is at most
\(C(L_n^{-p}+L_n^{-p+2\alpha_n})=o(1)\), since \(p-\alpha_n\ge p/2\). Above \(D_n\) bound the removed value by \(2/a_n\), giving at most
\[
 C(q_n/m_n)^p/a_n\le
 \frac{C L_n^p}{(1-1/n)A_n}(r_n/m_n)^{p-\alpha_n}=o(1).
\]
Only absolute integration on tails is used. The new source, defined as the actual transport derivative minus the principal value, thus tends to zero uniformly. The cutoff affects no required derivative or principal value near zero. Complementing the solution merely negates the source.

We now have profiles in \([0,1]\), with the same ellipticity pair and sources tending to zero, whose values at \(P_1=(1,0,0)\) and \(P_2=(1-e_n,x_n',v_n')\) tend to one and zero respectively. Here \(e_n\ge0\) and \(e_n,|x_n'|,|v_n'|\to0\). These preliminary pairs need not have either coordinate in common.

\subsection{Aligning times and velocities}\label{core:align}

Let
\[
 \ell=\ell_n=\max(1/n,e_n^{1/p},|v_n'|,|x_n'|^{1/(1+p)}).
\]
Then \(\ell\to0\). Work on the compact box \(\mathcal K=[1/2,1]\times\overline B_{1/2}^2\). For each member select a Borel even rate there
\[
 k(z,w)={\bf1}_{\eta(z)<|w|\le 1/8} b(z,w)|w|^{-d-p},
 \qquad \lambda\le b\le\Lambda,\qquad 0<\eta_{\min,n}\le\eta(z)<\ell/2
\]
such that
\begin{equation}\label{core:pair5}
\left|-T g_n(z)+
 \int(g_n(t,x,v+w)-g_n(z))k(z,w)dw\right|\le C
\end{equation}
uniformly. In fact, removing marks of norm greater than \(1/8\) costs at most \(\Lambda\omega_d8^p/p\) by \eqref{core:polar}. At each $z$ in \(\mathcal K\) fix its multiplier as a function of $w$ alone, and take a sufficiently small positive cutoff below \(\min(\ell/2,1/16)\), with truncation error below one there. For that fixed row and cutoff the residual varies continuously on \(\mathcal K\) by continuity of the transport derivative, uniform continuity of $g$ on the larger compact box with velocity radius \(5/8\), and finiteness of the measure. Increase the error bound by one, cover by these relative neighborhoods, and use the first covering row of a finite subcover. This proves \eqref{core:pair5} with a positive minimum cutoff for this member. No uniform convergence of the given principal values is needed. Extend the rate outside \(\mathcal K\) by the same upper and minimum lower cutoffs and multiplier \(\lambda\).

Use elapsed time \(u=1-t\), with deterministic motion \(X_i'=-V_i\) and jumps in \(V_i\). Start path 1 at \(u=0\) from \(P_1\). Start path 2 only at \(u=e_n\) from \(P_2\). Run to \(u=e_n+\ell^p\le2\ell^p\), subject to the common stop below. Use the finite lists of Section~\ref{core:law} with ordinary marks in $\R^d$ and one additional common label. Its count identity is
\begin{equation}\label{core:pair6}
\mathbb E\sum_{\text{marks}} G(u,w,j)
   =\mathbb E\int\sum_j\int G(u,w,j)\,\pi_j(u,dw)\,du,
\end{equation}
for nonnegative or integrable contributions computed from the pre-mark history, time, proposed mark and label $j$, with the prescribed rates \(\pi_j\). Each full marginal has total intensity bounded by $\Lambda\omega_d\eta_{\min,n}^{-p}/p$ and the joint rate is bounded by the sum. The deterministic second start is a switch. An early stop leaves path 2 at its starting point if it has not started.

Choose a fixed \(B>3\) large as specified below. Stop at the first active velocity with \(|V_i|\ge B\ell\), at the common label, or at the final time, whichever comes first. During the joint interval before stopping, write the relative velocity as \(D_v=V_1-V_2\). For a fixed unit vector \(\mathbf e\) use the common-label rate
\[
 {\bf1}_{w\in B_{\ell/2}((2B+2)\ell\mathbf e)}
 \,\lambda ((4B+3)\ell)^{-d-p}\,dw .
\]
This label sends the increments $w$ to path 1 and \(w+D_v\) to path 2. Their norms lie strictly between \(\ell\) and \((4B+3)\ell\), since \(|D_v|\le2B\ell\). For $n$ large this upper bound is below \(1/8\). Thus subtracting the displayed rate and its translate from the two ordinary rates leaves nonnegative rates, by the lower bound on $k$ and translation invariance of Lebesgue measure. Each full active marginal still has its exact even rate, including before path 2 starts when path 1 is alone. The total common rate on the joint interval until stopping is \(c_B\ell^{-p}\) for a fixed \(c_B=\lambda |B_{1/2}|(4B+3)^{-d-p}>0\). At a common mark the new velocities are equal.

Here is a bound on stopping without the label due to a velocity exit. For each active path take \(b_*=(B-1)\ell\). A mark of norm greater than \(b_*\) has expected count at most \(C\ell^p b_*^{-p}\) by \eqref{core:pair6}. For smaller marks follow their vector sum from the start of that path up to the prescribed stop or until the norm of this sum first reaches \(b_*\). In the expansion of its squared norm the mixed terms between prior sum and mark have expectation zero by \eqref{core:pair6} and marginal evenness. The expected sum of squares is at most \(C\ell^p b_*^{2-p}\), by \eqref{core:polar}. A crossing contributes at least \(b_*^2\) to the stopped square. Without a larger mark, an exit requires this crossing because the initial norm is at most \(\ell\). Hence the probability of an exit without the label on either path is at most \(C(B-1)^{-p}\), with $C$ independent of $B$ and $n$. Choose $B$ to make this at most \(1/4\), then take $n$ large. If \(p_n\) denotes the probability of a label by the stop, paths reaching the end without exit or label contribute the full integrated rate \(c_B\) in \eqref{core:pair6}. Consequently
\begin{equation}\label{core:pair7}
p_n\ge c_B(1-p_n-1/4),\qquad
                  p_n\ge 3c_B/(4+4c_B)>0 .
\end{equation}
Only the integrated rate is bounded from below on an event here. There is no conditioning of the mark law on future survival.

Before stopping all active points are in \(\mathcal K\) for large $n$. Positions have norm at most \((1+2B)\ell^{1+p}\) by integration of the velocity bound. Jumps leave position unchanged and overshoot the velocity bound by at most \(1/8\). Thus the stopped values stay in \([0,1]\). Write \(Y_i\) for the value of \(g_n\) on path $i$ at its stop, with the stated convention for a late start. Summing the derivative \(-T g_n\) over flights, adding the mark increments, and applying \eqref{core:pair6} and \eqref{core:pair5} gives
\[
 |\mathbb E Y_i-g_n(P_i)|\le 2C\ell^p .
\]
All contributions are integrable at this member's finite rate, with bounded derivatives on \(\mathcal K\). Hence \(\mathbb E[(1-Y_1)+Y_2]\to0\). This nonnegative quantity and \eqref{core:pair7} imply that some labeled outcomes have \(Y_1\to1,\ Y_2\to0\). For instance take the deficit at most twice its mean divided by the probability in \eqref{core:pair7}, or zero for zero mean. The common label counts as success even when it causes a velocity exit. Their common time \(t_n^*\) lies strictly below one and tends to one since a mark at an initial instant has zero probability. Their common velocity \(v_n^*\) tends to zero by the label size. The two positions \(x_{1n},x_{2n}\) tend to zero. They are distinct eventually because the values differ.

\subsection{Recentering}\label{core:recenter}

Choose a fixed \(\rho>0\) with \(\rho\le1/100,\ \rho^p\le1/8\). Put \(t_n=(1+t_n^*)/2\), and set
\[
 G_n(t,x,v)=g_n\big(t_n^*+\rho^p(t-t_n),\
  x_{1n}+\rho^p(t-t_n)v_n^*+\rho^{1+p}x,\
  v_n^*+\rho v\big).
\]
On $D$ the original time is positive for large $n$ and at most
\(t_n^*+\rho^p(1-t_n^*)/2<1\). The position remains in the open unit ball, even on the closure in $x$. For \(|v|\le20\) the evaluated velocity belongs to the open unit ball. In particular \(G_n\) is continuous on the closed box through this enlarged velocity range, defining endpoint values by the formula. The same calculation as \eqref{core:pair3} preserves the multiplier bounds, the pointwise principal values and the chosen derivative convention on $Q$, and multiplies the source by \(\rho^p\). The function still takes values in \([0,1]\) on $D$. At time \(t_n\) and zero velocity its values at zero and
\(y_n=\rho^{-1-p}(x_{2n}-x_{1n})\)
tend respectively to one and zero, with \(0<|y_n|\to0\). This proves both assertions of Proposition~\ref{core:pairprop}.

\section{Smooth evolution and position tests}
\label{sec:smooth}
The profiles of Proposition~\ref{core:pairprop} solve the equation locally
and have a small residual. To remove that residual we compare each profile to
a full-space solution over a short time. The multiplier in the comparison
can be chosen as the solution evolves.

\subsection{The base evolution and a selector}\label{core:sm}
\begin{lemma}\label{core:smooth}
On a slab of length at most one the test equation, with smooth data taking values in $[0,1]$ and with bounded phase derivatives of all orders, has a unique bounded solution with bounded continuous phase derivatives of every order and continuous time derivative locally up to one-sided endpoints. The solution stays in $[0,1]$. The same holds when the constant on a small jump ball is any fixed member of $[\lambda,\Lambda]$.
\end{lemma}

In addition to these linear equations, allow the following special equation for this section. Let \(\hat f\) be smooth bounded with bounded phase derivatives on a time slab of length at most one, and \(0\le\hat f\le1\). Take \(\eta,\delta>0\), and smooth \(0\le\chi\le1\) even, zero on \(|w|\le\eta\), one on \(|w|\ge2\eta\). Take smooth \(0\le\Theta\le1\) equal to one for arguments at most \(-1\) and zero for arguments at least 1. Use
\begin{equation}\label{core:sm1}
c[u](t,x,v,w)=\lambda+(\Lambda-\lambda)\chi(w)
             \Theta\!\left((u(t,x,v)-\hat f(t,x,v))D_w u(t,x,v)/\delta\right).
\end{equation}
All coefficients have the required bounds. The data are any smooth functions with values in \([0,1]\) and bounded phase derivatives of every order. We claim existence and uniqueness with the regularity of Lemma~\ref{core:smooth} for either equation. In particular after solving with \eqref{core:sm1}, freezing \eqref{core:sm1} at that solution gives a member of the linear class on the given slab.

Translate the initial time to zero. First truncate below at \(0<e<\eta\) (below \(\eta_c\) for the linear problem). The finite operator \(J_e(u)\) integrates \(D_wu/2\) times its multiplier against \(d\mu_p\) for \(|w|>e\). Set \(m=\Lambda\int_{|w|>e}d\mu_p\). Then \(Q_e(u)=J_e(u)+mu\) lies between 0 and $m$ whenever \(0\le u\le1\), by evenness and the nonnegative holding rate. Use \(S_t\phi(x,v)=\phi(x-tv,v)\). Iteration from zero in
\begin{equation}\label{core:sm2}
u(t)= e^{-mt} S_t\phi+\int_0^t e^{-m(t-r)} S_{t-r} Q_e(u)(r)\,dr
\end{equation}
preserves this range. The map \(Q_e\) is Lipschitz in supremum norm on this range, since \(D_w\) has norm at most four and the finite smooth expression has bounded derivatives on its bounded range. Integrating successive differences gives bounds \(C^j t^j/j!\) from the first bounded difference. It follows that the iterates converge uniformly to a continuous solution, unique among such bounded solutions by the same iteration on any fixed bounded range.

For fixed $e$ the phase derivatives of the iterates through each order are bounded independently of iteration number. Indeed \(S_t\) uses just a linear substitution with bounded entries. At order $k$ the chain and product rules put a derivative of order $k$ on only one of the factors or shifted values in each highest-order term, with bounded coefficient given lower-order bounds. All integrals are finite and may be differentiated by bounded difference quotients. With lower orders treated, the maximum over order $k$ at iterate \(j+1\) is therefore bounded by \(C_k+C_k\int_0^t B_j(r)dr\), where \(B_j\) is the corresponding maximum at iterate $j$. Successive substitution gives the exponential series bound. Joint continuity of the derivatives follows at each finite iterate by bounded integration. To pass to the limit use the elementary estimate
\[
       \|\partial_i g\|_\infty\le2\|g\|_\infty/l+
                                      l\|\partial_i^2 g\|_\infty,\quad l>0,
\]
from integration on a segment. Applying it to differences, first with small $l$ and then large indices, gives uniform Cauchy convergence of each derivative by induction, using the next order bound. Integration on segments identifies the limit derivatives. Differentiating \eqref{core:sm2} along flights gives the ordinary time derivative locally, continuous with one-sided endpoints, and \(Tu=J_e(u)\). Equations for phase derivatives follow by integrating the time equation on compact sets and taking phase derivatives there.

Here are estimates independent of $e$. For the constant base operator \(B_e\) of the given small-jump multiplier on \(|w|>e\), a bounded classical solution with \(Tg=B_e g+H\), $H$ bounded continuous, obeys
\begin{equation}\label{core:sm3}
\|g(t)\|_\infty\le \|g(0)\|_\infty+\int_0^t\|H(r)\|_\infty\,dr .
\end{equation}
Use \eqref{core:sm2} with the positive linear shifted-value kernel for the base and add $H$ beside that kernel. The scalar expression on the right satisfies this formula with data and source replaced by their norms, by direct integration. Iterating the positive excess for either sign gives a bound proportional to \(m^j t^j/j!\) tending to zero. Suprema of continuous phase functions are measurable using a countable dense set. The same comparison works with any given finite nonnegative row bounded by the rate $m$.

Write \(J_e(u)=B_eu+N(u)\). The remaining operator $N$ is independent of $e$, has finite integral mass in its coefficient bounds, and on \([0,1]\) is Lipschitz in profile norm with fixed constant. At derivative order $k$ its norm is bounded by \(C_k(1+\max_{|\alpha|=k}\|\partial^\alpha u\|_\infty)\) once the lower orders are bounded, exactly as for \eqref{core:sm2}. Commutation with $T$ adds only same-order derivatives with one velocity differentiation replaced by a position differentiation. Apply \eqref{core:sm3} to the differentiated equations and iterate \(B(t)\le C+C\int_0^t B(r)dr\), using boundedness at each fixed $e$ to dispose of the factorial remainder. This proves uniform phase derivative bounds at every order. For two cutoffs \(e'<e\) use \(B_e\) on the difference. The extra annulus applied to the finer solution is bounded by \(C e^{2-p}\) by the uniform Hessian bound. Estimate \eqref{core:sm3} and iteration with the Lipschitz constant of $N$ give a uniform difference at most \(C'e^{2-p}\). All derivatives again converge by the segment estimate. On \(|w|<l\) the full paired integral has bound \(C l^{2-p}\), and off that ball uniform convergence applies with finite mass. The time equation thus passes to the limit locally including the endpoints. The same comparison with cutoff residual \(O(e^{2-p})\) gives uniqueness in the asserted class, also for a second solution bounded outside the unit range since the Lipschitz estimate holds on the common bounded range. This proves the claim.

These estimates are uniform for common positive small-jump radius, uniformly bounded derivatives of data and coefficients, and ellipticity and order parameters in compact subsets of their admissible ranges. In particular the estimates for the signed remainder $N$ use only its finite absolute mass and the analogous derivative bounds. We also use a variation where the base is restricted to $0<|w|\le b$ for fixed $b>0$ and an even nonnegative density $R(t,x,v,w)$ is added, continuous in time and state with all phase derivatives continuous there and bounded, order by order including order zero, by integrable mark envelopes. Truncate the base only. Take $m$ equal to its truncated mass plus the integral of the zeroth envelope. Positivity of $Q_e$ and its upper bound then follow by adding the missing holding rate, and the derivative bound for $N$ follows by integrating products against the envelopes. This gives the same comparison, phase bounds uniform in the base cutoff and convergence, even if $R$ is nonzero arbitrarily close to zero. In the linear case comparison of different data and bounded continuous sources follows directly from \eqref{core:sm3} with the full truncated row, passing to the limit using the Hessian bound.

For fixed linear $c$ and data the solution depends continuously in supremum norm on $p$ in \((0,2)\). In the equation of a nearby order \(p'\) the solution of order $p$ has residual bounded by
\[
 C\int_{\mathbb R^d}\min(1,|w|^2)
              \big||w|^{-d-p'}-|w|^{-d-p}\big|dw\to0 .
\]
Dominate on the unit ball and its complement by the respective extreme powers of a compact subinterval of \((0,2)\), or cut off the two tails uniformly and use uniform convergence on the annulus. Comparison \eqref{core:sm3} with the common linear rows of order \(p'\) and cutoff error tending to zero for each fixed pair of solutions proves the assertion.

\subsection{Local approximation near the observation time}\label{core:selector}

Suppose \(0\le f\le1\) is a profile satisfying the pointwise equation with Borel increment rows as in Proposition~\ref{core:pairprop} with \(|h|\le1\) on $Q$. Fix a time interval \([a,b]\subset(0,1]\) with \(a<b\), and \(0<\varepsilon<1/10\). We construct a full-space homogeneous smooth evolution $u$ of Section~\ref{core:sm} with compactly supported smooth initial data on that slab and
\begin{equation}\label{core:sm4}
|u(b,x,0)-f(b,x,0)|
       \le 4\varepsilon+32|x|^2+C_0(b-a),\qquad |x|\le1/4,
\end{equation}
where \(C_0\) depends only on \(d,p,\lambda,\Lambda\). Individual coefficients and derivative bounds can depend on $f$ and the slab.

Choose \(\hat f\) within \(\varepsilon\) of $f$ on the compact slab with \(|x|,|v|\le1/2\), with values in \([0,1]\), smooth and compactly supported in phase. For example extend in time by the endpoint values, multiply by continuous cutoffs supported inside the position and velocity balls, and convolve with smooth compact nonnegative bumps of mass one. Uniform continuity on the enlarged compact set gives the approximation, and derivatives fall on the bumps. Use \(\phi=\hat f(a)\). Let \(B(x,v)=32(|x|^2+|v|^2)\). For \(l=1/16\) fix $K_0$ large enough that whenever \(|v-z|\le1/\sqrt{K_0}\) on the compact set we have
\[
 |v-z|<1/32,\qquad |f(t,x,v)-f(t,x,z)|\le\varepsilon,\qquad
               |v-z|\cdot|\nabla_x f(t,x,z)|\le1 .
\]
Choose \(0<2\eta<l\) so small that \((1+K_0)(2\eta)^{2-p}\le1\), and then \(\delta\) so small that \(\delta\eta^{-p}\le\varepsilon\). Use \eqref{core:sm1} and the solution of Section~\ref{core:sm}.

For a sign \(i\in\{1,-1\}\), maximize
\begin{equation}\label{core:sm5}
i[u(t,x,v)-f(t,x,z)]-K_0|v-z|^2-B(x,v)-C_0(t-a)
\end{equation}
over \([a,b]\), \(|x|,|v|\le1/4,\ |z|\le1/2\). If the maximum exceeds \(4\varepsilon\), then \(t>a\) by the initial approximation and the choice of $K_0$. Also \(|x|,|v|<1/\sqrt{32}\), \(|v-z|\le1/\sqrt{K_0}\), and \(i(u-\hat f)(t,x,v)\ge2\varepsilon\). The time derivative from the left is nonnegative and the position gradient vanishes in \eqref{core:sm5}. With \(T_z=\partial_t+z\cdot\nabla_x\), these give at this point
\begin{equation}\label{core:sm6}
i(Tu-T_z f)\ge C_0-|v\cdot\nabla_x B|-1.
\end{equation}
All changes \(v\mapsto v\pm w,\ z\mapsto z\pm w\) of norm \(|w|\le l\) remain in the test region. At this maximum use a single shifted variable or shift both together. With \(D_w f\) evaluated at $z$ and \(D_w u\) at $v$ this gives
\begin{equation}\label{core:sm7}
iD_w u\le(2K_0+64)|w|^2,\qquad
 iD_w f\ge-2K_0|w|^2,\qquad
 i(D_w u-D_w f)\le64|w|^2.
\end{equation}
Only ordinary function values enter \eqref{core:sm7}.

Let \(a_f(w)\) be the given multiplier at \((t,x,z)\). On \(2\eta\le|w|\le l\) the selector \eqref{core:sm1} minimizes \(c\,iD_w u\) over \(c\in[\lambda,\Lambda]\) unless \(|D_w u|\le\delta/(2\varepsilon)\). Even in that exception the excess over \(a_f(w)iD_w u\) is at most \(\Lambda\delta/(2\varepsilon)\). By the third estimate of \eqref{core:sm7} the integral of the signed difference from \(a_f iD_w f\) on this annulus is bounded above by \(C(1+\delta\eta^{-p}/\varepsilon)\). On \(0<|w|<2\eta\) the first two estimates give an upper bound \(C(1+K_0)(2\eta)^{2-p}\) on every paired truncation of the difference. Above $l$ both functions are bounded in range, and the Lebesgue sections of the original tail suffice. Taking the given principal value and using \(|h|\le1\) proves \(i(Tu-T_z f)\le C\), with $C$ independent of the profile, $K_0$ and the selector parameters. Choosing \(C_0>C+1+\sup |v\cdot\nabla_x B|\) on the test box contradicts \eqref{core:sm6}. Setting \(v=z=0,t=b\) in \eqref{core:sm5} now proves \eqref{core:sm4}. No derivative or uniform principal value control in velocity of $f$ was used.

\subsection{A fixed horizon}\label{core:test}
\begin{proposition}\label{prop:testing}
If $H$ fails, then $W_p(r)=1$ for every $r>0$, and the same supremum equals one using data compactly supported in full phase space. If $H$ holds, both suprema are $O(r^\alpha)$ as $r\downarrow0$.
\end{proposition}

Suppose $H$ fails. By Proposition~\ref{core:pairprop} take \(0\le f_n\le1,\ \|h_n\|_\infty\to0\), with positive distances \(|y_n|\to0\), times \(t_n\to1\), and gap \(f_n(t_n,0,0)-f_n(t_n,y_n,0)\to1\). For any desired accuracy first use a sufficiently short fixed length $H'$ and small \(\varepsilon\) in \eqref{core:sm4}, then choose $n$ large. With \(a=t_n-H'\), \(b=t_n\), and \(r_0=(H')^{1/p}\), replace $u$ by
\[
                   u(a+r_0^p t,r_0^{1+p}x,r_0 v).
\]
This is a solution of the fixed linear class of tests, by changing the mark to \(r_0w\) in the integral and scaling time, position and velocity together. The transformed multiplier retains its bounds and is \(\lambda\) below some positive radius. The transformed data are compactly supported in phase. The transformed distance \(|y_n|/r_0^{1+p}\) can be taken arbitrarily small for this fixed $H'$. Thus for every \(r>0\) and \(\xi>0\) there are \(u,c,y\) in the full phase test class with \(0<|y|<r\) and
\begin{equation}\label{core:sm8}
1-u(1,0,0)+u(1,y,0)<\xi.
\end{equation}
Conversely $H$ applied on the unit cylinder to any such full-space solution gives the uniform \(O(r^\alpha)\) bound by letting the observation time tend to 1 from below. This proves the dichotomy for full phase data.

\subsection{Reading the distinction in position alone}\label{core:read}

For \eqref{core:sm8} let \(X'=-V\) and run two finite motions over elapsed time \(0\le t\le1\) starting at \((0,0)\) and \((y,0)\), with identical state rule
\[
             {\bf1}_{|w|>e}\,c(1-t,X,V,w)d\mu_p(w)
\]
for each $e$. Denote expectation by \(\mathbb E_i^e\), \(i=1,2\). These motions have finite intensity with no upper cutoff. The ordered-list identity still applies since the mass is bounded for fixed $e$, and \eqref{core:tail} applies. It holds for the whole velocity supremum and also bounds \(\sup |X-X_0|\) over this unit interval since both initial velocities are zero. At any \(t\le1\),
\begin{equation}\label{core:sm9}
\big|\mathbb E_i^e u(1-t,X_t,V_t)-u(1,X_0,0)\big|
                  \le C_u e^{2-p} .
\end{equation}
Indeed the flight derivative is \(-Tu\), bounded by the full paired integral, and the expected jump sum cancels it except for the omitted part bounded by the Hessian. All integrals are finite for the individual smooth solution. The identical argument on \(u^2\) uses
\[
 L_p^c (u^2)-2u L_p^c u=\int |u(v+w)-u(v)|^2 c\,d\mu_p(w).
\]
Here other coordinates are unchanged. The integrand is integrable by the bounded first phase derivatives and range. Integrating over the list at finite cutoff gives, with \(\Delta_w u=u(1-t,X_t,V_t+w)-u(1-t,X_t,V_t)\),
\begin{equation}\label{core:sm10}
\mathbb E_i^e\int_0^1\int_{|w|>e}|\Delta_w u|^2 c\,d\mu_p(w)dt
 \le u(1,X_0,0)(1-u(1,X_0,0))+C'_u e^{2-p}
 \le \xi+C'_u e^{2-p}.
\end{equation}
To obtain the first bound use \(u^2\le u\) at the end, \eqref{core:sm9}, and the omitted part of \(2u L_p^c u\). Deterministic times or the integrated time variable ignore jumps exactly at the sampling instant, by the finite-list densities. No limit process is required.

Take \(R>2\) and a smooth \(0\le\chi_R^x\le1\) equal to one on \(|x|\le R+1\), zero for \(|x|\ge R+2\). Define
\[
              \psi_t(x)=\frac{\chi_R^x(x)}{|B_R|}
                         \int_{B_R}u(1-t,x,z)\,dz.
\]
These are smooth position functions with compact support, valued in \([0,1]\). When \(|X_t|\le R+1,\ |V_t|\le R\), Jensen's elementary square inequality and \(w=z-V_t\) give
\[
 |\psi_t(X_t)-u(1-t,X_t,V_t)|^2
 \le (e/R)^d+\frac{(2R)^{d+p}}{\lambda |B_R|}
                          \int_{|w|>e}|\Delta_w u|^2 c\,d\mu_p(w).
\]
The integral over \(|w|\le e\) used only the range. The probability of leaving either tested region costs \(C R^{-p}\) since \(|y|<1\) may be imposed. By integration, \eqref{core:sm9}, \eqref{core:sm10} and Cauchy–Schwarz,
\begin{equation}\label{core:sm11}
\int_0^1 \big(1-\mathbb E_1^e\psi_t(X_t)+\mathbb E_2^e\psi_t(X_t)\big)dt
 \le \xi+C_u'' e^{2-p}+ C R^{-p}
          +2\left[(e/R)^d+C R^p(\xi+C'_u e^{2-p})\right]^{1/2}.
\end{equation}

For each fixed $t$ use Section~\ref{core:sm} with these position data at time \(1-t\) and the same $c$ up to time 1. Call the result \(u_t^\circ\), the subscript indicating the data choice. Applying \eqref{core:sm9} to it with elapsed time $t$ shows that
\[
                 \mathbb E_i^e\psi_t(X_t)
                   \longrightarrow u_t^\circ(1,X_0,0).
\]
The finite expectations are Borel in $t$ by the ordered integrals and joint continuity of the data, hence so is the limit. Pass to \(e\downarrow0\) along a sequence in \eqref{core:sm11} by bounded convergence, first for fixed \(R,u\). The limiting integral of the nonnegative deficits is at most \(\xi+C R^{-p}+C R^{p/2}\sqrt{\xi}\). Given \(0<\epsilon<1/2\), first take $R$ large enough to make the second term less than \(\epsilon^2/3\), then use \eqref{core:sm8} with \(\xi\) small enough for the other terms. The set of times with deficit at least \(\epsilon\) has length less than \(\epsilon\). The coefficient and the displacement are the same for all those times.

In particular take a good \(t\in[1/2,1]\). The change of scale in Section~\ref{core:test} with \(H'=t\) brings this test to the unit horizon, multiplying the spatial distance by at most \(2^{(1+p)/p}\). Start in \eqref{core:sm8} with the radius reduced by this factor. We conclude \(W_p(r)=1\) for every \(r>0\) when $H$ fails. The estimate under $H$ follows as for full phase data.

Finally, for a sequence of positive oriented gaps tending to one at time one, continuity lets us move both observations to a common time $t_n<1$ as close to one as desired, losing at most $1/n$ in the gap. If the orientation is reversed one may translate the observations to exchange their roles, replacing $y$ by $-y$. The restricted solutions on $D$ have $h=0$ and retain the same ellipticity bounds. This yields the homogeneous witnesses in the interior.

\section{Variation of the order and ellipticity bounds}\label{ratio:section}
The parameter sets at two different orders need not be nested.
We prove local persistence of an estimate by comparing solutions on a fixed
scale. The comparison allows a small error in the values but keeps the
source bound uniform. We will use a smaller exponent to absorb the error
after scaling.

Fix \(d\) and write
\[
 \mathcal P=\{(p,\lambda,\Lambda):0<p<2,\quad 0<\lambda\le\Lambda<\infty\},
 \qquad \mathcal N(f,h)=\sup_D|f|+\sup_Q|h|.
\]
For \(z=(t,x,v)\) and \(z'=(t',x',v')\) use the ordering \(t\ge t'\) in
\[
 d_p(z,z')=\max\{|t-t'|^{1/p},\, |v-v'|,\,
                 |x-x'-(t-t')v|^{1/(1+p)}\}.
\]
The two choices at equal times agree. Write \(E(\theta,\alpha)\), for
\(\theta=(p,\lambda,\Lambda)\in\mathcal P\) and
\(0<\alpha<\min(1,p)\), for a uniform bound on the whole class
\[
 |f(z)-f(z')|\le C\mathcal N(f,h)d_p(z,z')^\alpha,\qquad z,z'\in U .
\]
By continuity the same bound holds on \(\overline U\). In particular
the convention at top time creates no loss.

\begin{lemma}\label{ratio:distances}
The estimate \(H\) at \(\theta\) holds precisely when some
\(E(\theta,\alpha)\) holds. On orders in
\([p_-,p_+]\subset(0,2)\) each direction preserves uniformity after
a fixed reduction of exponent.
\end{lemma}
\begin{proof}
For \(\Delta=|z-z'|\le1\) in \(U\), the position residual is at most
\(2\Delta\), whence \(d_p\le 2\Delta^{1/(1+p_+)}\).
If \(d_p\le1\), adding back the displacement \((t-t')v\) bounds
\(\Delta\) by \(4d_p^\kappa\), where \(\kappa=\min(1,p_-)\).
Thus the exponents in the two directions can be taken to be
\(\alpha/(1+p_+)\) from \(E\) and \(\kappa\) times the original
Euclidean exponent from \(H\). Use the range bound whenever the
distance on the right of the desired estimate is greater than one,
and for the supremum part of \(H\).
\end{proof}

\subsection{Comparison across parameters}\label{ratio:comparison}

Take two triples \(\theta=(q,\lambda,\Lambda)\),
\(\theta'=(p,\lambda',\Lambda')\) in a fixed compact subset of
\(\mathcal P\), with common order bounds \(p_-,p_+\) as above and
upper multiplier bound \(L_0\). Put \(\nu_j(w)=|w|^{-d-j}\),
\(l=1/32\), and
\[
 \begin{aligned}
 H_{\theta,\theta'}(w)
   &=(\lambda'\nu_p(w)-\lambda\nu_q(w))_+
     +(\Lambda\nu_q(w)-\Lambda'\nu_p(w))_+,\\
 \mathcal D(\theta,\theta')
   &=\int_{0<|w|\le l}|w|^2 H_{\theta,\theta'}(w)\,dw .
 \end{aligned}
\]
Here \(a_+=\max(a,0)\). At each mark, clipping a density
\(k\in[\lambda\nu_q,\Lambda\nu_q]\) to \([\lambda'\nu_p,\Lambda'\nu_p]\)
produces a value \(k'\) with \(|k-k'|\le H_{\theta,\theta'}\).
The integrand is at most \(2L_0 |w|^{2-d-p_+}\), with radial integral
finite at zero. Thus \(\mathcal D\to0\) as both triples approach the
same point, by truncating uniformly at a small radius and then taking
the limit on the remaining annulus.

\begin{lemma}\label{ratio:transfer}
Let \(0\le f\le1\) solve the equation at \(\theta\) with
\(\sup_Q|h|\le1\). Fix \(0<\varepsilon<1/10\) and suppose there
is a real \(P\ge 2^{12}\) with \(P\mathcal D(\theta,\theta')\le1\)
such that
\[
 \begin{gathered}
 |f(t,x,v)-f(t,y,z)|\le\varepsilon
 \quad\text{if}\quad t\in[1/4,1],\quad |x|,|v|,|y|,|z|\le7/8,\\
 |x-y|^2+|v-z|^2\le P^{-1}.
 \end{gathered}
\]
Then there is a solution \(u\) on the full phase space and unit time
slab at \(\theta'\), with a Borel multiplier, with bounded continuous
phase derivatives of all orders and with continuous time derivative,
such that
\[
 0\le u\le1,\qquad
 \sup |Tu-L_p^{c}u|\le M_0,\qquad
 \sup_{\overline U}|u-f|\le4\varepsilon.
\]
Here \(c\) is its multiplier and \(M_0\) depends only on
\(d,p_-,p_+,L_0\).
\end{lemma}

\begin{proof}
Choose a smooth function \(\widehat f\) with bounded derivatives and
values in \([0,1]\) within \(\varepsilon\) of \(f\) on the indicated
compact box. For this, hold the time endpoints of the box constant
beyond them, multiply by a smooth phase cutoff equal to one near the
box and supported strictly inside the two unit balls, and convolve
with a nonnegative smooth unit mass of sufficiently small support.
Continuity on the enlarged compact phase box gives the uniform
approximation. Choose a nonnegative smooth barrier \(B(t,x,v)\)
zero on \(\overline U\) and at least two for \(t\le1/4\) or
\(|x|\ge5/8\) or \(|v|\ge5/8\), by summing three fixed smooth steps
in time and the two squared norms.

\paragraph{Smooth evolution with a bounded source.}\label{ratio:selector}
Write \(D_wu=u(t,x,v+w)+u(t,x,v-w)-2u(t,x,v)\).
Take a smooth nondecreasing \(S\) with values in \([-1,1]\),
\(S(0)=0\), equal to \(-1\) on \((-\infty,-1]\) and \(1\) on
\([1,\infty)\). Take a smooth \(\Theta\) in \([0,1]\) equal to
one on \((-\infty,-1]\) and zero on \([1,\infty)\). Let
\(\chi_\eta\) be a smooth even cutoff in \([0,1]\) zero up to radius
\(\eta\) and one from \(2\eta\) onwards. Fix
\[
 0<2\eta<l,\qquad (P+1)(2\eta)^{2-p_+}\le1,\qquad
 0<\delta\le\varepsilon\eta^{p_+}.
\]
With \(M_0>0\) to be fixed, solve from zero initial data
\begin{equation}\label{ratio:feedback}
 \begin{aligned}
 Tu &= L_p^{c[u]}u-M_0 S((u-\widehat f)/\varepsilon),\\
 c[u]&=\lambda'+(\Lambda'-\lambda')\chi_\eta(w)
       \Theta((u-\widehat f)D_wu/\delta).
 \end{aligned}
\end{equation}
Here are the details needed for the bounded source in the smooth
iteration of \S\ref{core:sm}. At cutoff \(0<e<\eta\), set
\(m=\Lambda'\int_{|w|>e}\nu_p(w)\,dw\) and take
\(m_1\ge M_0\|S'\|_\infty/\varepsilon\). Use damping \(m+m_1\)
along the free flights, with the nondamped term
\[
 \int_{|w|>e}
 \big[c[u]u(t,x,v+w)+(\Lambda'-c[u])u(t,x,v)\big]\nu_p(w)\,dw
 +m_1 u-M_0 S((u-\widehat f)/\varepsilon).
\]
On \(0\le u\le1\) the integral lies in \([0,m]\). The scalar term is
nondecreasing in \(u\), nonnegative at zero and at most \(m_1\) at
one. The damped integral therefore preserves the range. For fixed
\(e\) this term and the integral are Lipschitz in sup norm on the
range, so successive integral iterations converge by the bounds
\(C_e^j t^j/j!\) on their differences up to a fixed factor. Phase
derivatives at fixed cutoff follow by the same iteration in each
finite derivative order as in \S\ref{core:sm}. In particular, at
order \(j\) the terms with \(j\) derivatives are linear in those
derivatives, and the coefficients are bounded on the range. Terms
with fewer derivatives are bounded once the previous orders are
bounded.

To see uniformity as \(e\downarrow0\), separate the constant linear
base \(\lambda'\) on all marks. All nonlinear jump terms now have
mass bounded independently of \(e\), since they vanish for
\(|w|\le\eta\). The scalar source has the same derivative structure,
with constants allowed to depend on \(M_0,\varepsilon,\widehat f\).
Differentiating the transport adds only derivatives of the same
total order from differentiating \(v\). Thus, given the previous
bounds, linear comparison for the base gives the maximum norm \(B_j\)
of derivatives of order \(j\) the bound
\(B_j(t)\le C_j\int_0^t(1+B_j(u))\,du\), with \(C_j\) independent
of \(e\). Iteration bounds \(B_j\) on the full slab. Between two
cutoffs below \(\eta\) the extra base integral on the smaller
cutoff solution costs \(C B_2^* \max(e,e')^{2-p}\), where \(B_2^*\)
is the common Hessian bound. The finite remainder and source have a
common Lipschitz bound independent of the cutoff. Linear comparison
and iteration give uniform convergence of the values. Uniform bounds
through every order give uniform convergence of each lower phase
derivative by differentiating with finite differences on coordinate
segments and using the next derivative bound for the error. The
paired small mark integral is uniformly negligible by the Hessian
bound. Passing in the transport integral on flights, with continuous
limits on compact sets, gives \eqref{ratio:feedback} pointwise and
the stated time regularity. The frozen \(c[u]\) is Borel, even and
in the required interval.

\paragraph{The contact inequalities.}\label{ratio:contact}
For \(i\in\{-1,1\}\) maximize
\[
 i\big(u(t,x,v)-f(t,y,z)\big)-P(|x-y|^2+|v-z|^2)-B(t,x,v)
\]
on \(t\in[1/4,1]\), \(|x|,|v|\le3/4\), \(|y|,|z|\le7/8\).
Suppose the maximum is greater than \(4\varepsilon\). At a maximizing
point \(t>1/4\), \(|x|,|v|<5/8\), and the sum of squares is at most
\(1/P\). Hence \(y,z\) are also interior, and the modulus assumption
and the approximation give \(i(u-\widehat f)(t,x,v)>2\varepsilon\).
Moving both positions at their respective velocities gives a
nonnegative derivative from the past at the maximum, also at \(t=1\).
Consequently, with \(u,f\) evaluated at the two states,
\begin{equation}\label{ratio:drift}
 i(Tu-Tf)\ge TB+2P(x-y)\cdot(v-z)\ge -C .
\end{equation}
The cross term is at least \(-1\). For \(|w|\le l\) one may shift
\(v\) alone, \(z\) alone, or both by \(w\) and by \(-w\) within the
test region. Adding the two maximum inequalities in each case gives
\begin{equation}\label{ratio:contact-bounds}
 \begin{aligned}
 iD_wu &\le (2P+C)|w|^2,\qquad -iD_wf\le 2P|w|^2,\\
 i(D_wu-D_wf)&\le C|w|^2 .
 \end{aligned}
\end{equation}
Only the barrier and square penalty are differentiated in velocity.

\paragraph{Bounding the difference of the two operators.}\label{ratio:operators}
At each mark let \(k\) be the density for \(f\) and \(k'\) its
clipped value as above. On \(2\eta\le |w|\le l\) the selector chooses
a minimizer of \(a\,iD_wu\) over \(a\in[\lambda',\Lambda']\)
whenever \(|D_wu|\ge\delta/(2\varepsilon)\). Otherwise its excess
over \(k'iD_wu\), after including \(\nu_p\) on the selected term,
is bounded by \(C(\delta/\varepsilon)\nu_p\). The integral of this
bound is at most \(C\delta\eta^{-p}/\varepsilon\le C\). Pointwise,
\[
 \begin{aligned}
 i(k'D_wu-kD_wf)
 &=\min(k,k')i(D_wu-D_wf)+(k'-k)_+ iD_wu+(k-k')_+(-iD_wf)\\
 &\le C |w|^2\big(L_0\nu_q+(P+1)H_{\theta,\theta'}\big).
 \end{aligned}
\]
Its upper bound integrates to at most
\(C+C(P+1)\mathcal D(\theta,\theta')\le C'\).
On \(0<|w|<2\eta\) the two individual upper bounds in
\eqref{ratio:contact-bounds} give an upper cost
\(C(P+1)(2\eta)^{2-p_+}\le C\) on every truncation.
On \(|w|>l\) the range and \(p_->0\) give a fixed tail bound.
In these estimates it suffices to bound the actual paired
difference by the displayed measurable majorants and integrate. The clipped
values are used only in pointwise inequalities. Evenness and the
assumed Lebesgue truncations justify pairing, with factor \(1/2\),
without a separate measurability requirement on a clipped section.
Taking the two prescribed principal values and using
\eqref{ratio:feedback} gives
\(i(Tu-Tf)\le C''+1-M_0\), since \(iS((u-\widehat f)/\varepsilon)=1\).
The constants here and in \eqref{ratio:drift} involve only
\(d,p_-,p_+,L_0\) and fixed cutoffs. Choosing \(M_0>C''+1+C\) yields
a contradiction. Apply the two maximum bounds on the diagonal
\(y=x,z=v\) in \(\overline U\).
\end{proof}

\subsection{Persistence of a positive exponent}\label{ratio:persist}

\begin{proposition}\label{ratio:joint}
Suppose \(E(\theta_0,\beta)\) at
\(\theta_0=(p,\lambda_0,\Lambda_0)\). For each \(0<\alpha<\beta\)
there is a relative neighborhood of \(\theta_0\) in \(\mathcal P\)
on which \(E(\theta,\alpha)\) holds with a common constant, using
the order of \(\theta\) in its distance. Consequently \(H\) persists
locally with a common exponent and bound.
\end{proposition}
\begin{proof}
Use a compact neighborhood of \(\theta_0\) with \(p_->\beta\).
Write \(\theta=(q,\lambda,\Lambda)\) there and let
\(\kappa=\min(1,p_-)\). First restrict to full-slab solutions with
bounded continuous phase derivatives of every order and continuous
time derivative, with Borel multipliers. Only their data norms on
\(D,Q\) enter the estimate. Normalize \(\mathcal N(f,h)=1\), omitting
the trivial zero case. On
\[
 W=(1/4,1]\times B_{3/4}\times B_{3/4},\qquad
 m(z)=\min(t-1/4,3/4-|x|,3/4-|v|)^{1/\kappa}
\]
define
\[
 J=\sup_{z\ne z'\in W}
     \min(m(z),m(z'))^\alpha
     \frac{|f(z)-f(z')|}{d_q(z,z')^\alpha}.
\]
For any one member this is finite by the bounded first derivatives
on \(\overline W\) and \(|z-z'|\le4d_q^\kappa\) for \(d_q\le1\)
there. The margin is bounded below on \(U\), so a uniform bound for
\(J\) suffices.

\paragraph{Rescaling and the exterior values.}\label{ratio:rescale}
If no neighborhood admits such a bound, there are
\(\theta_n\to\theta_0\) and solutions with \(J_n\to\infty\).
Suppress \(n\), and take a pair \(z_0=(t_0,x_0,v_0),z_1\) giving at
least \(J/2\) with \(z_0\) later or tied. Put \(r=d_q(z_0,z_1)\)
and \(m_*=\min(m(z_0),m(z_1))\). Then
\[
 |f(z_0)-f(z_1)|\ge (J/2)(r/m_*)^\alpha,\qquad r/m_*\longrightarrow0
\]
by the range bound. For fixed \(L\ge4\) let \(a=Lr\),
\(N=J(a/m_*)^\alpha\) and
\[
 \begin{aligned}
 Z(t,x,v)&=(t_0+a^q(t-1),\,x_0+a^q(t-1)v_0+a^{1+q}x,\,v_0+av),\\
 g_0(t,x,v)&=(f(Z(t,x,v))-f(z_0))/N,\qquad
 g=g_0\,\mathbf 1_{\{|v|\le3\}} .
 \end{aligned}
\]
Throughout \(D\) the old time and position stay in their original
domain for large \(n\). Indeed on
\(\mathcal B=[0,1]\times\overline B_1\times\overline B_3\) every
coordinate block changes from the center by at most \(C a^\kappa\),
so each unpowered margin is at least \(m_*^\kappa-Ca^\kappa\).
Time stays at or below \(t_0\), and time and position in \(Z\) are
independent of the new velocity. The image of \(\mathcal B\) thus
lies in \(W\) with \(m\ge c m_*\). The drift terms cancel to give
\(d_q(Z(z),Z(z'))=a d_q(z,z')\). The definition of \(J\), also used
with reference point \((1,0,0)\), gives
\begin{equation}\label{ratio:scaled-bounds}
 \sup_D |g|\le C_1,\qquad
 |g(z)-g(z')|\le C_1 d_q(z,z')^\alpha\quad(z,z'\in\mathcal B).
\end{equation}
The constants are independent of \(L\) for \(n\) sufficiently large
depending on \(L\). The preimage \(u_1=(t_1',x_1',v_1')\) of \(z_1\)
satisfies
\begin{equation}\label{ratio:separation}
 \begin{gathered}
 0\le 1-t_1'\le L^{-q},\qquad |x_1'|\le L^{-1-q},\qquad
 |v_1'|\le L^{-1},\\
 |g(1,0,0)-g(u_1)|\ge \tfrac12 L^{-\alpha}.
 \end{gathered}
\end{equation}

The transport of \(g_0\) acquires a factor \(a^q/N\), and changing
the old mark to \(aw\) cancels \(a^q\) in the jump term, including
in the radial limit. Hence the pulled-back multiplier has the same
bounds and the source has norm at most
\(a^q/N=a^{q-\alpha}m_*^\alpha/J\le1/J\).
For \(g\), the change to the source on \(Q\) concerns only marks
\(|w|>2\). Up to \(|w|\le m_*/(8a)\) the shifted velocity is still
in \(W\) in the old variables, with margin \(m\ge c' m_*\), since
\(a=o(m_*)\) and \(m_*\le m_*^\kappa\). The estimate defining \(J\)
between the center and shifted state gives
\[
 |g_0(t,x,v+w)|\le C_1+C|w|^\alpha .
\]
Integration from radius two costs a fixed constant since
\(p_->\alpha\). Farther than \(m_*/(8a)\), use \(2/N\), with cost
\[
 C(a/m_*)^q/N=C(a/m_*)^{q-\alpha}/J .
\]
All modified integrals exist because the alterations are away from
zero, with Borel coefficients and smooth original values. No
regularity of \(g\) at \(|v|=3\) is required. Fix \(C_2\ge1\)
independent of \(L\) bounding both the range norm and source norm
of \(g\).

\paragraph{Contradiction at the original triple.}\label{ratio:smooth-stability}
The function \(f_*=(g+C_2)/(2C_2)\) has range in \([0,1]\) and
source norm at most one. At equal times in the compact box of
Lemma~\ref{ratio:transfer}, \eqref{ratio:scaled-bounds} bounds its
oscillation by \(C_3(|x-y|^2+|v-z|^2)^{\alpha/(2(1+p_+))}\) at
phase distances at most one. For fixed sufficiently large \(L\), put
\(\varepsilon=L^{-\alpha}/(128C_2)\) and fix \(P\) large enough for
this modulus. Then \(P\mathcal D(\theta_n,\theta_0)\to0\), so
Lemma~\ref{ratio:transfer} yields a solution at \(\theta_0\) with
data norm at most \(1+M_0\) and error at most \(4\varepsilon\) on
\(\overline U\). Both pulled-back points belong to \(\overline U\)
by \eqref{ratio:separation} for large \(L\), since \(q\ge p_->0\).
Their \(d_p\) distance is at most
\[
 \max\{L^{-q/p},\, L^{-1},\, L^{-(1+q)/(1+p)}\}\le 2/L
\]
for large \(n\) at this fixed \(L\), because the later velocity
vanishes and \(q\to p\). Hence \(E(\theta_0,\beta)\) and
\eqref{ratio:separation} imply
\[
 \frac{L^{-\alpha}}{4C_2}
 \le 8\varepsilon+C_E(1+M_0)(2/L)^\beta .
\]
Here \(8\varepsilon=L^{-\alpha}/(16C_2)\), so choosing \(L\) large
enough before taking \(n\) large contradicts \(\beta>\alpha\).
This proves the uniform estimate for the smooth subclass.

\paragraph{Recovery of the pointwise class.}\label{ratio:rough}
At each triple in the resulting neighborhood let
\(F=\mathcal N(f,h)>0\) for an arbitrary admissible solution. Apply
Lemma~\ref{ratio:transfer} at unchanged parameters to
\((f+F)/(2F)\). A suitable \(P\) exists at every accuracy by uniform
continuity on the stated compact box, and \(\mathcal D=0\). The
smooth subclass estimate just proved applies to its approximants
with data norm at most \(1+M_0\) uniformly. Passing to the limit at
each pair and multiplying by \(2F\) proves \(E(\theta,\alpha)\).
The case \(F=0\) follows from the range. Lemma~\ref{ratio:distances}
gives the stated local conclusion for \(H\).
\end{proof}

\subsection{The critical ratio}\label{ratio:critical}

\begin{lemma}\label{ratio:factor}
For each fixed \(p\), simultaneous multiplication of the two bounds
by any \(c>0\) preserves the set of exponents in \(E\).
\end{lemma}
\begin{proof}
Assume \(E((p,\lambda,\Lambda),\alpha)\) and consider a solution
with bounds \(c\lambda,c\Lambda\). Take two points of \(U\), with
the later or tied point \((t_*,x_*,v_*)\), and use
\[
 (t,x,v)\longmapsto
 (t_*+A(t-1),\,x_*+A(t-1)v_*+ABx,\,v_*+Bv),
 \qquad A=B^p/c ,
\]
where \(0<B<1/4\) is fixed small enough that \(A<1/4\). This maps
\(D\) into \(D\) and \(Q\) into \(Q\), since the change of position
is at most \(A/2+AB\). The transport acquires factor \(A\), the
source the same factor and the old multiplier factor \(AB^{-p}=1/c\)
under the change of old mark to \(Bw\). Lebesgue truncations and
radial limits transform by this dilation, and the full coefficient
is composed with a nonsingular affine change. At sufficiently small
original \(d_p\) distance the preimages are the top center and a
point in \(\overline U\), with distance at most the old one times
\(\max(A^{-1/p},B^{-1},(AB)^{-1/(1+p)})\), by cancellation of the
flight from \(x_*\). Apply \(E\) there and use the data bound for
larger distances. Interchanging the pairs with factor \(1/c\) gives
the reverse direction.
\end{proof}

\begin{lemma}\label{ratio:equal}
At bounds \(1,1\) the estimate \(H\) holds for every \(p\in(0,2)\).
\end{lemma}
\begin{proof}
Use the position-data test of \S\ref{core:test} with the constant
row. Its time-one values are limits, separately for each test, of
expectations of the same initial function \(\psi(X_1)\) under the
reversed finite law of \S\ref{core:law}, by \S\ref{core:sm}.
At cutoff \(e<1\), split off the marks in \(1<|w|<2\) of rate
\(m=\int_{1<|w|<2}\nu_p(w)\,dw\). The two lists are independent,
as the constant survival factor splits and ordering their union
recovers the full list integral. The event of just one annular
mark in the whole unit interval with time \(u\in[0,1/2]\) has
probability \(m\exp(-m)/2\), by integrating its constant rate
density. Given this event, its mark has density \(m^{-1}\nu_p\)
on the annulus independently of the time and other list.

Fix the remaining list and this time. The terminal position from
\((0,0)\) is an additive shift minus \((1-u)w\) under reversed
flight. The start \((y,0)\) adds \(y\). Expressed in mark coordinates
these laws differ by translation of size at most \(2|y|\). For
\(|y|\le1/16\) both densities on \(5/4<|w|<7/4\) are at least
\(m^{-1}2^{-d-p}\). Their common mass there has a fixed positive
lower bound \(\xi\). Removing that equal submeasure bounds the
conditional difference of expectations of a \([0,1]\)-valued
test by \(1-\xi\). The bound one elsewhere gives a uniform bound
\(1-\xi m\exp(-m)/2<1\), retained as \(e\downarrow0\). This
precludes the failure alternative of \S\ref{core:test}.
\end{proof}

\begin{proposition}\label{ratio:threshold}
For each \(d\) define
\[
 K_d(s)=\inf\{K\ge1: H \text{ fails at } (2s,1,K)\},
 \qquad \inf\varnothing=+\infty .
\]
Then \(K_d\) is lower semicontinuous on \((0,1)\), takes values in
\((1,+\infty]\), and \(H\) holds at \((2s,\lambda,\Lambda)\)
exactly when \(\Lambda/\lambda<K_d(s)\).
\end{proposition}
\begin{proof}
Lemmas~\ref{ratio:distances} and \ref{ratio:factor} reduce the claim
to \((1,K)\). At fixed order the failure set is upward closed by
inclusion of the classes. It is relatively closed by
Proposition~\ref{ratio:joint} and omits \(1\) by
Lemma~\ref{ratio:equal}. Thus a nonempty failure set contains
its finite infimum, which exceeds one. For finite \(m\ge1\),
\(\{s:K_d(s)\le m\}\) is exactly the failure set at \((2s,1,m)\)
in \(s\) and is relatively closed by the same joint persistence.
For \(m<1\) the set is empty.
\end{proof}

\begin{corollary}\label{ratio:tests}
The criterion of Proposition~\ref{ratio:threshold} has the joint
neighborhood bound of Proposition~\ref{ratio:joint}. At every
failing pair, including a finite endpoint, the full-space
homogeneous tests of \S\ref{core:test} have supremum absolute
spatial gap one at time one at every positive radius. There are
also such homogeneous examples with positive gaps tending to one
inside \(U\) at times \(t_n\in(1/2,1)\), velocities zero and
positions zero and \(y_n\) with \(0<|y_n|<1/2\), \(y_n\to0\).
At regular pairs the test supremum is \(O(r^\alpha)\) as
\(r\downarrow0\) for some \(\alpha>0\).
\end{corollary}
\begin{proof}
For regular parameters apply \(H\) to the tests with data norm
at most one and pass to top time by continuity. For failure use
\S\ref{core:test} with \(0<|y_n|<1/(n+2)\) and deficits less
than \(1/(n+2)\). When necessary, reflect \(x,v,w\) simultaneously
through the origin in the equation, and translate in \(x\) on
the full space, to interchange the two starts. In detail,
\(u(t,y_n-x,-v)\) takes at \(x=0,y_n\), \(v=0\) the old values
in reverse order. Its row is \(a(t,y_n-x,-v,-w)\) and its initial
position function is \(\psi(y_n-x)\), preserving the test class.
Continuity at one for each test allows a common time for its two
observations strictly below one and above \(1/2\), at a further
loss less than \(1/(n+2)\).
\end{proof}

\subsection{A stationary obstruction to large exponents}\label{ratio:bands}

\begin{proposition}\label{ratio:exponent}
For fixed \(d\) and \(0<p=2s<2\) there are \(C_*,K_0<\infty\)
depending only on \(d,p\) such that for \(K\ge K_0\) every Euclidean
exponent in \(H\) at \((p,1,K)\) is at most \(C_*/K\).
\end{proposition}
\begin{proof}
Let \(R=128\), \(0<\beta\le p/2\), \(n\ge1\) an integer and
\(r_j=R^{j-n}\) for \(0\le j\le n+2\). Put \(M=r_{n+2}^\beta\).
Take nonnegative smooth radial cutoffs \(\psi,\varphi\) bounded
by one. Require \(\psi(0)=1\), \(\operatorname{supp}\psi\subset B_1\),
and \(\varphi\) supported in \(1/2<|v|<3/2\) and equal to one for
\(3/4\le |v|\le5/4\). Define
\[
 F(x,v)=r_0^\beta\psi(v/r_0)\cos(\pi x_1/r_0^{1+p})
         +\sum_{j=1}^{n+2}(-1)^j r_j^\beta\varphi(v/r_j).
\]
The velocity supports are disjoint, so \(|F|\le M\). All phase
derivatives are bounded for each test.

\paragraph{Size of the required correction.}\label{ratio:residual}
Take a smooth nonincreasing radial cutoff \(\chi\) in \([0,1]\),
one through radius one and zero from radius two, and set
\[
 \zeta_0(v)=\chi(v/r_0),\qquad
 \zeta_j(v)=\chi(v/r_j)-\chi(v/r_{j-1})\quad(1\le j\le n).
\]
The nonnegative weights sum to \(\chi(v/r_n)\). On
\(\operatorname{supp}\zeta_j\) we have \(|v|\le2r_j\), also
\(|v|\ge r_j/R\) for \(j>0\), and \(|F(x,v)|\le r_j^\beta\).
There is \(C_0=C_0(d,p)>0\), independent of \(j,n,\beta\), with
\[
 G=v\cdot\nabla_x F-L_p^1 F,\qquad
 |G|\le C_0 r_j^{\beta-p}\quad\text{on }\operatorname{supp}\zeta_j .
\]
Indeed the transport vanishes there for \(j>0\) and has this bound
at \(j=0\) by \(|v|\le2r_0\). In the velocity ball of radius
\(r_j/(4R)\) about such a \(v\) only scale \(j\) and possibly the
preceding scale can occur, since for \(j>0\) all norms are at least
\(3r_j/(4R)\) and in every case they are less than \(3r_j\).
Thus the velocity Hessian is bounded by \(C r_j^{\beta-2}\), allowing
a factor \(R^2\) for the preceding scale. The paired integral on
the ball costs at most
\(C r_j^{\beta-2}\int_0^{r_j/(4R)} t^{1-p}\,dt\).
For the remaining marks the three values in the second difference
are bounded by \(C(r_j+|w|)^\beta\), since any noncentral annulus has
norm at least half its scale and \(r_0\le r_j\). The cost is bounded
by \(C\int_{r_j/(4R)}^\infty t^{\beta-1-p}\,dt\le C' r_j^{\beta-p}\)
using \(p-\beta\ge p/2\). For each test \(G\) is smooth with bounded
phase derivatives, by the same paired small mark estimate for each
derivative and boundedness of the derivatives on the tail. The
transport factor is multiplied by a derivative supported in
\(|v|\le r_0\).

\paragraph{Producing both signs by even marks.}\label{ratio:row}
For each \(0\le j\le n\), let \(i_+\) be the even and \(i_-\) the
odd member of \(\{j+1,j+2\}\). Take a smooth radial \(0\le\vartheta\le1\)
supported in \(7/8<|w|<9/8\), one for
\(15/16\le|w|\le17/16\). Set
\[
 \vartheta_{j,\pm}(w)=\vartheta(w/r_{i_\pm}),\qquad
 J_{j,\pm}(x,v)=\int (F(x,v+w)-F(x,v))
                   \vartheta_{j,\pm}(w)\nu_p(w)\,dw .
\]
For \(|v|<3r_j\), both \(v+w\) and \(v-w\) have value
\(\pm r_{i_\pm}^\beta\) on the corresponding mark support, because
\(1/8+3/R<1/4\). The starting value has absolute value at most
\(r_j^\beta\). The change in the indicated direction is at least
\((R^\beta-1)r_j^\beta\ge\beta(\log R)r_j^\beta\), and the integral
of the bump against \(\nu_p\) is at least
\(c r_{i_\pm}^{-p}\ge c R^{-2p}r_j^{-p}\). Therefore
\[
 \pm J_{j,\pm}\ge c_0\beta r_j^{\beta-p}
\]
throughout this open neighborhood of the weight support, with
\(c_0=c_0(d,p)>0\). Put \(A_j=C_0r_j^{\beta-p}\) and
\[
 a(x,v,w)=1+\sum_{j=0}^n\zeta_j(v)
 \left(\frac{A_j+G(x,v)}{2J_{j,+}(x,v)}\vartheta_{j,+}(w)
       +\frac{A_j-G(x,v)}{-2J_{j,-}(x,v)}\vartheta_{j,-}(w)\right).
\]
Define each weighted term on that neighborhood and extend it by
zero outside. The denominator bounds there and strict inclusion
of the weight support ensure smoothness and bounded phase derivatives
for the fixed test. The quotients are nonnegative on the weight
support and bounded by \(C_1/\beta\), with \(C_1=C_0/c_0\).
The two mark supports for each \(j\) are disjoint and the weights
sum to at most one. Hence \(1\le a\le1+C_1/\beta\). This even
multiplier is one near mark zero. The two corrections integrated
against the increments of \(F\) give
\(\zeta_j((A_j+G)/2-(A_j-G)/2)=\zeta_j G\). Thus
\[
 v\cdot\nabla_x F-L_p^a F=(1-\chi(v/r_n))G .
\]
As \(r_n=1\), the right side vanishes throughout \(Q\).

\paragraph{The exponent bound.}\label{ratio:quotient}
Fix \(C_2\ge\max(1,2C_1)\) and take
\(\beta=C_2/K\) for \(K\ge K_0=\max(2,2C_2/p)\).
Then \(1+C_1/\beta\le K\) and \(f=(F+M)/(2M)\) is an admissible
stationary homogeneous solution in \([0,1]\). At time \(3/4\) and
velocity zero, the positions zero and \(r_0^{1+p}e_1\), where
\(e_1\) is the first coordinate vector, belong to \(U\) and have
value gap \(r_0^\beta/M=R^{-(n+2)\beta}\). At fixed \(K\) their
Euclidean distance is \(R^{-n(1+p)}\), so the quotient for exponent
\(\alpha>\beta/(1+p)\) diverges as \(n\to\infty\). This proves the
claim with \(C_*=C_2/(1+p)\).
\end{proof}

\section{Concentration at low orders}\label{low:start}

\begin{proposition}\label{low:result}
Suppose either \(d=1,\ 0<s<(7+\sqrt{217})/28\), or
\(d=2,\ 0<s<5/6\). For some fixed \(0<\lambda\le\Lambda<\infty\)
there are examples on the full slab, with \(0\le f_N\le1\),
all phase derivatives bounded and continuous for each \(N\),
continuous time derivative and uniformly bounded sources, such that
\[
 f_N(3/4,0,v_N)-f_N(3/4,Y_N,v_N)\ge1/2,\qquad
 |v_N|\le1/8,\qquad 0<|Y_N|\le1/N .
\]
Here \(N\) runs through sufficiently large multiples of a fixed integer.
The multipliers are even with bounds \(\lambda,\Lambda\).
Thus the interior estimate fails for this pair.
\end{proposition}

We construct a law of motion and a small translate of it. Concentration
will make the two laws almost disjoint, both at the terminal time and on
average in time. The quantitative requirement is that the integrated
overlap times the maximum additional jump rate tend to zero. We can
then replace both history dependent rates by one smooth additional rate
in the expectation identities used to produce the examples.

Symmetric trials, the use of one earlier velocity at several scales,
and projection of the jump rates already appear in
\cite[\S\S2, 4 and 5]{Jin}. There the comparison motion uses only the
base jumps after translation. Here both motions use the control.
With fewer coordinates we need more information from each period.
We divide the period into short flights and correct an integer
displacement between them. In part of the one-dimensional range
the count for one motion still falls short. There we choose the
velocity translation to exclude simultaneous alignments and estimate
the two counts together.

The two observations to keep in mind are the velocity and the position
extrapolated along a free flight to a prescribed time. Both will be close
to lattices at many scales. At some scales a recent disturbance spoils the
velocity test. An earlier velocity can then constrain the present position.
Sections~\ref{low:align} and~\ref{low:past} give the two counts.
The exponents in Section~\ref{low:par} are chosen so that the volume
bound in Section~\ref{low:volume} compensates for the growing jump rate.

\subsection{Parameters}\label{low:par}

Throughout this section \(a=1/p=1/(2s)\) denotes an exponent. We use
\(a_N\) for the multiplier of the example. Write \(a_0=(\sqrt{217}-7)/12\),
so \(1/(2a_0)=(7+\sqrt{217})/28\). We have \(a>a_0\) in
dimension one and \(a>3/5\) in dimension two. Choose
\[
 \begin{gathered}
 0<\delta<10^{-5},\qquad b\in(0,3/8)\cap\mathbb Q,\qquad
 c=a-1/2+b/2-8\delta,\qquad J=2c+b,\\
 c-b>100\delta,\qquad J>a.
 \end{gathered}
\]
In particular \(c<a,\ c+b<1+a\). We specify two cases.

\emph{Direct estimate.} In dimension two and also in dimension one for
\(a>2/3\), require \(dJ>1\). This is possible by taking \(b\) just
below \(\min(2a-1,3/8)\) and then \(\delta\) sufficiently small.
Indeed the limiting value of \(J\) is \(6a-3\) for \(a\le11/16\)
and \(2a-1/4\) for \(a\ge11/16\), greater than both \(a\) and \(1/d\)
in the respective ranges for this case. A strict choice \(b<2a-1\)
leaves \(c-b>0\) at \(\delta=0\).

\emph{Paired estimate.} In dimension one for \(a_0<a\le2/3\), require
\[
 j_*=\frac{1+2a}{2+a},\qquad j_*<J<\min(j_*+10^{-4},6a-3).
\]
The difference \(6a-3-j_*=(6a^2+7a-7)/(2+a)\) is positive.
At \(\delta=0\) any interior value gives
\(b=(J-2a+1)/2\in(0,2a-1)\), where \(2a-1\le1/3\).
Here \(j_*-a=(1-a^2)/(2+a)>0\).
Choose a rational \(b\) in this open range of admissible choices
and then a sufficiently small \(\delta>0\), keeping all strict inequalities.

\paragraph{Constants for counting intervals.}\label{low:par2}
The target is a saving of more than one power of \(B\) per level
on average in the overlap estimate. Here \(B\) will be the base of
the geometric scales. A usable level gives a nominal gain \(J\) per
coordinate. On an interval of levels affected by one disturbance,
\(\gamma\) measures the gain from using an earlier velocity.
We retain a smaller rate \(r\) after allowing for losses at the
ends of the interval. In the paired case we need \(J+r>1\).
Put
\[
 \begin{gathered}
 H=1+a,\quad \mu=1-1/H,\quad \gamma=(J-a)/H,\quad
 C_0=5+\lceil c\rceil,\\
 C_a=a(1+\gamma),\quad C_b=(J-a)(1+C_0/H)+c+\delta .
 \end{gathered}
\]
The constants \(C_a,C_b\) account for a change in the starting level
and a fixed loss from rounding in \eqref{low:floor}.
In the direct case take \(r=\gamma/2\).
In the paired case \(\gamma>1-J\) by \(J>j_*\), so choose
\[
 1-J<r<\min(\gamma,1-J+10^{-5}).
\]
In this case
\begin{equation}\label{low:adjconst}
 0.864<J<0.876,\qquad C_a<0.84,\qquad C_b<2,\qquad
 J+\frac{r}{\mu+r/J}<1+r .
\end{equation}
Indeed \(a_0>0.644\) by squaring, and \(j_*\) increases up to
\(7/8\) on this interval. Hence \(J-a<0.232,\ c<0.4,\ C_0=6\).
The two bounds for \(C_a,C_b\) follow with \(H>1.644\) and
\(a\le2/3\). Also \(\mu+r/J>0.391+0.124/0.876>0.53\) and
\((1/0.53-1)r<1-J\), giving the last inequality.

In both cases fix an integer \(K_c\ge2\) so large that
\(K_c(\gamma-r)>2J\). Write \(\chi=\min(r,\gamma/K_c)>0\).
Thus \(\chi\) also allows for an interval on which only a fraction
\(1/K_c\) of the length is guaranteed in the count.
Take a large positive integer \(L\), set \(D_0=L^3>10(a+2)L\),
and take \(B\) a sufficiently large power of two with \(\log_2 B\)
a multiple of the denominator of \(b\). Write
\[
 \begin{gathered}
 P=B^b=2^{m_0},\qquad M=40\log_2 B,\qquad
 \epsilon=B^{-c-4\delta},\qquad e=B^{-c-6\delta},\\
 h_j=B^{-j},\quad u_j=B^{-aj},\quad A_j=h_j u_j,\quad
 \Delta_j=h_j/P,\qquad \pi_j=\Delta_j u_j=A_j/P\qquad(j\ge1).
 \end{gathered}
\]
In a period \(h_j\) there are \(P\) pulses spaced by \(\Delta_j\),
each with \(M\) ordinary trials and a possible correction.
The velocity mesh \(u_j\) gives position meshes \(A_j\) over a period
and \(\pi_j\) over one spacing. The tolerance \(\epsilon\) controls
activation of a trial and the smaller \(e\) controls alignment errors.
Thus \(P\mid B,\ P^2<B\). All choices of \(L\) precede the choice
of \(B\), which precedes taking \(N\) large through multiples of \(L\).
When estimating the choice of \(B\), constants and little-oh bounds
are uniform in \(N\) and in the levels, with the earlier parameters fixed.
Later constants allowed to depend on \(B\) are still independent of \(N\)
unless otherwise indicated.

\subsection{A controlled motion}\label{low:law}

Use the elementary integration and finite law facts of
Sections~\ref{core:int} and~\ref{core:law}.
All countable independent samples here can be realized by partitioning
the digits of one uniform number on \([0,1]\) in base two into countably
many disjoint infinite subsequences. Finite prescribed digits have the
fair product law by counting dyadic intervals, ignoring their null
endpoints. Each subsequence therefore gives a uniform number and all
finite subfamilies have the product law, first on dyadic boxes and
then on Borel sets. Indeed, for any finite measure the class of sets
approximable in symmetric difference by an algebra is closed under
complements and countable unions, by first taking finite unions.
Use the sum of the measures to extend equality on an algebra.
This argument on finite cylinder sets gives independence of disjoint
groups, so conditioning on specified groups below means integrating the
others in their product laws. Discrete counts use intervals of their
prescribed probabilities. A bounded probability density on a box can
be sampled by repeated independent uniform draws in the box and below
a constant envelope, accepting under the density. Its acceptance
probability is positive and summing the geometric series gives the
desired law. These constructions cover each finite shell or trial below.

\paragraph{Base jumps.}\label{low:base}
In path time \(I=[t_0,1]\), \(t_0=1/4\), take \(X_{t_0}=0\),
\(V_{t_0}\) uniform on \([-1/16,1/16]^d\), and
\(X_z=-\int_{t_0}^z V_\tau\,d\tau\). Jumps add their marks to \(V\).
Use independent Poisson clouds on
\(u_{i+1}<|w|\le u_i,\ i\ge1\), with intensity \(dt\,\nu(dw)\), where
\[
 \nu(dw)=\lambda {\bf1}_{0<|w|\le u_1}|w|^{-d-p}\,dw .
\]
Take \(\lambda>0\) small enough that the rate in shell \(i\) is at
most \(B^{-100}/h_i\). Indeed scaling by \(u_i\) gives a fixed finite
shell integral times \(\lambda u_i^{-p}=\lambda/h_i\).
Here a finite Poisson cloud of total mass \(m\) uses count law
\(\exp(-m)m^n/n!\) and, given the count, independent points
with the normalized intensity, taking an empty cloud for zero mass.
On disjoint pieces of masses \(m_i\) the count generating function
is \(\exp(\sum_i m_i(z_i-1))\) by conditioning on the total,
and given these counts the locations in each piece are independent
with their respective normalized laws, by grouping the samples.
Thus disjoint pieces give independent clouds. All radial bounds use Euclidean norm. Coordinate estimates below
apply separately in every coordinate.

For the signed sum in a shell in one coordinate the final second moment
is at most \(B^{-100}u_i^2/h_i\) by centering and independence of the
marks given the count. On a finite time grid ending at 1, the probability
of exceeding \(y>0\) in absolute value is at most this bound divided
by \(y^2\). On each first crossing event the remaining increment is
independent and centered, so the final square has conditional expectation
at least the square at the crossing. Increasing dense grids suffice
by the finite step paths, with values taken after jumps. Integrating the
minimum of this estimate and one gives an expected supremum at most
\(2B^{-50}u_i/\sqrt{h_i}\). This is summable since \(a>1/2\).
The series thus converges uniformly almost surely, with right continuous
paths and left limits. At a time outside all shell lists the sum is
continuous by uniform convergence. For a finite partial sum the
expectation of either signed exponential at parameter one at time 1
is at most \(\exp(C\int |w|^2\nu(dw))\) by the Poisson series, symmetry
and the quadratic Taylor bound on the unit ball. This is finite by
\(\sum_i u_i^2/h_i<\infty\). The same grid argument applies to each
exponential since independent centered remaining increments have
exponential mean at least one. Passing to strict crossings of the
uniform limit bounds the tail of the supremum of the base motion by
\(C(B)e^{-y}\).

\paragraph{Clocks and trials.}\label{low:schedule}
Partition levels \(1,\ldots,N\) into successive blocks of \(L\).
For a block ending at \(m\) choose an independent uniform offset
\(\theta\in[0,h_{m-L+1})\). Use the same offset for all coordinates.
Level \(j\) in the block has periods starting at
\(A\in\theta+h_j\mathbb Z\) and nominal pulses at
\(T_k=A+k\Delta_j,\ 0\le k<P\). The pulses at any one nominal
time \(b_0\) in a block form a cluster. The nominal mesh is \(h_m/P\).
Since \(P\mid B\), every coarser pulse is at a period start of
each finer level of this block.

A cluster occupies \([b_0,b_0+\tau_m]\), \(\tau_m=h_{m+D_0}\).
Divide it into \(L(M+1)\) equal cells, in order by level and then
trial, with vacant cells for missing levels. The \(M+1\) consecutive
cells of a scheduled level are its slot. In each such cell reserve
a trial window centered at its midpoint of length \(h_{m+K_cD_0}\).
For large \(B\) it lies in the middle third and distinct windows
in this cluster have separation at least \(h_{m+D_0+1}\), since
\(M=40\log_2 B\). Different clusters of the block are disjoint.
Use independent Poisson clocks of rate \(B^{20}/h_{m+K_cD_0}\)
in these windows. Only the first arrival is used.
Equivalently, sample presence with probability \(1-\exp(-B^{20})\)
and independently a potential time with the conditional first-arrival
law given presence. Give even an absent trial such a time.
Sample clocks, signs and noises also for unused trials and full
periods on either side. Only periods starting at \(A\ge t_0\) act on
the path and only through time 1. Offsets, initial velocity, base and
the independent draws for trials are independent before applying these
rules. One can index the draws by integer period, pulse and trial,
scaling the times according to the schedule. Ties of independent
continuous times have probability zero. Fix deterministic tie rules
for all comparisons.

\paragraph{Scalar decisions in a vector mark.}\label{low:rule}
On every first arrival used by the path, in each coordinate add
a chosen representative times a fair sign plus uniform noise on
\([-B^{-a-5}u_j,B^{-a-5}u_j]\). Signs and noises are fresh and
independent across coordinates and trials. Use zero representative
in a coordinate whenever inactive, retaining its noise even if all
coordinates are inactive. We describe the representative in one
coordinate, suppressing that coordinate's index. Write \(h=h_j,\ u=u_j\),
\(\Delta=\Delta_j,\ \pi_*=\pi_j\).

For a frozen target coset modulo \(u\), use up to the first \(M\)
trials of the pulse. At each such ordinary trial take the least
absolute representative after subtracting the sum of earlier signed
representatives in this pulse, ignoring noises. Stop using ordinary
representatives at the first plus or first missing active arrival.
A plus realizes the target modulo \(u\). The last trial is reserved
for a possible integer correction.

At the beginning \(R_0\) of the slot of the initial pulse set
\[
 x_0=X_{R_0}+(R_0-A)V_{R_0}
\]
with incoming values. Use the target \(x_0/h-V_{R_0}+u\mathbb Z\)
and no integer correction. Let \(v_0\) be the incoming velocity
plus the sum of the signed representatives of this pulse, and put
\(\ell(z)=x_0-(z-A)v_0\). On success \(\ell(A+h)\in A_j\mathbb Z\).

The following integer records the change in the intercept of a flight
line in units of \(\pi_*=\Delta u\). A change of velocity by an
integer multiple of \(u\) at time \(A+k\Delta\) changes the value
extrapolated back to \(A\) by \(k\) times that integer in these units.
We seek divisibility by successively larger powers of two, up to \(P\),
to recover the coarser position mesh \(P\pi_*=A_j\).
The estimates in Lemma~\ref{low:segment} allow for noise and timing errors.

Initialize an integer \(I_0=0\). At the slot start \(R_k\) of a
noninitial pulse \(1\le k<P\), called a tick, put
\[
 \widetilde x_k=X_{R_k}+(R_k-T_k)V_{R_k},\qquad
 z_k=\frac{\widetilde x_k-\ell(T_k)}{\Delta}-(V_{R_k}-v_0).
\]
Let \(d'\) be the least absolute representative of \(z_k+u\mathbb Z\).
Enable the ordinary trials for this target if \(|d'|\le\epsilon u\)
and the budget below is open. On ordinary success the signed sum
is \(d'+u d_k\) for an integer \(d_k\). Let \(q(k)\) be the largest
power of two dividing \(k\). If
\[
 I_{k-1}+k d_k\equiv q(k)\pmod{2q(k)},
\]
use representative \(u\) in the last trial. Write \(s_k=\pm1\) for
its sign when used, zero if the correction is absent or unused, and
put \(I_k=I_{k-1}+k(d_k+s_k)\). For a disabled tick or ordinary
failure, omit correction and keep \(I_k=I_{k-1}\).

Set \(K_0=\lceil100/\delta\rceil,\ C_*=100(K_0+1)\).
Disable further representatives of the coordinate in this period if,
after a pulse, their cumulative absolute realized sum
(the sum of absolute values, without noise) exceeds \(C_* M u\).
A single pulse adds at most \((M+1)u\). The decisions in each
trial precede its random sign. At fixed \(N\) there are only finitely
many physical slots. Thus chronological application of these Borel
rules to the uniformly convergent base and the flight integral defines
a measurable path, with unused draws having no effect. Exceptional
null sets of nonconvergence may be assigned arbitrary values. Adding
finitely many shell points preserves convergence.

\paragraph{Envelope and fluctuations of the added motion.}\label{low:env}
The history rate density \(J_{\rm path}(t,w)\) is the sum over physical
trials currently waiting for their first arrival of the clock rate
times the mark density given the preceding decisions. Use the original
history, without advance presence or potential-time information.
The density is even under joint negation by the independent signs
and noises. At most one trial per level acts at a time. Its clock rate
is at most \(B^{20+K_cD_0+L}/h_j\), its mark density is bounded by
\(B^{d(a+5)}u_j^{-d}\), and its marks have \(|w|\le3u_j\).
With a smooth even cutoff \(\psi_0\in[0,1]\) equal to one on the ball
of radius three and zero outside the ball of radius four, take
\begin{equation}\label{low:envelope}
 \begin{gathered}
 H_N(w)=C(B)\sum_{j=1}^N u_j^{-d-p}\psi_0(w/u_j),\qquad
 0\le J_{\rm path}(t,w)\le H_N(w),\\
 \int H_N(w)\,dw\le C'(B) B^N,\qquad
 H_N(w)\le C''(B)|w|^{-d-p}\quad(w\ne0).
 \end{gathered}
\end{equation}
The integral sums \(u_j^{-p}=B^j\). The pointwise estimate sums
a geometric progression up to the finest contributing scale with
\(u_j\ge |w|/4\).

For probability bounds only, condition on offsets, initial state,
base, presence and potential times. At a present physical trial
write \(R\) for the absolute representative plus the noise radius
in a chosen coordinate. A disabled representative at such a trial
is zero but still contributes the noise radius to \(R\).
Put \(R=0\) only for a trial with no physical increment.
The conditional increment \(D_v\) given the preceding signs and
noises is centered and bounded by this predictable \(R\le2u_j\).
Over a period, \(P(M+1)B^{-a-5}u_j<u_j\) bounds all the noises in
one coordinate. Thus the sums of \(R\) and \(R^2\) are at most
\((C_*+4)M u_j\) and \(C M u_j^2\) respectively per period per
coordinate. For predictable real weights \(\omega\) with
\(|\omega|R\le1\), the Taylor bound on the exponential gives by
successive integration
\begin{equation}\label{low:exp}
 \mathbb E\exp\left(\sum\omega D_v-C\sum\omega^2R^2\right)\le1 .
\end{equation}
Indeed each conditional factor before the quadratic subtraction is
at most \(1+C\omega^2R^2\). The expectation in \eqref{low:exp} is under
the stated conditioning. One can choose a different coordinate for
each level, using a single coordinate at each trial. For one fixed
coordinate the squared bounds sum over all periods to at most
\(C M\sum_j u_j^2/h_j<\infty\), uniformly in \(N\). Use weights
\(1\) or \(-1\) until a first crossing and zero thereafter to get
the exponential tail for the added motion. Combining coordinates,
initial velocity and the base tail gives
\begin{equation}\label{low:speed}
 \mathbb P\left(\sup_I |V|_\infty>y\right)\le C(B)\exp(-y/3).
\end{equation}

\subsection{Disturbances at a fixed time}\label{low:disturb}

Fix \(t\in I\), including the possibility \(t=1\).
In this subsection the probability includes the random offsets.
Ignore null coincidences with nominal times. Use
\[
 W_j=[t-10P h_j,t],\qquad
 k_0=\max\big(\{1\le j\le N:t-t_0<10P h_j\}\cup\{0\}\big).
\]
A record at this time consists of the following data. Its score \(S\)
is the sum of all the charges, including those at levels through \(k_0\).
Intervals of levels are integer sets, with length their cardinality.
Their length charges are counted with multiplicity.

\paragraph{Clock intervals and digits.}\label{low:clock}
For a cluster at \(b_0\) in the block ending at \(m\), an index
\(m+2\le j\le N\) is detected if either some potential trial time
is in \(W_j\), or \(j\le m+K_cD_0\) and a trial midpoint \(z\)
of this cluster satisfies \(|t-z|\le12P h_j\). Include all its
scheduled trials, also unused ones. Call a cluster close if it
detects an index or \(|t-b_0|\le2\tau_m\). At most one cluster in
the block is close since \(24P h_{m+2}+6\tau_m<h_m/P\) for large
\(B\). If so, let \(i\) be its coarsest level and \(k\) its largest
detected index, defaulting to \(m\). Write \(P_m\) for the indicator
of \(|t-b_0|\le2\tau_m\). Include \((m,k]\), charging
\[
 k-m+(m-i)+\max(0,D_0P_m-(k-m))=\max(k,m+D_0P_m)-i .
\]
If no cluster is close, use \(i=m+1,\ P_m=0\) and no charge or interval.

Call a nonempty clock interval \emph{shared} if \(k-m\le K_cD_0\).
Its entire set of levels is covered by a clock interval in every
record with the same offsets and time. Indeed a potential time in
\(W_k\) implies midpoint detection at \(k\) because its distance
from the midpoint is at most \(h_{m+K_cD_0}\le h_k\).
This midpoint test is deterministic. If \(k-m>K_cD_0\), a potential
time in \(W_k\) is necessary.

In the block, for each \(j\le i-2\) charge one for an exceptional
digit if
\[
 \operatorname{dist}((t-\theta)/h_j,P^{-1}\mathbb Z)\le3/B^2.
\]
For prescribed close data \(i,k,P_m\) the probability is bounded by
\begin{equation}\label{low:clockcost}
 C L(M+1)P^2 B^{\,i-\max(k,m+D_0P_m)} .
\end{equation}
Indeed, dropping the exclusion of coarser coincidences, candidates
are nominal pulses of level \(i\), with mean count \(P/h_i\) per
unit time by uniform offset. Each such pulse is accompanied by all
finer levels of the block. For a given trial of levels \(i,\dots,m\)
its displacement law relative to that pulse is independent of the offset.
Thus the expected count for the potential-time test at \(k>m\)
is at most \(10P^2 h_k/h_i\), by fixing the displacement and integrating
the shifted lattice. For the midpoint test use \(24P^2 h_k/h_i\).
Sum over at most \(L(M+1)\) trials. The nominal proximity test alone
costs at most \(4P\tau_m/h_i\). Use the stronger bound when both
conditions hold, and the nominal one if \(k=m\).

For any prescribed exceptional digits the bound can be multiplied by
\(6/B\) for each. In fact multiplication by \(B\) forces
\((t-\theta)/h_{j+1}\) within \(3/B\) of an integer since \(P\mid B\).
This uses at most six first base \(B\) digits of its fractional part,
up to null endpoints. The bounding counts in \eqref{low:clockcost},
after integrating displacements, depend only on the residue of
\(t-\theta\) modulo \(h_i\). Shifting by \(h_i\) just relabels
identically distributed trials of levels \(i,\dots,m\), since the
slots do not depend on any coarser presence. Given this residue,
the tested digits with \(j+1<i\) are distinct independent uniform
digits by subdivision of the offset interval, whose length is a
power of \(B\) times \(h_i\). With no close cluster drop the absence
condition and use \(i=m+1\) in the digit argument.

\paragraph{Base intervals.}\label{low:baseint}
For each shell \(i\le N\), record up to the two latest base points
in \(W_i\cap I\). For each let \(k\) be the largest index through
\(N\) with the time in \(W_k\), include \([i,k]\) and charge its
length plus ten. A physical point is counted once, regardless of
the number of coordinates. Prescribed such distinct points cost at
most the product of \(10P B^{-100+i-k}\) by discarding the
recency conditions and integrating the points over \(W_k\).
For clarity, one or two distinguished insertions into a finite
Poisson list leave an independent original list in this calculation.
With \(l=1,2\) ordered distinct choices, the factor \(n!/(n-l)!\)
turns the term \(1/n!\) into \(1/(n-l)!\), giving the integral in
the inserted points against the intensity and the original Poisson
series for the rest. This holds also with other independent groups
fixed, and for signed integrands by absolute integrability.

\paragraph{Failures and divisibility.}\label{low:fail}
At each noninitial tick in each coordinate let \(l\) be the number
of initial minuses in the \(M\) ordinary signs, capped at \(M\),
and put \(Z=\min(1,2^l\epsilon)\). Call that tick exceptional
in this coordinate when \(Z\ge1/4\). After \(j'\) minuses in an
enabled tick, the next ordinary representative has absolute value
at most \(u\min(1/2,2^{j'}\epsilon)\), by doubling the remaining
residual modulo \(u\). Thus ordinary variation without noise is at
most \(M u Z\). On nonexceptional success none of the doubled
residuals undergoes a nonzero lattice reduction, so \(d_k=0\).

Use the current nominal period of \(t\) and its predecessor at
each level. Fail the level if in either period any trial lacks
presence, any pulse lacks an ordinary plus in some coordinate, or
\(\sum_{k=1}^{P-1} Z_k>K_0\) in some coordinate of either period.
Use the full sampled data, even for dummy trials. Charge five per
failed level, writing \(F_0\) for their count. Given offsets and
potential times each failure probability is at most \(B^{-15}\)
for large \(B\). The absence and all-minus events cost in total
at most \(C P(M+1)B^{-40}\). Also
\(\mathbb E Z\le(M+1)\epsilon\) by summing over the run length.
Convexity gives \(B^{\delta Z}\le1+B^\delta Z\). Independence of the
signs across pulses bounds the probability of a sum failure per
period per coordinate by
\[
 B^{-\delta K_0}\exp\big(B^\delta P(M+1)\epsilon\big)
 \le 2B^{-100}
\]
because \(c-b>100\delta\).

In a nonfailed period there are at most \(4K_0\) exceptional ticks
per coordinate. Recall that the integer intercept is updated by
\(I_k=I_{k-1}+k(d_k+s_k)\) on ordinary success.
Each actual correction clears the indicated bit,
since either sign of \(k\) is congruent to \(q(k)\) modulo \(2q(k)\).
Between exceptional inputs it at least doubles the largest power
of two dividing the intercept, capped at \(P\), with the capped
value \(P\) for zero. There can be no correction when this value
is already \(P\) and the input is zero. Start a new run just after
each exceptional input \(k d_k\), including its possible correction
in the new run. Thus through any completed pulse there are at most
\(m_0(1+4K_0)\) corrections. This upper bound still holds with
skipped ticks. The total noiseless absolute sum is bounded by
\(M u+K_0 M u+m_0(1+4K_0)u<C_* M u\), so no budget stop acts.
Here and below statements on a nonfailed period apply to its
physical portion, when its level passes the two-period failure test.

\paragraph{Refinement charges.}\label{low:refine}
Suppose the ticks through index \(K'\in[0,P-1]\) have all been
enabled and successful, with the correction trial present.
In \(2q-2\) consecutive nonexceptional ticks, divisibility by \(q\)
is assured for any power of two \(q\le P\). Indeed for
\(l=0,\dots,\log_2 q-1\), after the lower bits are clear a tick
congruent to \(2^l\) modulo \(2^{l+1}\) occurs within \(2^{l+1}\)
ticks. It clears bit \(l\) if necessary. Subsequent zero inputs
and the correction rule preserve cleared lower bits. Summing the
waiting times gives \(2q-2\).

Define \(q_{K'}=P\) if there is no exception through \(K'\).
Otherwise, with \(h'\) the number of nonexceptional ticks since
the last exception through \(K'\), use the largest power of two
\(q_{K'}\le P\) with \(2q_{K'}-2\le h'\). This definition uses
the sampled signs alone. Under the success hypotheses,
\(I_{K'}\in q_{K'}\mathbb Z\), using \(I_0=0\) in the no-exception
case. A value \(q_{K'}=q<P\) requires an exception among the last
\(4q\) ticks through \(K'\), since \(h'<4q-2\).

On each nonfailed level use \(K'=P-1\) for the previous period
and the last nominal index at or before \(t\) for the current one.
Write \(q_-,q_+\) for the two values and charge
\[
 \rho_\pm=\log_B(P/q_\pm)\in[0,b]
\]
in each coordinate. Let \(T_*\) be the sum of all these charges.
An exception costs at most \(4\epsilon\) by the geometric minus
tail. Hence each prescribed positive \(\rho\) costs at most
\(16q\epsilon\le B^{-\rho-90\delta}\). For zero use the bound one.
After dropping the nonfailure requirement for these upper bounds,
the tests on the two periods and the \(d\) coordinates use disjoint
signs. Given offsets and potential times, these relaxed tests and
failure events at other levels use independent samples. Common
presence failures were charged just once.

\paragraph{Finer changes.}\label{low:fine}
Make two lists, one for the base shells \(i\ge2\) and one for the
extra levels \(2\le i\le N\). In each list let \(g_i\) be the largest
\(g=i-j>0,\ 1\le j\le N\) for which in some coordinate the signed
sum from this \(i\) on some subinterval of \(W_j\cap I\) of length
at most \(2\Delta_j\) exceeds in absolute value
\[
 u_i B^{(1/2+\delta)g-b/2}.
\]
Take \(g_i=0\) if none. Charge \(5g_i\), flag all levels with
\(1\le i-j\le g_i\), and let \(G_0\) be the sum of the \(g_i\)
in both lists. Each single-list test can use any endpoint convention
by testing consecutive points of the finite list. On every unflagged
\(j\), on each such short subinterval, the combined signed increment
of all finer sources in each coordinate has absolute value at most
\begin{equation}\label{low:finebound}
 2u_j\sum_{g\ge1} B^{-(a-1/2-\delta)g-b/2}
 \le 4B^{-c-7\delta}u_j.
\end{equation}
Indeed \(a-1/2-\delta>0\) and the first exponent is \(c+7\delta\).
The base sums converge uniformly.

For a prescribed positive reach \(g=i-j\), divide \(W_j\cap I\)
into pieces of length \(\Delta_j\) with possibly shorter end pieces,
and use windows of three consecutive pieces, allowing truncated ends.
There are \(O(P^2)\) windows. A violating subinterval is contained
in one of them and forces a running sum from the window start of
at least half the threshold in absolute value. One may take closed
windows and include both the left and right values at their endpoints.

For a base shell delete the at most two distinguished points of
the preceding insertion calculation. A running sum still reaches
at least one quarter of the threshold for large \(B\), since the
threshold divided by \(u_i\) tends to infinity uniformly for
\(g\ge1\). The remaining jumps in units of \(u_i\) are centered
and bounded by one, with expected count in the window at most
\(C B^{g-b-100}\). For either coordinate sign use the exponential
argument for the base supremum with parameter
\(\omega_0=\varepsilon' B^{(-1/2+\delta)g+b/2}\le1\), for a small
fixed \(\varepsilon'>0\). The logarithm of the final exponential
mean is bounded by \(C\omega_0^2 B^{g-b-100}\) by the Poisson
series, whereas the exponent at the running threshold is at least
\(\varepsilon' B^{2\delta g}/4\). Thus the extra probability
factor is at most \(C P^2\exp(-c' B^{2\delta g})\) for some \(c'>0\),
uniformly in the inserted points. This multiplies across shells.

\paragraph{Joint estimates for the extra levels.}\label{low:fineextra}
A three-piece window meets at most \(C B^{g-b}\) periods of level
\(i\), including the trial durations, by division by \(h_i\).
Thus the predictable squared bounds in one coordinate on this
window sum to at most \(C M B^{g-b}u_i^2\). Given base, initial
state, offsets, potential times and presence, prescribe for each
specified \(i\) one coordinate, direction, window and running
endpoint. The number of choices is at most \(C P^2 M B^g\) per
level, since there are \(P(M+1)\) trials per period. Apply
\eqref{low:exp} simultaneously with weights of magnitude
\(\omega_0/(M u_i)\) on the prescribed sums and zero elsewhere.
The quadratic charges add since each trial belongs to one level.
The linear term at each threshold is at least
\(\varepsilon' B^{2\delta g}/(2M)\) and the corresponding quadratic
cost at most \(C(\varepsilon')^2 B^{2\delta g}/M\).
Taking \(\varepsilon'\) small and summing choices gives the product
bound over specified levels with factors
\[
 C P^2 M B^g\exp(-c' B^{2\delta g}/M).
\]
This bound uses only one coordinate per prescribed level, regardless
of dependence between coordinates.

For large \(B\) both fluctuation factors are at most
\(B^{-100g/\delta}\) for every \(g\ge1\). For example the minimum
of \(B^{2\delta g}/g\) over these integers is at \(1\) when
\(B^{2\delta}>2\), and \(B^{2\delta}/M\) dominates \(\log B\).
Average over presence in the extra estimate and intersect with
the failure and refinement requirements. The lesser of their two
bounds is no larger than the geometric mean with weights \(\delta\)
on fluctuations and \(1-\delta\) on failures and refinements.
Since \(0\le\rho\le b,\ \delta<10^{-5}\), this gives at most
\begin{equation}\label{low:intersect}
 B^{-20\sum_{\rm extra}g_i-10F_0}
 \prod_{\rho>0} B^{-\rho-80\delta}.
\end{equation}
It is uniform in the base, initial state, offsets and potential
times. We may therefore apply the preceding bounds for the base
records and the clock and digit records after this estimate.

For reference, the score of a record is
\begin{equation}\label{eq:recordsum}
 \begin{aligned}
 S={}&\sum_{\rm close}\big[\max(k,m+D_0P_m)-i\big]
      +\sum_{\rm base}\big[(k-i+1)+10\big]\\
     &+\#\{\text{exceptional digits}\}+5F_0+T_*+5G_0 .
 \end{aligned}
\end{equation}
The sums run over close clusters and recorded base points,
respectively, with the indices of each occurrence. Overlapping
intervals contribute with multiplicity. The last three terms pay for
failed levels, refinements and finer changes.

\begin{lemma}\label{low:moment}
For fixed \(0<\sigma<1,\ \xi>2b/L\) and sufficiently large \(B\),
uniformly in \(t\) and \(N\),
\[
 \mathbb E B^{\sigma S}\le B^{\xi N}.
\]
The finite scores lie on the mesh \(1/\log_2 B\).
\end{lemma}
\begin{proof}
Sum the preceding probability bounds with their weights. For the
clock in each block the factor is at most
\[
 1+\frac{C L^2(M+1)P^2(D_0+2)}{1-B^{\sigma-1}} .
\]
Indeed sum \eqref{low:clockcost} over \(i,P_m,k\), separating the
indices through \(m+D_0\) and bounding the rest by a geometric series.
Each possible digit contributes at most \(1+6B^{\sigma-1}\).
For each base shell through \(N\), the point factor is at most
\((1+10P B^{-100+11\sigma}/(1-B^{\sigma-1}))^2\), by summing over
zero, one or two points, each with \(k-i\ge0\). The factor for
failure or refinement data per level is at most
\[
 B^{5\sigma-10}
 +\left(1+\sum_{l=1}^{m_0}
      B^{-(1-\sigma)l/\log_2 B-80\delta}\right)^{2d}.
\]
Each fluctuation list entry contributes at most
\(1+\sum_{g\ge1} B^{-(20-5\sigma)g}\), starting instead at
\(i-N\) beyond \(N\) in the base list. The product over this last
tail tends to one by summing the geometric series and using
\(1+x\le\exp x\). One may first sum over finitely many base entries
and use increasing convergence. All events are Borel by the finite
list tests, countable limits and chronological rules. The base \(B\)
logarithms of the factors per level tend to zero and that for the
clock per block tends to \(2b\), since \(M=40\log_2 B\).
This proves the estimate and almost sure finiteness. The mesh claim
follows from the integer charges and the powers of two in \(q_\pm,P\).
\end{proof}

\subsection{The two lattice constraints}\label{low:align}

At level \(j\), the nominal segments run from \(T_k=A+k\Delta_j\)
to \(T_{k+1}\), with \(T_P=A+h_j\). Recall \(h_j=B^{-j}\),
\(u_j=B^{-aj}\), \(\pi_j=A_j/P\) and \(e=B^{-c-6\delta}\).
The divisibility factors of the preceding and current periods
give \(B^{-\rho_\pm}=q_\pm/P\). Thus the two spacings below
are \(u_j q_-/P\) and \(\pi_j q_+\).

\begin{lemma}\label{low:segment}
Let \(j>k_0\) be neither failed nor flagged for finer changes.
Suppose \(z\le t\) is in the same nominal segment of this level
as \(t\), past the cluster window of the pulse starting that segment.
Suppose also that from the preceding period start through \(z\)
there is no base point of index \(\le j\) or extra jump from an
earlier block. Write \(B'_j=A+h_j\) for the end of the current
nominal period. In each coordinate there exists a scalar \(w\) with
\begin{equation}\label{low:test}
 \begin{gathered}
 w\in u_j B^{-\rho_-}\mathbb Z,\qquad |V_z-w|\le6e u_j,\\
 \operatorname{dist}\big(X_z+(z-B'_j)w,A_j B^{-\rho_+}\mathbb Z\big)
       \le6e\pi_j .
 \end{gathered}
\end{equation}
\end{lemma}

\begin{proof}
Both periods through \(z\) fit in \(W_j\cap I\). In either period
use its own \(A\) and the scalar notation of the rule, and write
\(m\) for the block end. A coarser pulse from this block can occur
only at a period start, before this level's slot.
Here \(R_k\) starts the slot at nominal time \(T_k\).
The incoming values give the extrapolation
\(X_{R_k}+(R_k-T_k)V_{R_k}\), which for \(k=0\) is \(x_0\).
The initial extrapolation satisfies \(|x_0-X_A|\le e\pi_*\).
Indeed, writing the discrepancy as the integral from \(A\) to
\(R_0\) of \(V_{R_0}-V_\tau\), the finer contribution is bounded by
\(\tau_m\) times \eqref{low:finebound}. The coarser contribution is
bounded by \(2(M+1)\tau_m\sum_{i=m-L+1}^{j-1}u_i\), which divided
by \(\pi_*\) is \(O((M+1)L B^{-D_0+aL+b})=o(e)\).

Compare each slot with an ideal flight starting at \(T_k\) from
\(\widetilde x_k\) (use \(x_0\) at zero) at the incoming velocity
plus all signed representatives of this slot without noise.
After its window through the next nominal time, or through \(z\)
if earlier, the velocity error from this replacement is bounded by
\[
 ((M+1)B^{-a-5}+4B^{-c-7\delta})u=o(e)u .
\]
This follows from the cumulative finer changes on intervals of length
at most \(2\Delta\) and the total noise of the slot. The position
error is at most this bound times \(2\Delta\) plus
\(2(M+1)\tau_m u=o(e)\pi_*\) for moving the representatives to the
nominal instant. In fact extrapolation accounts exactly for the
incoming velocity through \(R_k\), and each later representative
loses at most \(\tau_m\) times its length. The same bounds up to fixed
factors hold at the next incoming slot inside this period, using its
extrapolation back to the next nominal instant, since the time span
is still at most \(2\Delta\). At period end use the position by
continuity, before any new slot. This argument includes the noises
of all inactive trials.

\paragraph{Cancellation at a tick.}\label{low:cancel}
The ideal initial flight follows \(\ell\). Set the initial integer
spatial and velocity offsets \(m'_0=n'_0=0\) and \(m'_1=0\).
At an internal tick the induction hypotheses are
\[
 \begin{gathered}
 \widetilde x_k-\ell(T_k)=m'_k\pi_*+E_k,\qquad |E_k|\le e\pi_*,
 \qquad |V_{R_k}-v_0-n'_{k-1}u|\le3eu,\\
 I_{k-1}=m'_k+k n'_{k-1}.
 \end{gathered}
\]
They hold at \(k=1\) by the initial flight bounds. The representative
\(d'\) equals
\(E_k/\Delta-(V_{R_k}-v_0-n'_{k-1}u)\), since it belongs to
\[
 \frac{\widetilde x_k-\ell(T_k)}{\Delta}-(V_{R_k}-v_0)+u\mathbb Z
\]
and has size at most \(4eu<\epsilon u<u/2\). The budget is open,
so the tick is enabled and succeeds. With \(n'_k=n'_{k-1}+d_k+s_k\)
the ideal outgoing velocity is \(v_0+n'_k u+E_k/\Delta\).
The error \(E_k\) therefore cancels at the next nominal instant,
leaving discrepancy \((m'_k-n'_k)\pi_*\) from the guide. Put
\(m'_{k+1}=m'_k-n'_k\). Then
\[
 I_k=m'_k+k n'_k=m'_{k+1}+(k+1)n'_k ,
\]
and the replacement bounds give the next induction hypotheses.
This proves the claims up to the segment observed, also when the
current period is incomplete at time 1. Within a segment after its
window the velocity differs from \(v_0+n'_k u\) by at most \(4eu\),
and the position at \(z\) from
\(\ell(z)+m'_k\pi_*-(z-T_k)n'_k u\) by at most \(4e\pi_*\).
Indeed the ideal spatial error there is
\((1-(z-T_k)/\Delta)E_k\), with \(E_0=0\).

\paragraph{Rounding the guide.}\label{low:round}
At the previous period end the integer offset is
\(m'_P=I_{P-1}-P n'_{P-1}\), divisible by \(q_-\) by the
divisibility rule, and the guide endpoint belongs to \(A_j\mathbb Z\).
The position there is within \(e\pi_*\) of \(q_-\pi_*\mathbb Z\).
Thus the current \(x_0\) is within \(2e\pi_*\) of that lattice.
Since the current guide ends in \(A_j\mathbb Z\), rounding \(v_0\)
to a multiple of \(q_-\pi_*/h=u B^{-\rho_-}\) costs at most
\(2eu/P\). Add \(n'_k u\) to that rounded value to get \(w\).
In \(X_z+(z-B'_j)w\) the integer shift from the guide endpoint
equals \((I_k-P n'_k)\pi_*\), a multiple of \(q_+\pi_*\).
Here the last nominal pulse index through \(z\) equals that through
\(t\). Rounding costs at most \(h(2eu/P)=2e\pi_*\) in this spatial
test. Together with the segment estimates this proves \eqref{low:test}.
\end{proof}

\paragraph{Current tests and counts.}\label{low:current}
At \(z=t\) use \eqref{low:test} in all \(d\) coordinates at every
level except those through \(k_0\), the first levels of blocks,
failed and flagged levels, entire blocks with \(P_m=1\), and levels
covered by a recorded interval. Indeed \(P_m=0\) keeps \(t\) beyond
its pulse window. A base point of index \(i\le j\) in \(W_j\)
gives coverage by the most recent such point in its shell. A potential
time in \(W_j\) of an earlier block ending at \(m'\) gives coverage
since \(j\ge m'+2\). Denote the current test count by \(C_t\) and
the sum of their \(2d\) refinements per level by \(Q_*\le T_*\).

Write \(\mathcal A\) for the levels without current tests,
\(V_\circ=N-C_t=|\mathcal A|\), \(U_\circ\) for the cardinality
of the union of recorded intervals and \(M_{\rm ex}\) for the sum
of their lengths minus \(U_\circ\). Let \(n_B\) count base intervals,
\(n_d\) exceptional digits, \(I_{\rm off}=\sum_{\rm close}(m-i)\),
and \(A_f=F_0+G_0\). In \eqref{eq:recordsum} the lengths with
multiplicity sum to \(U_\circ+M_{\rm ex}\). Thus
\begin{equation}\label{low:counts}
 \begin{aligned}
 E&:=S-U_\circ-5A_f-T_*
 \ \ge M_{\rm ex}+10n_B+I_{\rm off}+n_d,\\
 U_\circ&\le V_\circ\le U_\circ+k_0+A_f+N/L+LS/D_0 .
 \end{aligned}
\end{equation}
In the second line each block with \(P_m=1\) costs at least \(D_0\).

\subsection{Tests using an earlier velocity}\label{low:past}

We now consider records with \(S\le2N\). Call every base interval
and every nonempty clock interval that is not shared \emph{strong}.
Recall that a nonempty clock interval is shared when
\(k-m\le K_cD_0\), and that \(H=1+a,\ C_0=5+\lceil c\rceil\).
For a base interval \([i,k]\) set \(m=i\), and for a nonempty clock
interval \((m,k]\) retain \(m,i\). Put \(\ell_0=k-m\). Its full
length \(l\) is \(\ell_0+1\) for a base and \(\ell_0\) for a clock.
Define
\[
 \begin{gathered}
 q=\begin{cases}
    \min(\ell_0,D_0)&\text{for a shared clock},\\
    \ell_0&\text{for a strong interval},
    \end{cases}
 \qquad n=\max\left(0,\left\lfloor
 \frac{q-a(m-i)-C_0}{H}\right\rfloor\right),\\
 z_*=t-30P h_{m+q}.
 \end{gathered}
\]
In the prefix \((m,m+n]\) perform the following removals.
\begin{enumerate}
 \item Remove levels covered by any other original interval.
 \item Remove levels through \(k_0\), first levels of blocks, failed
 and flagged levels, levels \(j\ge i'-1\) of their own block with
 coarsest close index \(i'\) (using \(i'=m'+1\) when this block
 ending at \(m'\) has no close cluster), and exceptional digits.
 \item For a strong clock remove the first \(D_0+2\) levels after \(m\).
\end{enumerate}
The sets left by the first removal are disjoint, so the second
removal costs in total at most
\begin{equation}\label{low:remove}
 k_0+3N/L+A_f+I_{\rm off}+n_d
\end{equation}
levels. Indeed the terminal portion of each block costs at most
\(m'-i'+2\). No survivor is a current test. In the third removal we
always have \(\ell_0>K_c D_0\).

\begin{lemma}\label{low:witness}
For any prefix with surviving levels, a single scalar
\(v_*=V_{z_*,1}\) in the first coordinate satisfies
\[
 |v_*-V_{t,1}|\le B^\delta u_i .
\]
At each surviving \(j\) there is a scalar \(w\in u_j B^{-\rho_-}\mathbb Z\)
in the first coordinate with
\[
 |v_*-w|\le6e u_j,\qquad
 \operatorname{dist}(X_{t,1}+(t-B'_j)w,A_j B^{-\rho_+}\mathbb Z)
 \le8e\pi_j .
\]
\end{lemma}
\begin{proof}
For a survivor \(q\ge Hn+a(m-i)+C_0\), so
\(t-z_*\le h_j/B^3\) and \(z_*\ge t_0\) by \(j>k_0\).
The exceptional digit test in Section~\ref{low:disturb} places
\(t\) at distance greater than \(3h_j/B^2\)
from every level-\(j\) nominal pulse. Thus both times are in the
same segment past its window. The preceding period and the current
period through \(z_*\) fit in \(W_j\cap I\).

For base points with indices at most \(j\), and for earlier blocks,
any interference in \(W_j\) apart from the selected source would
give another covering interval. Specifically, for a selected base
point its time in \(W_k\) is later than \(z_*\). A second point of
its shell in \(W_j\) would give two covering intervals by the two
latest points rule. For a selected shared clock, the midpoint test with margin
\(12P h_k\) in Section~\ref{low:disturb} puts the cluster start
later than \(z_*\), since \(12P h_k+\tau_m<30P h_{m+q}\).
For a selected strong clock \(10P h_j<h_{m+D_0+1}\) by the third
removal. By the separation of trial windows in Section~\ref{low:law},
at most one potential time of that cluster can be
in \(W_j\), and the one detected at \(k\) lies after \(z_*\).
There is at most one close cluster of that block. For every earlier
block the detection test applies by the first-level exclusion.
These facts verify the hypotheses of Lemma~\ref{low:segment}
at \(z_*\).

On \([z_*,t]\) the selected source contributes at most \(u_i\)
for a base point or \(2(M+1)\sum_{\nu=i}^m u_\nu\) for a cluster
to the first coordinate of the velocity change up to any intermediate
time. There is no pulse of level \(j\) or a coarser level in its own
block there. The remaining finer changes satisfy \eqref{low:finebound}.
Thus the supremum of the first velocity change on this interval is
at most \(B^\delta u_i\) for large \(B\). Consequently
\[
 |X_{t,1}-X_{z_*,1}+(t-z_*)v_*|
 \le30P h_{m+q} B^\delta u_i\le e\pi_{m+n}.
\]
For the second inequality the exponent relative to \(A_{m+n}\),
apart from the constant \(30\), is
\(
 b+\delta-q+(1+a)n+a(m-i)\le b+\delta-C_0<-c-6\delta-b-1 .
\)
The extra error from \(w-v_*\) across this time span is at most
\(6e u_j h_j/B^3\le e\pi_j\). Apply \eqref{low:test} to conclude.
\end{proof}

\subsection{Exponents obtained from the intervals}\label{low:exponents}

For a prefix with \(g\) surviving indices and first-coordinate
refinement sum \(u'\) on those indices, put
\[
 o=\max(0,Jg-u'-a(m+n-i)-c-\delta),\quad O=\sum o,\quad R=\lfloor O\rfloor.
\]
The indices used are disjoint, with total refinement sum at most
\(T_*-Q_*\). The meaning of \(o\) will follow from counting possible
earlier velocities. Write
\[
 Z_0=J(k_0+3N/L+A_f)+T_*-Q_* .
\]
Recall from Section~\ref{low:par} that
\[
 \gamma=(J-a)/H,\quad C_a=a(1+\gamma),\quad
 C_b=(J-a)(1+C_0/H)+c+\delta,
\]
with \(K_c(\gamma-r)>2J\) and \(\chi=\min(r,\gamma/K_c)\).
Before removals and refinement deductions, the floor defining \(n\)
gives
\begin{equation}\label{low:floor}
 (J-a)n-a(m-i)-c-\delta
 \ge\gamma q-C_a(m-i)-C_b .
\end{equation}
This holds also if \(n=0\). A base therefore gives at least
\(r l-C_b-r\). A strong clock, even after paying \(J(D_0+2)\)
for removal 3, gives at least \(r l\) for large \(L\). Indeed
\((\gamma-r)K_cD_0>2JD_0\) and
\(C_a L+C_b+J(D_0+2)<2JD_0\).
A shared clock gives at least \(\chi l-C_a(m-i)-C_b\) by
\(q\ge l/K_c\).

\paragraph{All intervals.}\label{low:all}
A point of multiplicity \(h\ge2\) costs at most \(Jh\le2J(h-1)\)
in removal 1. Use \eqref{low:remove} for removal 2 and sum the
preceding estimates. Since at most \(N/L\) clocks occur and
\(r\ge\chi\), we obtain
\begin{equation}\label{low:allsum}
 \begin{aligned}
 O\ge{}&\chi U_\circ-2J M_{\rm ex}-(C_b+r)n_B
          -(C_a+J)I_{\rm off}\\
       &{}-J n_d-Z_0-C_bN/L .
 \end{aligned}
\end{equation}

\paragraph{Direct estimate.}\label{low:direct}
For some fixed \(C\ge1\), \eqref{low:counts} and \eqref{low:allsum}
give \(O\ge\chi U_\circ-C(E+k_0+A_f+T_*-Q_*+N/L)\).
To compare with the growing additional rate, we need a saving
beyond \(B^{-N}\) in the averaged overlap. In the exponent below
\(S\) comes from the probability bound, \(dJ C_t-Q_*\) from the
current lattices, and \(R\) from earlier velocities. The starting
scale contributes \(d k_0\) from the spatial volume and a further
\(k_0\) from time integration in Section~\ref{low:volume}.
Define the cost
\begin{equation}\label{low:cost}
 X_{\rm cost}=S+(d+1)k_0+dJ C_t-Q_*+R .
\end{equation}
For \(\beta=1/(2C)\), \(R\ge\beta O-1\). Using
\(S=U_\circ+5A_f+T_*+E\) gives
\[
 X_{\rm cost}\ge(1+\beta\chi)U_\circ+(d+1/2)k_0
       +(9/2)A_f+dJ C_t-N/(2L)-1 .
\]
Thus if \(dJ>1\) there is a fixed \(\kappa>0\) such that
\(X_{\rm cost}\ge(1+\kappa)N\) for all sufficiently large \(L,N\).
Indeed the four coefficients are bounded below by
\(1+\min(\beta\chi,1/2,dJ-1)>1\), and the sum of their variables
is at least \(N-N/L-2N/L^2\) by \eqref{low:counts}.

\paragraph{Strong intervals in the paired case.}\label{low:strong}
For the paired parameters, \eqref{low:adjconst}, \eqref{low:counts}
and \eqref{low:allsum} give
\begin{equation}\label{low:sum1}
 O\ge\chi U_\circ-2E-Z_0-2N/L ,
\end{equation}
using \(C_a+J<2,\ C_b+r<3,\ J<1\). Denote the cardinality of the
strong union by \(U_s\). We claim also that
\begin{equation}\label{low:sum2}
 O\ge r U_s-E-Z_0 .
\end{equation}
Keep one representative of each maximal strong interval under
inclusion, breaking ties deterministically. Their union is the
strong union. In increasing order of left boundaries write them as
\((d_i,e_i]\) of lengths \(l_i\). Their right boundaries strictly
increase as well. Put \(p_i=(e_i-d_{i+1})_+\) for adjacent pairs,
and zero at the missing ends. The intersection with earlier
representatives occupies the first \(p_{i-1}\) levels, and that with
later ones the last \(p_i\). In particular
\(\sum l_i=U_s+\sum p_i\).

The prefix ends at most \(l_i/H\) levels past \(d_i\) for clocks
and at most \(1+l_i/H\) for bases. With \(\mu=1-1/H\), charge at most \(Jp_{i-1}\)
for earlier representatives, and \(J(p_i-\mu l_i)_+\) plus
\(J\) for a base for the later ones. Since the gain is nonnegative
the later term may be capped at \(r l_i\). In fact for any
other deductions \(C_i\ge0\) and \(b_i\ge0\),
\[
 (r l_i-C_i-b_i)_+\ge r l_i-C_i-\min(r l_i,b_i).
\]
Now
\[
 \min(r l_i,J(p_i-\mu l_i)_+)\le\frac{r p_i}{\mu+r/J}.
\]
Use the first argument if \(l_i\le p_i/(\mu+r/J)\), and the
second otherwise. The two deductions at the same adjacency sum
to at most \((1+r)p_i\) by \eqref{low:adjconst}. This includes
triple overlaps since each side is already covered by its nearest
representative on that side.

For additional intervals, including all shared clocks and discarded
strong intervals, only positions covered exactly once by the
representatives can be lost anew. Each such lost position consumes
at least one excess incidence from \(M_{\rm ex}-\sum p_i\), since
\(\sum p_i\) is precisely the excess among the representatives.
Using \eqref{low:remove}, the refinement charges and
\eqref{low:floor}, with base cost \(C_b+r+J<4\), gives
\[
 \begin{aligned}
 O&\ge r\sum l_i-(1+r)\sum p_i-J(M_{\rm ex}-\sum p_i)\\
  &\quad{}-4n_B-J(I_{\rm off}+n_d)-Z_0\\
  &\ge r U_s-E-Z_0 .
 \end{aligned}
\]
Here \(J<1,\ \sum p_i\le M_{\rm ex}\) and \eqref{low:counts}
give the final line. An empty strong union satisfies the same bound.

\paragraph{Paired cost.}\label{low:paired}
Choose \(0<y<10^{-3}\) small enough that
\[
 r_*=1-J+y/4<(1-2y)r,\qquad \eta=\min(y\chi/2,y/10)>0.
\]
Then \(2-(1-y)J>1+\eta+r_*\) by \(J>0.864\).
Use \eqref{low:sum2} with weight \(1-2y\) and \eqref{low:sum1}
with weight \(y\), valid since \(O\ge0\). The coefficient of \(E\)
is \(-1\). Using \(R\ge O-1\) and dropping the nonnegative term
\(y(T_*-Q_*)\) gives
\[
 \begin{aligned}
 X_{\rm cost}\ge{}&J C_t+(1+2\eta)U_\circ+(1-2y)r U_s\\
 &{}+(2-(1-y)J)k_0+(5-(1-y)J)A_f-4N/L-1 .
 \end{aligned}
\]
Let \(\mathcal H\) be the union of shared clocks. Then
\(|\mathcal A\setminus\mathcal H|\le U_s+V_\circ-U_\circ\).
Use \(V_\circ-U_\circ\le k_0+A_f+N/L+2N/L^2\) and
\(1+\eta+r_*<2\) to conclude, for large \(L\),
\begin{equation}\label{low:paircost}
 X_{\rm cost}\ge J C_t+(1+\eta)V_\circ+
 r_*|\mathcal A\setminus\mathcal H|-10N/L-1.
\end{equation}

For two records with the same offsets and \(t\), use primes for
the second. By the midpoint test \(\mathcal H\subset\mathcal A'\)
and \(\mathcal H'\subset\mathcal A\). If there are at most \(j_0\)
common current levels, each current level of the second outside the
first current set is in \(\mathcal A\setminus\mathcal H\), and
conversely with the records interchanged. Thus
\[
 |\mathcal A\setminus\mathcal H|+|\mathcal A'\setminus\mathcal H'|
 \ge C_t+C'_t-2j_0 .
\]
Summing \eqref{low:paircost} gives
\[
 X_{\rm cost}+X'_{\rm cost}
 \ge2N+\eta(V_\circ+V'_\circ)+(y/4)(C_t+C'_t)
      -2r_*j_0-20N/L-2 .
\]
If \(j_0=O(\log N)\) for fixed \(B\), the mean cost is at least
\((1+\kappa)N\) with \(\kappa=\eta/2>0\) for large \(L\) and
then large \(N\).

\subsection{Small volume and separation of the laws}\label{low:volume}

Fix the offsets and \(t\) outside the null coincidences. Work first
on the part with \(S\le2N\) and \(\sup_I|V|_\infty\le B^{\zeta N}\),
where \(\zeta>0\) will be small. Call
\((S,k_0,C_t,Q_*,R)\) its type. There are polynomially many types
in \(N\) for fixed \(B\), by the common mesh of \(S,Q_*\),
\(Q_*\le S\), and \(O\le JN\).
In each coordinate at \(t\),
\[
 |v|\le B^{\zeta N},\qquad |x|\le10P B^{\zeta N-k_0},
\]
by the definition of \(k_0\), also when \(k_0=0\).

\begin{lemma}\label{low:volumelemma}
The law restricted to a type is carried by a Borel set of phase
volume at most
\begin{equation}\label{low:volbound}
 C P^d [C_1(1+m_0)^{2d}]^N
 B^{2d\zeta N-d k_0-dJ C_t+Q_*-R},
\end{equation}
with \(C,C_1\) independent of \(B,N\).
\end{lemma}

\begin{proof}
For the current levels use all \(d\) coordinates in \eqref{low:test}.
Keep also the prefixes with \(o>0\), using Lemma~\ref{low:witness}
in the first coordinate. Round each \(v_*\) to the nearest point
of the mesh \(B^{-c}u_{m+n}\), at distance at most \(2B^\delta u_i\)
from the actual first velocity. For all tests enlarge velocity
tolerances to \(2B^{-c}u_j\) and position tolerances to
\(2B^{-c}\pi_j\). The same lattice point \(w\) remains available
because \(e=B^{-c-6\delta}\) and \(j\le m+n\) on its prefix.
The enlarged velocity test still determines at most one \(w\),
since \(c>b\) and the spacing is at least \(u_j/P\).
The position test always uses that \(w\), even after rounding.

For a scalar grid of spacing \(l\) with tolerance at most \(l/4\),
an interval of length \(l'\ge l\) meets at most \(l'/l+2\)
tolerance intervals. Retain them in full. Thus the length factors
per test are at most
\[
 20 B^{-c+\rho_-}\quad\text{in velocity},\qquad
 20 B^{-c-b+\rho_+}\quad\text{in position}.
\]
Apply the restrictions in increasing order of levels in each
variable. The initial boxes dominate the first meshes by \(j>k_0\).
Each full tolerance interval dominates the next mesh because
\(c<a,\ c+b<1+a\), even with intervening gaps and different
refinements. One may sum lengths with multiplicity for upper bounds.

Fix the actual velocities. For a retained prefix the possible
rounded witnesses lie in an interval of length \(4B^\delta u_i\).
By applying its velocity tests the number of choices is at most
\[
 8 B^{c+\delta+a(m+n-i)}
 \prod_{j\ \mathrm{surviving}}20 B^{-c+\rho_{-,j}} .
\]
Indeed the initial length exceeds the first velocity spacing, and
each final full interval is at least as long as the witness mesh,
so the point count is at most twice the total length divided by
that mesh. Once all witnesses are fixed, each position constraint
is on a shifted grid independent of the variable being integrated.
All tested levels in a coordinate are distinct. For a retained prefix
we have \(o=Jg-u'-a(m+n-i)-c-\delta>0\), with \(J=2c+b\).
The preceding
witness bound times the position factors of this prefix is
\(8\cdot20^{2g} B^{-o}\). After imposing the position tests,
integrate in the actual velocities using their current constraints.
The current tests in position and velocity together contribute
\(20^{2d C_t}B^{-dJ C_t+Q_*}\). Multiplying by the original box
volume and using \(O\ge R\) gives the required powers of \(B\)
for a fixed pattern.

\paragraph{Counting the patterns.}\label{low:encoding}
Use the current set, the retained prefixes with \(m,n,i\), the
surviving index sets, and all tested refinement values, requiring
the recorded counts, gains summing to at least \(R\), and the
preceding index restrictions. The number of prefixes with positive
gain is at most \(N\) by disjointness of their nonempty surviving
sets. Sort by \(m\) with a fixed rule for ties, and record starts
by unary multiplicities with separators. The lengths \(n\) sum to
at most \(2N\) by the original interval charges. The same bound
holds for the sum of \(m-i\). Each list therefore needs at most
\(3N\) unary symbols and separators. Use one bit for each of the \(N\) current-level decisions.
In a prefix of length \(n\), one bit for each of its \(n\)
positions records survival. This uses at most \(2N\) further
bits since \(\sum n\le2N\), even for overlapping prefixes. There
are at most \((1+m_0)^{2d}\) refinement choices per tested level.
Thus all choices, apart from the already counted witnesses and
lattice points, fit the factor in \eqref{low:volbound} after
increasing \(C_1\). The resulting sets are Borel, using finite
patterns and countable lattice choices with Borel comparisons.
\end{proof}

\paragraph{Translations.}\label{low:shift}
For fixed offsets let \(\alpha_t\) be the law of \((X_t,V_t)\)
and \(\beta_t\) its translate by
\((Y-(t-t_0)W,W)\). The translated motion follows the same flight
rule using the original decisions in unshifted coordinates.
Average first over \(Y,W\) independent of the records, then fix
them. In the direct case take independent uniform coordinates for
both vectors on \([-1/(2N),1/(2N)]\). In the paired case take
\(Y\) uniform on \([-1/N,1/N]\), and take \(W\) independently
uniform on the following subset of \([-1/N,1/N]\).

Let \(j_0\) be the first level with \(u_{j_0}/P\le1/(10N)\).
It exists through \(N\) for large \(N\) and is \(O(\log N)\) at
fixed \(B\). At each mesh \(u_j/P\), \(j_0\le j\le N\), keep the
middle halves of all complete cells inside each surviving interval.
Initially there are at least twenty mesh lengths. After each step
a retained interval contains \(B^a/2\) next mesh lengths, at least
ten for large \(B\). Dropping the two partial end cells and keeping
middle halves retains at least one quarter of the length at each
step. Thus the final set has length at least \(4^{-N}/N\), and
on it
\begin{equation}\label{low:exclude}
 \operatorname{dist}(W,(u_j/P)\mathbb Z)\ge u_j/(4P)
       \qquad (j_0\le j\le N).
\end{equation}
In both cases \(|Y|,|W|\le1/N\), and the translation vector at
each \(t\) has density bounded by \(4^N N^{2d}\), by first
translating \(Y\) conditional on \(W\).

In the paired case, the current velocity grids are contained in
\((u_j/P)\mathbb Z\). By \eqref{low:exclude} two patterns whose
current velocity tests intersect after translation cannot share a
current index \(j\ge j_0\), since \(4B^{-c}<1/(4P)\).
In particular, two types of mean cost less than \((1+\kappa)N\)
have zero common mass after translation. To see this at fixed
offsets and time, use for each type just the finite union of the
closed current velocity tests of patterns realized with positive
mass for that type. These tests carry its velocity law. Any
intersection would give a pair of realizable records with at most
\(j_0\) common current levels. Their actual clock intervals obey
the midpoint implication, so the paired cost bound applies, a
contradiction. This argument uses realizable patterns before any
volume enlargement that could discard clock information.
In the direct case the same mean cost restriction follows already
from the individual bounds.

\paragraph{Overlap of the laws.}\label{low:overlap}
For positive finite Borel measures \(\alpha,\beta\) on Euclidean
space denote by \(\Omega(\alpha,\beta)\) the integral of the minimum
of their densities relative to their sum. By the density construction
of Section~\ref{core:int}, this equals
\(\inf_E(\alpha(E^c)+\beta(E))\) over Borel \(E\), attained by
the set where the first density is greater. Approximation in the
sum measure shows the infimum is unchanged on a countable algebra
generated by rational boxes. Hence the overlaps of our parameterized
laws are measurable and
\[
 \Omega(dt\,\alpha_t,dt\,\beta_t)=\int_I\Omega(\alpha_t,\beta_t)\,dt .
\]
One inequality follows by taking sections of any comparison set,
the other by selecting at each \(t\) the first algebra set within
a given positive tolerance of the infimum, a measurable choice,
then decreasing the tolerance. Common mass is subadditive in
each argument for sums of positive measures, by taking densities
relative to the sum of all the measures and using subadditivity
of the scalar minimum in each argument.

For a type \(l\) let \(m_l\) be the mass of its restriction of
\(\alpha_t\) at the fixed offsets, and \(V_l\) the volume bound
\eqref{low:volbound}. Against a translated type \(l'\), the average
over \(Y,W\) of the common mass is at most
\[
 4^N N^{2d}\min(m_l V_{l'},m_{l'} V_l)
 \le4^N N^{2d}\sqrt{m_l V_l m_{l'} V_{l'}}.
\]
Indeed restrict either measure to the other translated support and
integrate in the translation with the stated density bound. Apply
this only to pairs satisfying the mean cost restriction. At fixed
\(t\), Cauchy--Schwarz and Lemma~\ref{low:moment} give
\[
 \mathbb E_\theta\sqrt{m_l m_{l'}}
 \le \sqrt{\mathbb E_\theta m_l\,\mathbb E_\theta m_{l'}}
 \le B^{-\sigma(S+S')/2+\xi N},
\]
where \(\theta\) now denotes all offsets. For a pair at one time
the two \(k_0\)'s agree. Under \(dt+\delta_1\) the times for a given
\(k_0\) have measure at most \(10P B^{-k_0}\), since \(k_0=0\)
at \(1\) for large \(B\). This yields the extra copy of \(k_0\)
in \eqref{low:cost}, giving
\(S+d k_0+dJ C_t-Q_*+R+k_0=X_{\rm cost}\).
Thus the integrated exponent saved by each
retained pair, apart from the pattern, constant and polynomial
factors, is at least
\[
 \frac{X_{\rm cost}+X'_{\rm cost}}2
       -\big(2(1-\sigma)+\xi+2d\zeta\big)N ,
\]
using \(S,S'\le2N\). The removed large-score and speed tails
cost at most
\[2 B^{-(2\sigma-\xi)N}+2 C(B)\exp(-B^{\zeta N}/3)\]
on average at each time, by Lemma~\ref{low:moment} and
\eqref{low:speed}.

\paragraph{Final choices of scales.}\label{low:choose}
Reduce \(\kappa\) if necessary to at most \(1/4\). Choose
\(0<\sigma<1,\ \xi,\zeta>0\) with
\(2(1-\sigma)+\xi+2d\zeta<\kappa/4\).
Choose \(L\) sufficiently large for the cost estimates and
\(2b/L<\xi\). Choose \(B\) sufficiently large throughout, including
\(4 C_1(1+m_0)^{2d}<B^{\kappa/4}\). These choices are possible
because the cost margin is independent of \(L,B,N\) and
\(m_0=b\log_2 B\). With \(N\) sufficiently large the polynomially
many pairs, all constants and the discarded tails are absorbed
in the remaining margin. By averaging we may fix one set of
offsets and one \(Y,W\) at each such \(N\) with
\begin{equation}\label{low:separate}
 \Omega(\alpha_1,\beta_1)+\int_I\Omega(\alpha_t,\beta_t)\,dt
 \le B^{-(1+\kappa/4)N}.
\end{equation}
The null coincidences omitted at fixed \(t\) have zero measure
in the offset and time product also for the terminal atom.
The law itself is retained in full in \eqref{low:separate}.

\subsection{Projection and the classical solutions}\label{low:project}

Fix the choices in \eqref{low:separate}. In this subsection \(Z_t\)
denotes the phase point of the motion in use. Put
\(\mu_\alpha=dt\,\alpha_t,\ \mu_\beta=dt\,\beta_t\)
on \(I\), and \(\mu=\mu_\alpha+\mu_\beta\).
For each motion separately, integrate its original history rate
\(J_{\rm path}(t,w)\) against \(dt\,dw\) and expectation, mapping
to \((t,Z_t,w)\). For the translated motion use the translated
state and the original control. By \eqref{low:envelope} the two
resulting measures are dominated respectively by
\(\mu_\alpha H_N\,dw,\ \mu_\beta H_N\,dw\), both finite.
By Section~\ref{core:int} take Borel density ratios
\(b_\alpha,b_\beta\in[0,1]\), made even in \(w\) by averaging
with the reflection. Write \(l=d\mu_\alpha/d\mu\). Use the single rate
\(H_N [l b_\alpha+(1-l)b_\beta]\). The summed integral absolute
error relative to the two projected rates \(H_N b_\alpha,H_N b_\beta\),
each under its own state-time measure, is
\[
 2\int l(1-l)\left(\int H_N |b_\alpha-b_\beta|\,dw\right)d\mu
 \le2\Omega(\mu_\alpha,\mu_\beta)\int H_N\,dw=o(1).
\]
Here \(l(1-l)\le\min(l,1-l)\), and \eqref{low:separate} beats the
factor \(B^N\) in \eqref{low:envelope}. Limits in this subsection
are as \(N\) tends to infinity unless another variable is indicated.

\paragraph{Approximation.}\label{low:approx}
Extend the bracket by zero off \(I\). Approximate it within \(1/N\)
in \(L^1(\mu H_N\,dw)\) by a smooth compactly supported
\([0,1]\)-valued function and symmetrize, using
Section~\ref{core:int}. Multiplying by \(H_N\) gives a smooth
even additional density \(\mathcal A_N(t,x,v,w)\) on the full slab,
between zero and \(H_N\). We may in addition make it zero on a
small ball in \(w\), at an extra error at most \(1/N\).
Multiply by a smooth even cutoff zero on \(|w|\le b_N\) and one on
\(|w|\ge2b_N\), where \(0<2b_N<u_1\) is small enough that
\(\mu(I\times\mathbb R^{2d})\int_{|w|\le2b_N}H_N\,dw\le1/N\).
For each motion and uniformly over all Borel \(|\psi|\le1\) we obtain
\begin{equation}\label{low:rate}
 \left|\mathbb E\int_I\!\int\psi(t,Z_t,w)
 \big(J_{\rm path}(t,w)-\mathcal A_N(t,Z_t,w)\big)\,dw\,dt\right|=o(1).
\end{equation}
This is a signed estimate against tests of the current state, time
and proposed mark. It follows from the defining identities for the
density ratios and the integral errors for the projected rates.
Also approximate the maximizing set indicator for
\(\alpha_1-\beta_1\) in \(L^1(\alpha_1+\beta_1)\) within \(1/N\)
by a smooth compactly supported \(0\le\phi_N\le1\).
The original indicator has gap \(1-\Omega(\alpha_1,\beta_1)\).
Thus \(\int\phi_N\,d(\alpha_1-\beta_1)=1-o(1)\).

\paragraph{A finite equation.}\label{low:equation}
Recall that \(\nu\) is the restriction of \(\lambda\mu_p\) to
\(0<|w|\le u_1\).
Fix \(N\) and then \(0<\eta_N<b_N\), to be reduced below. Set
\(\nu_{\eta_N}={\bf1}_{|w|>\eta_N}\nu\) and
\(\Delta_w F(t,x,v)=F(t,x,v+w)-F(t,x,v)\).
On \([0,1]\) solve
\begin{equation}\label{low:back}
 \begin{gathered}
 (\partial_t-v\cdot\nabla_x)F+
 \int\Delta_w F\big(\nu_{\eta_N}(dw)+\mathcal A_N(t,x,v,w)\,dw\big)=0,\\
 F(1,x,v)=\phi_N(x,v).
 \end{gathered}
\end{equation}
The linear finite rate argument of Section~\ref{core:sm} applies
after reversing time. In detail the total rate is bounded by some
\(M'>0\) for fixed \(N,\eta_N\). Adding \(M'\) times the identity
to the jump operator gives a positive operator \(Q_t\) with
\(Q_t1=M'\). For \(S_u g(x,v)=g(x-uv,v)\) iterate from zero in
\[
 F(t)=e^{-M'(1-t)}S_{1-t}\phi_N+
 \int_t^1 e^{-M'(\tau-t)}S_{\tau-t}Q_\tau F(\tau)\,d\tau .
\]
This preserves \([0,1]\). The flight operators and \(Q_t\) are
bounded in the sum of supremum norms of phase derivatives through
each fixed order, since the base mass is finite and independent
of phase and the extra density smooth and compactly supported.
The successive differences are bounded in each such norm by
\(C(C')^j(1-t)^j/j!\) by iterated integration. Hence all phase
derivatives converge uniformly with joint continuity, and the
formula along flights gives \eqref{low:back} with continuous time
derivative locally up to the one-sided endpoints. Integrating
locally in time permits differentiation of the equation in phase.

The phase Hessian bound can be taken independent of \(\eta_N\) at
fixed \(N\). Indeed \eqref{core:sm3} for the finite nonnegative row
bounds a differentiated solution by the terminal supremum and
the integrated source supremum. For each phase derivative indexed
by a multi-index \(\alpha\), terms from differentiating the row
have the form
\[
 -\binom{\alpha}{\beta}\int\Delta_w\partial^{\alpha-\beta}F\,
           \partial^\beta\mathcal A_N\,dw,\qquad 0<|\beta|,\quad
           \beta\le\alpha .
\]
They use strictly lower derivatives of \(F\), with fixed integrable
coefficient bounds. Each velocity differentiation also contributes
on the right the derivative of the same order with that index
replaced by its position index, by the sign of the drift.
Apply comparison in the order \(x,v,xx,xv,vv\), counting repeated
indices with multiplicity. This gives
\(|D_w F|\le C_N |w|^2\) with \(D_w\) as in Section~\ref{core:int}.
Choose \(\eta_N\) last so that
\(\tfrac12 C_N\int_{|w|\le\eta_N}|w|^2\nu(dw)\le1/N\),
possible by \(p<2\).

\paragraph{Compensation on the original paths.}\label{low:limit}
For either motion we claim
\begin{equation}\label{low:identity}
 \begin{aligned}
 &\mathbb E\big[F(1,Z_1)-F(t_0,Z_{t_0})\big]\\
 &\quad=\mathbb E\int_I\bigg[
   (\partial_t-v\cdot\nabla_x)F(t,Z_t)
   +\tfrac12\int D_w F(t,Z_t)\,\nu(dw)\\
 &\hspace{115pt}{}+\int\Delta_w F(t,Z_t)J_{\rm path}(t,w)\,dw
 \bigg]\,dt .
 \end{aligned}
\end{equation}
For the proof keep only the first \(k\) base shells in the realized
state, retaining all actual extra increments with their full history
dependence. Integrate the resulting negative velocity for the
position. These states \(Z_t^{(k)}\) have finitely many jumps and
follow the indicated drift between jumps. Integrate along their
flights and sum jump differences. For a retained base cloud insertion
of a point leaves the truncated left state and the full earlier
history unchanged. Thus the insertion identity for the expected
jump sum gives its base integral at \(Z_t^{(k)}\), with the first
\(k\) shells only, paired by symmetry. For a trial use its original
Poisson clock with independent signs and noises attached to every
point, using only the first. This realizes the same physical law.
An inserted point contributes precisely when the trial is physically
scheduled and waiting at that time. Its representative is determined
before insertion by the full history and the truncated left state
is unchanged. Averaging its fresh signs and noises yields the term
with \(\Delta_w F(t,Z_t^{(k)})J_{\rm path}(t,w)\), with the original
history rate. The number of physical trial clocks is finite and
the retained base point count has finite expectation for each \(k\).
These insertion computations therefore use integrable jump sums.
Lebesgue time ignores all jump instants on each path. The affine
translation also has position derivative equal to minus its velocity
between the retained jumps, and its decisions use the unshifted
history throughout.

Now \(Z^{(k)}\) converges uniformly almost surely to \(Z\) since
the extra increments were kept fixed. The flight derivative of
\(F\) is bounded for this \(N,\eta_N\) by \eqref{low:back}. For
the base integral use the integrable majorant \(C_N|w|^2\) under
\(\nu\), and for the extra integral use \(H_N\) under Lebesgue
measure. Dominated convergence proves \eqref{low:identity}.
Only after this limit apply \eqref{low:rate} to \(\psi=\Delta_w F\),
bounded by one. By \eqref{low:back} and the omitted small base
bound the right side of \eqref{low:identity} is \(o(1)\).

\paragraph{A common velocity and time reversal.}\label{low:finish}
Writing \(U_0\) for the uniform initial velocity gives
\[
 \mathbb E[F(t_0,0,U_0)-F(t_0,Y,U_0+W)]=1-o(1)
\]
by the terminal gap. Replacing \(U_0+W\) by \(U_0\) costs at most
\(8\sum_i|W_i|\) by translating one interval of length \(1/8\)
at a time and using \(0\le F\le1\). Thus some \(v_N\) in the
initial cube has gap at least \(1/2\) for every sufficiently large
\(N\). In particular \(Y_N=Y\ne0,\ |Y_N|\le1/N\) and
\(|v_N|\le\sqrt d/16<1/8\).

Set
\[
 f_N(t,x,v)=F(1-t,x,v),\qquad
 a_N(t,x,v,w)=\lambda+|w|^{d+p}\mathcal A_N(1-t,x,v,w),\quad w\ne0 .
\]
The multiplier is Borel and even with fixed bounds
\(\lambda,\Lambda=\lambda+C''(B)\) by \eqref{low:envelope}.
The transport derivative of \(f_N\) is the negative of the flight
derivative in \eqref{low:back}. Consequently \eqref{core:eq} holds
with
\[
 h_N=-\frac{\lambda}{2}
 \int_{\{0<|w|\le\eta_N\}\,\cup\,\{|w|>u_1\}}
       D_w f_N\,d\mu_p(w).
\]
The small part costs at most \(1/N\) and the large part at most
\(\lambda\omega_d u_1^{-p}/p\) by the range bound and
\eqref{core:polar}. All radial truncations are ordinary absolutely
convergent integrals, and pairing opposite increments gives the
pointwise principal value by the Hessian bound at zero. The
regularity follows from \eqref{low:back}. Restricting to the stated
domains leaves both observations in \(U\) at time \(1-t_0=3/4\).
Their positive distances tend to zero with a gap at least \(1/2\),
contradicting \eqref{core:estimate} for every positive exponent at
the fixed bounds. This proves Proposition~\ref{low:result}.

\section{An entropy criterion and an interval of regularity}
\label{high:chapter}

Our aim is to bound how long a motion can spend in a small set of times and
positions. The starting information concerns its full phase distribution.
Entropy measures how widely this distribution spreads over a grid. The
choice of grid reflects free flight over a time of order $r^p$, during
which an uncertainty $r$ in velocity gives an uncertainty $r^{1+p}$ in
position.

Fix \(1<p=2s<2\) and \(0<\lambda\le\Lambda<\infty\).
In this section the finite motions of Section~\ref{core:law} have
\(\dot X=V\), start at \((0,0)\) at time zero and run through time one,
unless another start or duration is specified. Use the full space, with
Borel densities at time and phase point \(z\) of the form
\[
 \begin{gathered}
 k(z,w)={\bf1}_{\{|w|>\eta(z)\}}a(z,w)|w|^{-d-p},\\
 a(z,w)=a(z,-w)\in[\lambda,\Lambda],\qquad
 0<\eta_{\min}\le\eta(z)\le\varepsilon.
 \end{gathered}
\]
The positive minimum may depend on the motion. The extrema below use
all these state-dependent rows at the indicated cap \(\varepsilon\).
Write \(Z_t=(X_t,V_t)\). For \(0<r\le1\), let \(\mathcal C_r\) be
the origin-based half-open rectangular grid in phase space with mesh
\(r^{1+p}\) in each position coordinate and \(r\) in each velocity
coordinate, using left-closed intervals. Put \(Q_d=d(2+p)\).
With \(P_C(t)=\mathbb P(Z_t\in C)\), natural logarithms and \(0\log0=0\), set
\begin{align*}
 S_\varepsilon(r)&=\inf_k\int_0^1\sum_{C\in\mathcal C_r}-P_C(t)\log P_C(t)\,dt,
 & S(r)&=\lim_{\varepsilon\downarrow0}S_\varepsilon(r),\\
 M_{q,\varepsilon}(r)&=\sup_k\int_0^1\sum_{C\in\mathcal C_r} P_C(t)^{1+q}\,dt,
 & M_q(r)&=\lim_{\varepsilon\downarrow0}M_{q,\varepsilon}(r)\quad(q>0).
\end{align*}
Thus each law is evaluated at deterministic times before integration.
Both cap limits are monotone. We need no extremizers.

\begin{theorem}\label{high:main}
The limit \(D_*=\lim_{r\downarrow0}S(r)/\log(1/r)\) exists in
\([0,Q_d]\). If \(D_*>Q_d-1\), the uniform estimate \(\mathrm H\)
holds for the given parameters. Moreover, for
\[
 (1+2^{-27}/(d^2\log 2))^{-1}\le s<1
 \qquad\text{one has}\qquad
 D_*\ge Q_d-\frac{p}{3\log2}>Q_d-1.
\]
In particular the estimate holds throughout this interval for every
fixed positive finite pair, including equal bounds.
\end{theorem}

We first prove the criterion by restarting at a random lag, projecting
to time and position and propagating a lower bound. Then we estimate
the entropy using realized jump matrices on overlapping time intervals.
All constants denoted by \(C\) in qualitative estimates may depend on
\(d,p,\lambda,\Lambda\), and on fixed auxiliary parameters indicated in
the argument.

\subsection{Restarting the laws}\label{high:restart}

For a countable label we denote its entropy by \(\mathsf H\).
We use the chain rule from factoring joint probabilities. Averaging the
concave function \(-x\log x\) shows that further conditioning decreases
mean entropy. Comparing a law \((p_i)\) to positive weights \((u_i)\)
of total mass at most one gives
\(\mathsf H\le\sum p_i\log(1/u_i)\) by multiplying
\(\log(u_i/p_i)\le u_i/p_i-1\) by \(p_i\) on its support. These arguments
apply to countable sums by nonnegativity in the chain rule and the
integrable upper bound whenever the comparison is used. In particular a
label with at most \(m\) values costs at most \(\log m\). Jensen
inequalities here follow by integration of tangent line bounds, with
constant variables handled directly.

On a deterministic continuation of duration at most one let
\(Z^\circ=\sup|V_u-V_{\rm start}|\). Section~\ref{core:law} gives
\(\mathbb P(Z^\circ>y)\le C y^{-p}\), so
\(\mathbb E(1+Z^\circ)\le B\) for some \(B\ge1\) since \(p>1\).
The deviation of position from free flight is bounded by the duration
times \(Z^\circ\). For \(R>0\), the change
\begin{equation}\label{high:scale}
 (t,x,v)=(t_0+R^p u,\ x_0+R^p u v_0+R^{1+p}y,\ v_0+Rz)
\end{equation}
takes a continuation from \((x_0,v_0)\) at \(t_0\) to a motion from
zero with cutoff divided by \(R\). Indeed the flights obey \(y'=z\),
and \(R^pR^d|Rw|^{-d-p}=|w|^{-d-p}\) in the list densities and
survival integrals.

At fixed \(r\) the first absolute moment of the cell index
\(i\in\mathbb Z^{2d}\) is bounded uniformly in the law and time.
This also bounds the second moment of \(-\log P_C(t)\) at the sampled
cell. In fact take probabilities \(u_i\) proportional to
\((1+|i|_\infty)^{-2d-2}\), summable by dyadic shells. On \(P_i\ge u_i\)
use \(\log^2(1/u_i)\le C(1+|i|_\infty)\), and on \(0<P_i<u_i\)
use twice this bound plus \(2\log^2(u_i/P_i)\), whose weighted sum is
bounded by \(2\sum u_i\sup_{0<x<1}x\log^2 x\).
For the entropy itself compare each coordinate index of mesh
\(\ell\le1\) with weights proportional to \(\ell(1+\ell|i|)^{-2}\).
Their sum before normalization is at most three by integral comparison,
and \(\ell |i|\) has bounded mean. Summing over coordinates gives
\(S(r)\le Q_d\log(1/r)+C\). Expanding \(e^{-qx}\) for \(x\ge0\)
with error at most \(q^2x^2/2\) after the linear term gives
\(M_{q,\varepsilon}(r)=1-q S_\varepsilon(r)+O_r(q^2)\) uniformly
in the cap. Consequently
\begin{equation}\label{high:derivative}
 -\lim_{q\downarrow0}q^{-1}\log M_q(r)=S(r).
\end{equation}

\begin{lemma}\label{high:power}
The limit \(D_*\) in Theorem~\ref{high:main} exists, and for each
\(0<b'<D_*\) some \(q>0,\ C<\infty\) give
\(M_q(r)\le C r^{qb'}\) for \(0<r\le1\).
\end{lemma}
\begin{proof}
Let \(m=2d+1,\ H_0=2\cdot9^{2d}\) and
\(C_0=\log\big(H_0\,2^{2d}(4B)^m\big)\). For \(0<q<1/(2m)\)
and \(0<r,R<1\) we claim
\begin{equation}\label{high:powerstep}
 M_q(Rr)\le R^p+e^{qC_0}M_{2q}(r)^{1/2}M_q(R).
\end{equation}
For a fixed law at cap \(\varepsilon\), average the observation time
\(t\) uniformly on \([0,1]\) and an independent lag \(h\) uniformly on
\([0,R^p]\). The contribution of \(t<h\) is at most \(R^p\).
On the rest put \(s'=t-h\) and enlarge the domain to
\(0\le s'\le1,\ 0\le h\le R^p\), extending later rates by the lower
multiplier and an allowed cutoff. The integrand is nonnegative.

At \(s'\) let \(P_i\) be the probabilities of the \(R\)-cells, and
\(\nu_{ij}\) the probabilities of reaching the \(Rr\)-cells \(j\)
after the lag given cell \(i\), ignoring zero-mass cells. In units
\(R^{1+p},R\), let \(y_j\) be the lower corner of \(j\) and set
\[
 T i=(i_x+(h/R^p)i_v,i_v),\qquad W_{ij}=(1+|y_j-Ti|_\infty)^m.
\]
Then \(\sum_i W_{ij}^{-1}\le H_0\). Indeed \(\|T^{-1}\|_{\infty\to\infty}
\le2\), so there are at most \((8\cdot 2^k+1)^{2d}\) indices with
\(2^k\le1+|y_j-Ti|_\infty<2^{k+1}\) for \(k\ge0\).
Convexity with weights proportional to \(W_{ij}^{-1}\) gives
\[
 \sum_j\left(\sum_iP_i\nu_{ij}\right)^{1+q}
 \le H_0^q\sum_i P_i^{1+q}\sum_j\nu_{ij}^{1+q} W_{ij}^q .
\]
By deterministic restart and convexity we may average the bound on
the inner sum from individual starting states in \(i\). Write \(\nu_j\)
for such probabilities and \(\langle\cdot\rangle\) for lag averaging.
Cauchy--Schwarz yields
\[
 \left\langle\sum_j\nu_j^{1+q}W_{ij}^q\right\rangle
 \le\left\langle\sum_j\nu_j^{1+2q}\right\rangle^{1/2}
     \left\langle\sum_j\nu_j W_{ij}^{2q}\right\rangle^{1/2}.
\]
The first factor is bounded by \(2^{2dq}M_{2q,\varepsilon/R}(r)^{1/2}\).
Indeed \eqref{high:scale} gives a single continuation on the unit
interval. At each lag the translated grid meets at most \(2^{2d}\)
old cells per cell. Split the masses at their intersections and use
\((\sum_{i=1}^k a_i)^{1+2q}\le k^{2q}\sum_{i=1}^k a_i^{1+2q}\)
for nonnegative \(a_i\) when recombining. For the second factor,
the starting offsets with their shear, the motion and the fine
width give \(1+|y_j-Ti|_\infty\le4(1+Z^\circ)\) on arrival in
\(j\) in the rescaled motion. Hence the bound is \((4B)^{mq}\)
by \(2mq\le1\). The starting probabilities at \(s'\) are independent
of the chosen lag. Integrating in \(s'\), taking the supremum and then
the cap limit proves \eqref{high:powerstep}.

Put \(D^+=\sup_{0<r<1}(S(r)-C_0)/\log(1/r)\), nonnegative by
letting \(r\) tend to zero. For \(0<b'<D^+\) choose \(r\) attaining
a quotient strictly bigger than \(b'\). By \eqref{high:derivative}
choose \(q\) small enough that \(qb'<p\) and
\(e^{qC_0} M_{2q}(r)^{1/2}<r^{qb'}\). At \(R=r^k u\),
\(k\ge0,\ r\le u<1\), divide \eqref{high:powerstep} by
\((Rr)^{qb'}\). The multiplier on \(M_q(R)/R^{qb'}\) is strictly
below one, and the additive term and starting quotient are at most
\(r^{-qb'}\). A geometric sum gives the asserted power bound,
also at scale one. Jensen applied to the sampled negative log
probability, including the time average, yields
\[
 S(v)\ge -q^{-1}\log M_q(v)\ge b'\log(1/v)-q^{-1}\log C .
\]
Thus the lower limit of the entropy quotient is at least \(D^+\),
including when \(D^+=0\). The upper bound \(Q_d\) gives finiteness,
and the definition of \(D^+\) bounds the upper limit by \(D^+\).
\end{proof}

\subsection{Occupation in time and position}\label{high:projection}

\begin{proposition}\label{high:occupation}
Assume \(D_*>Q_d-1\). For each \(T>0\) and \(\delta>0\) there
is \(\mu>0\) such that every \(g\in C_c((0,T)\times\mathbb R^d)\)
with \(0\le g\le1\) and \(\int g\le\mu\) satisfies
\[
 \limsup_{\varepsilon\downarrow0}\sup_k
   \mathbb E\int_0^T g(t,X_t)\,dt\le\delta
\]
from each deterministic start. The cap needed to approach this
bound may depend on the test and start.
\end{proposition}
\begin{proof}
By \eqref{high:scale} with \(R=T^{1/p}\) we may take horizon one
and start zero. The integral of the transformed test acquires the
factor \(R^{-p-d(1+p)}\), and the occupation is multiplied by \(T\)
on return. Extend the test by zero in time. Use Lemma~\ref{high:power}
with \(Q_d-1<b'<D_*\), and set \(\nu=b'-Q_d+1>0\).

Take a real smooth compactly supported kernel \(\psi\) of zero
integral in position. Write \(h=r^p,\ \ell=r^{1+p}\) with \(0<r<1\),
\(\psi_\ell(x)=\ell^{-d}\psi(x/\ell)\), and set
\[
 f=\psi_\ell *_x g,\qquad
 A_P(t,x,v)=\int_0^1 P(u) f(t+hu,x+huv)\,du
\]
for polynomial weights \(P\). For any fixed mixed derivative
\(\mathcal D\) in \(\ell\partial_{x_i},r\partial_{v_i}\), including
order zero, \(\|\mathcal D A_P\|_\infty\le C\|g\|_\infty\), and
for every \(R\ge1,\ a\in\mathbb R^d\),
\begin{equation}\label{high:band}
 \int_{\mathbb R^{1+d}}\int_{B_R(a)}
 |\mathcal D A_P|^2\,dv\,dt\,dx\le C R^{d-1} r\|g\|_2^2 .
\end{equation}
Here constants may depend on the kernel, weight and differentiation
orders. Since \(hr=\ell\), differentiation under the compact
integrals replaces \(\psi\) by a derivative \(\Psi\) of zero integral
and \(P\) by \(u^jP\) for \(j\) velocity derivatives. This gives
the supremum estimate. Use
\(\widehat F(\xi)=\int e^{-ix\cdot\xi}F(x)\,dx\).

For the one-dimensional squared norm identity used below, take
bounded compactly supported functions continuous except possibly
at finitely many endpoints. In
\(\int |\widehat F|^2\,d\xi/(2\pi)\) insert \(e^{-a'\xi^2/2}\),
\(a'>0\). Absolute integration gives
\(\int\overline F(x)(G_{a'}*F)(x)\,dx\) for the unit-mass centered
Gaussian of variance \(a'\). Indeed the Gaussian integral follows by
squaring and polar coordinates, and integration by parts gives
\(\widehat G_{a'}'(\xi)=-a'\xi\widehat G_{a'}(\xi)\) with value one
for the transform at zero. Differentiation is dominated by a
Gaussian times a linear weight. As \(a'\downarrow0\), use increasing
integration on the frequency side. The convolution converges at
each continuity point by splitting at a fixed neighborhood and
letting its radius decrease, and is bounded by \(\|F\|_\infty\).
This proves the identity. Successive use in position gives the
factor \((2\pi)^{-d}\), since the remaining physical variables have
compact support at each transform here and the partial transforms
are continuous there.

The spatial transform of \(\mathcal D A_P\) is
\[
 \widehat\Psi(\ell\xi)
 \int_0^1 e^{ihu v\cdot\xi}u^jP(u)\widehat g(t+hu,\xi)\,du .
\]
This formula uses absolute integration at fixed \(t,v\). For
\(\xi\ne0\) the transverse velocity section costs at most
\(C_d R^{d-1}\) (one when \(d=1\)). Integrate the squared modulus
of the last integral along the entire longitudinal velocity line.
The identity in \(u\) gives
\[
 \frac{2\pi}{h|\xi|}\int_0^1
       |u^jP(u)\widehat g(t+hu,\xi)|^2\,du .
\]
Subtracting one from the oscillatory factor shows
\(|\widehat\Psi(z)|\le C\min(1,|z|)\), whence
\(|\widehat\Psi(\ell\xi)|^2/(h|\xi|)\le C\ell/h=Cr\).
Reordering nonnegative squares and translating \(t\) proves
\eqref{high:band}.

Let \(\mathcal B_R\) consist of cells whose velocity cube meets
\(B_R(0)\). On a unit interval evaluation is the average plus an
integral of the derivative against a kernel bounded by one, by
integrating the difference from each of the other points.
Expand these representations in all rescaled cell coordinates,
and square by Cauchy--Schwarz. Using volume \(r^{Q_d}\) and
\eqref{high:band} for the resulting mixed derivatives gives
\begin{equation}\label{high:cells}
 \int_0^1\sum_{C\in\mathcal B_R}r^{Q_d-1}
   \sup_{(x,v)\in C}|A_P(t,x,v+a)|^2\,dt
 \le C'R^{d-1}\|g\|_2^2.
\end{equation}
The velocity region is contained in \(B_{R+2\sqrt d}(a)\).
The same estimate holds with two further scaled velocity
derivatives in any unit direction, by expansion in coordinates.

For \(F=h A_{1-u}\) the derivative along a flight is
\(-f+A_1\), by writing the integral in future time with a linearly
decreasing weight before differentiation. This requires only
continuity in time. We have \(F(1)=0\) and \(\|F\|_\infty\le
Ch\|g\|_\infty\). Summing along the list and compensating jump
increments gives
\begin{equation}\label{high:flight}
 \mathbb E\int_0^1 f(t,X_t)\,dt
 =F(0,0,0)+\mathbb E\int_0^1
 (A_1+\mathcal L_k F)(t,X_t,V_{t-})\,dt ,
\end{equation}
where \(\mathcal L_k\) uses the finite jump density of the law.
The rate bound per member suffices for integrability here.

The integrand on the right has cellwise absolute bounds \(B_C(t)\)
such that
\begin{equation}\label{high:cellbounds}
 \sup_{t,C} B_C(t)\le C'\|g\|_\infty,\qquad
 \int_0^1\sum_{C\in\mathcal B_R} r^{Q_d-1} B_C(t)^2\,dt
       \le C'R^{d-1}\|g\|_2^2 .
\end{equation}
Use the cell supremum for \(A_1\). For the jump part pair opposite
increments, taking only positive bounds and dropping the cutoff.
For \(|w|>r\) use the suprema of \(A_{1-u}\) in absolute value
with velocity translations \(w,0,-w\) and coefficients \(1,2,1\)
integrated against \(h\Lambda |w|^{-d-p}\,dw/2\). For smaller marks
use the centered difference identity, with \(\omega=w/|w|\),
\[
 \Delta_w^2 A(v)=
 \frac{|w|^2}{r^2}\int_{-1}^1(1-|z|)
     (r\omega\cdot\nabla_v)^2 A(v+zw)\,dz ,
\]
obtained by integrating twice. The two weights, including the
small-mark factor \(|w|^2/r^2\), have total masses
\(\Lambda\omega_d/(2p)\) and \(\Lambda\omega_d/(2(2-p))\).
Cauchy--Schwarz in the weights and \eqref{high:cells} for each
translation give \eqref{high:cellbounds}. The suprema are measurable
using countable dense subsets before translation.

Cells outside \(\mathcal B_R\) contribute at most
\(C R^{-p}\|g\|_\infty\) by the velocity tail. Inside, split at
\(P_C(t)\le u r^{Q_d-1}\), \(0<u<1\). The integrated sum of
\(P_C(t)^2/r^{Q_d-1}\) there is at most \(u\), and on the rest
the integrated total probability is at most
\((u r^{Q_d-1})^{-q}M_{q,\varepsilon}(r)\). At deterministic times
jumps have probability zero. Thus Cauchy--Schwarz in
\eqref{high:flight} with \eqref{high:cellbounds} and the cap limit
give
\begin{align*}
 &\limsup_{\varepsilon\downarrow0}\sup_k
 \left|\mathbb E\int_0^1 f(t,X_t)\,dt\right|\\
 &\quad\le C\left[(h+R^{-p}+u^{-q}r^{q\nu})\|g\|_\infty
       +\sqrt u\,R^{(d-1)/2}\|g\|_2\right].
\end{align*}
Taking \(u=r^{\nu/2},\ R=r^{-\nu/(4d)}\) makes the last coefficient
\(r^{\nu(d+1)/(8d)}\). For \(\int g\le1,\ 0\le g\le1\) the total is
bounded by \(C r^\gamma\) for some \(\gamma>0\).

For a smooth nonnegative compactly supported spatial bump use
\(\varphi\) proportional to \(e^{-1/(1-|x|^2)}\) on \(B_1\) and zero
outside, normalized to mass one. Each interior derivative vanishes
at the boundary since exponential decay dominates every power of
\((1-|x|^2)^{-1}\). Put \(\psi=\varphi-2^{-d}\varphi(\cdot/2)\).
This tests differences of smoothings at \(\ell\) and \(2\ell\).
Telescope at widths \(2^{-m},\ldots,2^{-J}\) with fixed \(m>J\ge1\)
before the cap limit. The finest residual is bounded uniformly over
laws by the spatial modulus of the fixed test at a constant times
\(2^{-m}\), tending to zero. Summing the bounds and using the
coarse kernel maximum gives
\[
 \limsup_{\varepsilon\downarrow0}\sup_k
 \mathbb E\int_0^1g(t,X_t)\,dt
 \le C2^{-J\gamma/(1+p)}+2^{Jd}\|\varphi\|_\infty\int g .
\]
First choose \(J\) large and then \(\mu\) small.
\end{proof}

\subsection{Propagation and the implication to the equation}\label{high:propagation}

Here we assume \(D_*>Q_d-1\). Work with a profile \(u\) on a
bounded box with a margin in position and velocity, defined also
at all exterior velocities over the same time and position range.
Assume \(0\le u\le1\) everywhere, with \(u\) Borel and
\(u,\partial_tu,\nabla_xu\) continuous on the box including one-sided
time derivatives. Suppose pointwise there that
\begin{equation}\label{high:sub}
 (\partial_t+v\cdot\nabla_x)u+\mathcal L u\le0 ,
\end{equation}
where \(\mathcal L\) uses the original principal values and multiplier
bounds. Only an admissible Borel section in \(w\) at each individual
point is needed. The plus sign before the jump operator corresponds
to the forward motion of this section. In Proposition~\ref{high:criterion}
we reverse time and reflect position, which reverses the transport
derivative while preserving the velocity increments.
The changes
\[
 G_{z,r}(\tau,X,V)=
 (t+r^p\tau,\ x+r^p\tau v+r^{1+p}X,\ v+rV),
 \qquad z=(t,x,v),
\]
preserve the inequality on transformed domains, by \eqref{high:scale}
and substitution in each truncation.

\begin{lemma}\label{high:finite}
On a closed comparison rectangle within the box, from an interior
phase start through an elapsed horizon \(T\), there are laws at every
small cap \(\varepsilon\) for which
\[
 u(\text{start})\ge\mathbb E\,u_c(\text{stop})-\varepsilon T .
\]
Here \(u_c\) equals \(u\) in the rectangle and is nonnegative
everywhere it is evaluated. Stop at the horizon, at first exit from
the open phase rectangle or at an earlier specified observation jump
chosen from past data and the current mark.
\end{lemma}
\begin{proof}
Multiply by a continuous velocity cutoff equal to one near the
rectangle and tapering to zero within the margin, extending by zero,
to obtain \(u_c\). This only lowers nonnegative exterior values in
the generator. At each point freeze its admissible mark section and
choose a positive cutoff below \(\varepsilon\) with residual in
\eqref{high:sub} at most \(\varepsilon/2\) for \(u_c\), possible by
the principal value. Evaluating this fixed finite row on \(u_c\)
is continuous on the rectangle by continuity on its enlarged compact
support and integrable domination. A finite subcover by neighborhoods
where the residual is at most \(\varepsilon\), using the first
applicable neighborhood, gives a joint Borel row and positive minimum
cutoff. Extend by the lower multiplier and an allowed cutoff elsewhere.
This selection uses no joint measurability of the original sections.
Integrating the derivative on flights and compensating jumps through
the stop by Section~\ref{core:law} proves the bound. A jump causing
exit is included even on overshoot. Position is continuous, and a tie
of a mark with a specified flight endpoint has probability zero.
\end{proof}

\begin{lemma}\label{high:steer}
For starting and target phase points in a bounded set, travel times
in a compact subinterval of \((0,\infty)\), and fixed positive
tolerance, every law at sufficiently small cap has probability bounded
below by a positive constant of reaching the target to that tolerance
while staying inside a common bounded open rectangle. The same holds
with the requirement of tracking the target free flight to this
tolerance for a further bounded time.
\end{lemma}
\begin{proof}
For travel time \(T\) use two changes of velocity at \(T/3,2T/3\).
Increments \(z_1,z_2\) give gains \(z_1+z_2\) in velocity and
\(T(2z_1+z_2)/3\) in position relative to free flight. This invertible
map gives uniformly bounded increments. Omit increments below a
sufficiently small fixed length, and for each retained one prescribe
a small interval about its time and a small ball about its value
away from zero. Uniform positive widths with ordered disjoint intervals
are possible. The affine formulas give the desired accuracy with
half the tolerance to spare, including the extra flight, and keep
the prescribed paths bounded.

Let \(T'\) bound the whole duration. Choose \(\ell>0\) with
\((1+T')\ell\) less than the remaining tolerance and allow a margin
in the rectangle. For each fixed list of these prescribed times and
marks run only marks of size at most \(\delta\), inserting the
prescribed list at its times. Take \(\delta\) smaller than the
distances of the prescribed balls from zero, and
\(\varepsilon<\delta\). The probability that the running sum of
these small marks exceeds \(\ell\) in norm is at most
\[
 \omega_d \Lambda T'\delta^{2-p}/((2-p)\ell^2).
\]
Indeed the stopped square uses only small even rows, also after
insertions, and excludes the inserted marks from that sum. Choose
\(\delta\) so that at least half the small-list mass qualifies.
In the full ordered integral with exactly those larger marks the
extra survival factor is at least
\(\exp(-\omega_d \Lambda T'\delta^{-p}/p)\) by splitting survival
on each flight. The inserted densities have a uniform positive
lower bound on the prescribed balls. The remaining factors are
exactly the small-list densities with insertions. Integrating over
the prescribed times and marks gives the positive lower bound,
including the case of an empty prescribed list.
\end{proof}

\begin{lemma}\label{high:full}
Write \(B_0=[-1,1]^{1+2d}\), \(K_0=[-4,-3]\times[-1,1]^{2d}\).
There are constants \(0<\mu<1/2,\ 0<b_0<1\) such that, for \(L>0\),
if \(u\ge L\) on \(B_0\) except on a set of volume at most
\(\mu|B_0|\), then \(u\ge b_0 L\) on \(K_0\).
It suffices to have \eqref{high:sub} on a fixed bounded rectangle
from time \(-4\) to \(1\) with phase margins.
\end{lemma}
\begin{proof}
From any point of \(K_0\) run to time one. By
Lemma~\ref{high:steer} there is uniform positive probability of
reaching a sufficiently small neighborhood of the phase origin at
time \(-1/8\) and tracking it through \(1/8\) with
\(|X|,|V|\le1/8\), staying in a fixed open rectangle through this
interval. Take the rectangle large enough also to contain
\([-1,1]^{2d}\) in its interior. Stop at exit or time one.
Expected time before stopping in the stated smaller region is at
least \(c_1>0\).

Count jumps through this stop from the smaller region into
\(V'\in E_v=B_{1/16}((5/8)e_1)\) with \(u(t,X,V')\ge L/2\).
Their mark lengths are between \(3/8\) and \(7/8\), so for small
caps the density in \(V'\) is at least \(\lambda\).
Take \(0\le\chi\le1\) continuous, supported compactly inside
\((-1,1)^{1+d}\), equal to one on \([-1/8,1/8]^{1+d}\).
Put
\[
 g(t,x)=\chi(t,x)\int_{E_v}
    \min\{1,2(1-u(t,x,v)/L)_+\}\,dv
\]
and extend by zero. This continuous test is bounded by
\(m_v=|E_v|\in(0,1)\), dominates the missed velocity volume in
the smaller region and has integral at most \(\mu |B_0|\).
Apply Proposition~\ref{high:occupation} with tolerance \(m_v c_1/4\)
on elapsed horizon five by shifting the test and extending rates
to that time. Its support stays away from both endpoints.
Choose \(\mu\) sufficiently small, then take the cap sufficiently
small for the fixed start and test. Expected cost on the full path,
hence also up to exit, is at most \(m_v c_1/2\).
Compensation therefore gives expected counted jumps at least
\(\lambda m_v c_1/2\).

The total number of marks in this magnitude range has uniformly
bounded second moment. Its rate is bounded by a fixed constant,
and applying compensation first to the count and then with
increments twice the previous count plus one proves the bound.
Cauchy--Schwarz gives a uniform positive probability of at least
one counted jump. Use the motion in Lemma~\ref{high:finite} with
the additional stop at the first such jump. The full law can be
sampled before reading off either stop. On success \(u_c\ge L/2\)
inside the rectangle. Letting the cap tend to zero proves the result.
\end{proof}

\begin{lemma}\label{high:growth}
There are \(M>5\) and \(c>0\), depending only on the fixed
parameters, for which \eqref{high:sub} on
\([0,M]\times[-M,M]^{2d}\) implies
\[
 \inf_{[0,1]\times[-1,1]^{2d}} u\ \ge c L
\]
whenever \(u>L\) on at least half of
\((3,4)\times(-1,1)^{2d}\), \(L>0\).
\end{lemma}
\begin{proof}
Write \(B(z,r)=G_{z,r}((-1,1)^{1+2d})\), of volume
\(2^{1+2d}r^{D_0}\), \(D_0=p+Q_d\). For a positive integer \(m\)
define
\[
 P(z,r)=\{(t'-b,y-bw,w):(t',y,w)\in B(z,r),\
                       6r^p\le b\le(m+6)r^p\}.
\]
These sets are open and \(P(z,r)=G_{z,r}(P(0,1))\) by substitution.
If \(u\ge L\) on a fraction at least \(1-\mu\) of \(B(z,r)\),
Lemma~\ref{high:full} gives \(u\ge b_0L\) on \(G_{z,r}K_0\).
Then \(u\ge b_m b_0 L\) on \(P(z,r)\) for some \(b_m>0\).
Indeed at unit scale the closure of the preceding set has latest
time at most \(-5\) and bounded phase coordinates. Steer to a fixed
phase ball inside \(K_0\) at time \(-7/2\), apply
Lemma~\ref{high:finite} and let the cap decrease. The constant
\(\mu\) is independent of \(m\).

Let \(E\) be a bounded open set on which \(u>L\), and fix a
small \(r_*>0\). If no center in \(E\) has fraction at least
\(1-\mu\) of \(E\) in its box of radius \(r_*\), take at each
center a smaller positive radius giving exactly this fraction.
Openness gives fraction one for small radii, and the nested boxes
vary continuously in volume. Write \(\mathcal A,\mathcal P\) for
the unions of the selected boxes and their preceding sets. Then
\begin{equation}\label{high:cover}
 |\mathcal A|\ge (1+\mu\,10^{-D_0})|E|,
 \qquad |\mathcal P|\ge \frac{m}{m+6}|\mathcal A|.
\end{equation}
For the first inequality, repeatedly take a remaining box of
radius greater than half the supremum and discard intersecting
boxes. Chosen boxes are disjoint. If infinitely many are chosen
their radii tend to zero by bounded volume, so every original box
is eventually chosen or discarded. An intersecting discarded box
of radius \(r'\le2r\) lies in the enlargement by ten of the chosen
radius \(r\). Indeed by way of an intersection point, the time
difference from the chosen center is at most \(r^p+2(r')^p\le9r^p\),
the coordinatewise velocity difference at most \(r+2r'\le5r\), and
the position error after subtracting the chosen drift at most
\[
 r^{1+p}+2(r')^{1+p}+2(r')^p(r+r')\le41r^{1+p}.
\]
These fit the enlargement since \(p>1\). Thus chosen volume totals
at least \(10^{-D_0}|E|\), and the disjoint missing portions belong
to \(\mathcal A\setminus E\), while \(E\subset\mathcal A\).

For the second inequality use the volume preserving coordinates
\((t',y-t'w,w)\). On a line of fixed last two coordinates each box
slice is an interval \((a,b)\) when nonempty, by affine inequalities.
Its preceding slice \((a-(m+6)r^p,b-6r^p)\) has length at least
\(mr^p\) and belongs to a component \(I\) of the open union of
preceding slices. The original slice lies in \(I\) enlarged to the
right by \(6|I|/m\). Sum over the disjoint components, at most
countably many since each contains a rational, and integrate sections.

Choose \(m\) with \(g_0=(1+\mu10^{-D_0})m/(m+6)>1\), and
\(0<b<\min(1,b_m b_0)\). Without a large box, \(E\cup\mathcal P\)
has volume at least \(g_0|E|\) by \eqref{high:cover}, and \(u>bL\)
there. Begin with the open superlevel set in the stated later box,
of volume at least \(2^{2d-1}\). Choose \(J\) so that
\(2^{2d-1}g_0^J>|D'|\) for \(D'=[2,5]\times[-2,2]^{2d}\).
Choose \(r_*\le1/8\) so small that through \(J\) expansions all
centers stay in \(D'\). Indeed a step from such centers changes time
by at most \((m+7)r_*^p\), velocity coordinatewise by \(r_*\),
and position coordinatewise by at most
\(r_*^{1+p}+(2+3(m+6))r_*^p\). Take all bounds below \(1/(2J+2)\).
Reduce \(r_*\) also so that all preceding comparison times stay
positive. By volume a large box must arise before \(J\) expansions.
On \(G_{z,r_*}K_0\) at this box we have \(u\ge b_0 b^J L\).
Its central time \(t_z-(7/2)r_*^p\) is uniformly later than one
and its section contains a phase ball of fixed positive radius.
One more application of Lemmas~\ref{high:steer} and~\ref{high:finite}
and passage to zero cap give the claim.

All intermediate comparisons use transforms of bounded rectangles
with centers in \(D'\) and radii at most \(r_*\). In the last
comparison the phase coordinates and travel times are uniformly
bounded. Thus \(M\) can be fixed large enough for every comparison
and its margins. Only right derivatives are needed at time zero.
\end{proof}

\begin{proposition}\label{high:criterion}
For \(1<p<2\), \(D_*>Q_d-1\) implies \(\mathrm H\).
\end{proposition}
\begin{proof}
Suppose \(\mathrm H\) fails. Use the first normalization of
Section~\ref{core:pair}, including its individual section treatment
of completed measurability. We obtain Borel \(0\le g_n\le1\) on
\(D\), with the same bounds on the jump sections in \(Q\), residual
bounded by \(\epsilon_n\to0\), and
\[
 g_n(1,0,0)\to1,\qquad g_n(1-e_n,x'_n,v'_n)\to0,\qquad
 e_n\ge0,\quad (e_n,x'_n,v'_n)\to0 .
\]
Choose \(\rho>0\) with \(\rho^p M<1/4,\ \rho\sqrt d M<1/2,\
\rho^{1+p}\sqrt d M<1/2\). Put
\[
 w_n(\tau,X,V)=g_n(1-\rho^p\tau,-\rho^{1+p}X,\rho V),
 \qquad a_n=\rho^p\epsilon_n .
\]
On the box in Lemma~\ref{high:growth} the transport derivative
acquires the factor \(-\rho^p\) by both reflections and the jump
operator the factor \(+\rho^p\), using the transformed multiplier
at increment \(\rho w\). Thus their sum is bounded in absolute
value by \(a_n\). Both
\[
 u_n=\frac{w_n+a_n(2M-\tau)}{1+2a_n M},\qquad
 \widetilde u_n=\frac{1-w_n+a_n(2M-\tau)}{1+2a_n M}
\]
satisfy \eqref{high:sub}. The correction has transport derivative
\(-a_n\) and zero jump term before division. The profiles take
values in \([0,1]\) also for exterior velocities, and their sum is
\(1+2a_n(M-\tau)/(1+2a_n M)\ge1\).
Their strict \(1/3\)-superlevel sets cover the later box. One
occupies at least half, so its profile is at least \(c/3\) on
the earlier box. Yet \(\widetilde u_n(0,0,0)\to0\) and
\(u_n(e_n/\rho^p,-x'_n/\rho^{1+p},v'_n/\rho)\to0\), with both
points eventually in the earlier box. This contradiction proves
the criterion.
\end{proof}

We have proved the first part of Theorem~\ref{high:main}. We now turn
to the estimate for orders close to two. The scale of the covariance may
depend strongly on the motion and on direction. We will compare matrices
from successive windows before estimating the entropy lost in replacing
a flight by a Gaussian. The last step converts these comparisons back to
the fixed grid $\mathcal C_r$.
\subsection{Averaged comparisons of jump matrices}\label{high:windows}

For the rest of this section assume
\[
 \kappa=2/p-1,\qquad a_0=d\kappa\log2,\qquad b=\sqrt{a_0},
 \qquad d a_0\le 2^{-27}.
\]
In particular \(0<b<10^{-4}\). We use \(n=2d\).
At fixed integer depth \(N\ge2\) put \(h_j=2^{-j}\) for \(j\ge0\),
\(c_N=h_N^\kappa\). For matrix calculations repeat the observed
unit list periodically. For a left-open, right-closed interval \(I\)
of length at most one put
\[
 [I]=\sum_{u\in I} w_u w_u^\top,\qquad A(I)=c_N I_d+[I]/|I|.
\]
Here \(w_u\) is a velocity mark. Unless enclosed by a time integral
or sum, estimates on laws are at a fixed time and level. A bar
denotes integration over \(0\le t\le1\) and averaging over
\(1\le j\le N\), also integrating an independent uniform time grid
shift introduced below when present. In an upper bound on a barred
quantity we suppress a uniform vanishing error, in the precise sense
that we bound
\[
 \limsup_{N\to\infty}\limsup_{\varepsilon\downarrow0}
              \sup_k\frac1N\sum_{j=1}^N\int_0^1(\cdots)\,dt .
\]
The order and pair are fixed in these limits. Restrictions to some
times or indices in nonnegative estimates use zero elsewhere.
All inequalities before taking a limiting bound apply to the same
law through all scales.

For positive definite matrices \(C,D'\) let
\[
 R(C,D')=\min\{r\ge0:e^{-r}C\le D'\le e^r C\},\qquad
 \Psi(C,D')=\sum_i(z_i-1-\log z_i)
\]
where the \(z_i\) are eigenvalues of \(C^{-1/2}D'C^{-1/2}\).
Matrix order is the order of quadratic forms. Thus \(R\) satisfies
the triangle inequality, and both quantities are invariant under
common invertible congruence by the order and the characteristic
polynomial of \(C^{-1}D'\), respectively. Norms are Euclidean
operator norms and \(\|\cdot\|_F\) is the Frobenius norm.
We use orthogonal diagonalization of a symmetric matrix, obtained
by maximizing its quadratic form on the unit sphere, differentiating
along tangent directions to get an eigenvector and then inducting
on its invariant orthogonal complement. Matrix functions on positive
matrices act on these eigenvalues. We use
\(\|UTV\|_F\le\|U\|\|V\|\|T\|_F\), by summing the bounds on columns
and using transposition. In particular the first two derivatives
of \(\log\det\) at \(B>0\) in a symmetric direction \(H\) are
\(\operatorname{tr}(B^{-1}H)\) and
\(-\|B^{-1/2}HB^{-1/2}\|_F^2\), by diagonalizing the relative
perturbation in \(\det(B+tH)/\det B\).

\begin{lemma}\label{high:quantiles}
For a deterministic interval of length \(h\le1\),
\[
 \mathbb P(\operatorname{tr}[I]>y^2)\le C h y^{-p},\qquad
 \mathbb E\log(2+\operatorname{tr}[I]/h^{2/p})\le C.
\]
For each \(\epsilon>0\), on an ordinary interval,
\([I]\ge c_\epsilon h^{2/p} I_d\) with probability at least
\(1-\epsilon\), \(0<c_\epsilon\le1\), provided the cap is sufficiently
small compared with \(h^{1/p}\).
\end{lemma}
\begin{proof}
Count marks larger than \(y\), and use the expected sum of squares
for smaller marks, as in \eqref{core:tail}. This applies also on the
pieces of a periodic interval. Integrating the resulting exponential
tail for the log gives the second estimate. For the lower bound
take the \(d\) balls of radius \(r h^{1/p}/(4\sqrt d)\) centered at
\(r h^{1/p}e_i\). For small enough cap each has rate at least
\(c_d\lambda r^{-p}/h\), by its volume and the mark upper radius.
The probability of no mark there is at most \(\exp(-c_d\lambda r^{-p})\).
Indeed delete the ball in the ordered density and retain the extra
survival factor, bounding the remaining normalized list integral
by one. Choose \(r\) small and use a union bound. Taking one mark
per ball as columns and dividing by \(r h^{1/p}\) gives a matrix
at Frobenius distance at most \(1/4\) from the identity, with all
singular values at least \(3/4\). This proves the claim.
\end{proof}

Let \(l_j=\mathbb E\int_0^1\log\det A((t-h_j,t])\,dt\).
For a parent matrix \(C\) and child matrices \(B_i\) of a partition
with length fractions \(p_i\), \(\sum_i p_i B_i=C\). Thus
\begin{equation}\label{high:drop}
 \sum_i p_i\Psi(C,B_i)=\log\det C-\sum_i p_i\log\det B_i.
\end{equation}
This also applies to the geometrically decreasing countable
partitions below. Omitted limit endpoints have no atoms for almost
every time translation. For a fixed list the logs lie between
\(d\log c_N\) and \(d\log(1+c_N+\operatorname{tr}[I_0])+
d\log(1/|I|)\), where \(I_0=(0,1]\). These bounds are integrable with the indicated weights by
Lemma~\ref{high:quantiles}. Periodic translation preserves the time
integral. Consequently \(l_j\) is decreasing, \(l_0\le C\), and
\(l_j\ge-d\kappa N\log2\) even at levels past \(N\).
The total drop divided by \(N\) is at most \(a_0+C/N\).
For a split into \(2^m\) equal children, the barred mean child
divergence is at most \(m a_0\), since each drop occurs at most
\(m\) times. This argument allows a fixed shift of level indices
where lengths are at most one, and translations depending on the
level and child. More generally a partition into dyadic lengths
at relative depths \(m_i\) with constant fractions \(p_i=2^{-m_i}\)
costs at most \(a_0\sum_i p_i m_i\), by summing the nonnegative
\(l_j-l_{j+m_i}\) with these weights.

For halves \(B_1,B_2\) let \(E=C^{-1/2}B_1C^{-1/2}-I_d\).
The second relative matrix is \(I_d-E\). Set
\[
 L=\Psi(C,B_1)+\Psi(C,B_2)
   =-\log\det(I_d-E^2)\ge\|E\|_F^2.
\]
The eigenvalues of \(E\) are in \((-1,1)\). Using
\(\log(1+x)\le x\) and
\(-\log(1-x)=\log(1+x)-\log(1-x^2)\) for \(0\le x<1\) gives
\begin{equation}\label{high:halves}
 R(B_1,B_2)\le2\|E\|+L,\qquad R(C,B_i)\le\|E\|+L,\qquad
 \overline{\mathbb E} L\le2a_0.
\end{equation}
For \(h=h_j,\ t\ge3h\) write
\begin{equation}\label{high:prediction}
 \begin{aligned}
 \tau&=t-2h,\qquad A=A_j(t)=A((t-3h,t-2h]),\\
 D_1&=A((\tau,\tau+h]),\qquad
 A'=A_{j+1}(t)=A((\tau+h/2,\tau+h]).
 \end{aligned}
\end{equation}
Use \(\phi,L_1\) for \(\|E\|_F,L\) of the siblings \(A,D_1\),
and \(\psi,L_2\) for the split of \(D_1\). On
\(g=\{\phi,\psi\le1/4\}\) we have
\begin{equation}\label{high:good}
 \begin{aligned}
 &\tfrac35 A\le D_1\le\tfrac53 A,\qquad
   \tfrac9{20}A\le A'\le\tfrac{25}{12}A,\\
 &\|A^{-1/2}D_1 A^{-1/2}-I_d\|_F\le\tfrac83\phi,\qquad
 \|A^{-1/2}A'A^{-1/2}-I_d\|_F\le\tfrac83\phi+\tfrac53\psi .
 \end{aligned}
\end{equation}
Indeed the sibling eigenvalue ratios are \((1-x)/(1+x)\)
for eigenvalues \(x\) of \(E\). Their differences from one are
bounded by \(8|x|/3\) on \(g\). Congruence of the second split into
the \(A\) coordinates costs at most \(5/3\) in Frobenius norm.
The mean of \(\phi^2+\psi^2\) is at most \(4a_0\) by
\eqref{high:halves} and periodic extension, so
\(\overline{\mathbb P}(g^c)\le64a_0\). The root mean square of the
last bound in \eqref{high:good} on \(g\) is at most
\((8/3+5/3)\sqrt2 b<7b\). Finally the norm of \(c_N D_1^{-1}\)
is at most one and vanishes in averaged quadratic mean. Outside
probability \(\epsilon\) it is bounded by
\(c_\epsilon^{-1}(h_N/h)^\kappa\) by Lemma~\ref{high:quantiles}.
First take small caps for the finitely many levels, then use the
geometric sum divided by \(N\) for fixed \(\kappa>0\), then send
\(\epsilon\) to zero.

\subsection{Quadratic estimates for the time weights}\label{high:squares}

We use two covariance matrices in the order position, velocity.
The vector \((1-u,1)^\top\) describes the effect of a velocity
increment at a fraction \(u\) of a unit flight. Its integrated outer
product gives \(J\). The noise used to smooth the state before a
flight has a negative cross term. Its covariance uses \(M\), chosen
so that the shear over one flight gives the sum in
\eqref{high:shear}. We normalize by \(M\) to put the smoothing noise
in identity coordinates when its directional covariance is the reference matrix.
\begin{equation}\label{eq:timecov}
 M=\begin{pmatrix}1/3&-1/2\\-1/2&1\end{pmatrix},\quad
 J=\begin{pmatrix}1/3&1/2\\1/2&1\end{pmatrix},\quad
 G=(M^{-1/2}JM^{-1/2})\otimes I_d .
\end{equation}
Both two by two
matrices have determinant \(1/12\) and are positive definite. Put
\(m(u)=M^{-1/2}(1-u,1)^\top\), \(K_0(u)=m(u)m(u)^\top\).
Since \(M^{-1}\) has rows \((12,6),(6,4)\),
\(|m(u)|^2\le28\) on \([0,1]\), \(|m(1/2)|^2=13\),
\(|m'|^2=12\), and \(\int_0^1 K_0(u)\,du=M^{-1/2}JM^{-1/2}\)
has trace \(14\). For each actual mark at \(\tau+uh\) in the
window of \(D_1\) put
\[
 z_D=(hD_1)^{-1/2}w,\qquad y=m(u)\otimes(hA)^{-1/2}w,\qquad
 Q_0=\sum yy^\top .
\]

\begin{lemma}\label{high:fourth}
With the averaging convention of Section~\ref{high:windows},
\[
 \overline{\mathbb E}\sum |z_D|^4\le12 a_0,\qquad
 \left(\overline{\mathbb E}{\bf1}_g\|Q_0-G\|_F^2\right)^{1/2}\le120 b.
\]
For any selection of marks satisfying
\(\sum_{\rm sel} yy^\top\le G+I_n\),
\(\overline{\mathbb E}\sum_{\rm sel}|y|^4\le66000 a_0\).
\end{lemma}
\begin{proof}
For a window \(I\) let \(F(I)=\sum_{w\in I}|(|I|A(I))^{-1/2}w|^4\).
The normalized outer products sum to at most \(I_d\), hence every
normalized length is at most one and \(F(I)\le d\). On each half
\(I_i\) put \(z=(|I_i|A(I_i))^{-1/2}w\) and
\(T_i=(|I|A(I))^{-1/2}(|I_i|A(I_i))^{1/2}\).
Then \(T_iT_i^\top=(I_d\pm E)/2\), so
\(T_i^\top T_i=(I_d+E')/2\) with \(\|E'\|_F=\|E\|_F\)
by equality of eigenvalues. The inequality
\((x+y)^2\le(3/2)x^2+3y^2\) gives
\[
 \sum_{w\in I_i}|T_i z|^4\le
   \tfrac38 F(I_i)+\tfrac34\sum(z^\top E'z)^2
 \le\tfrac38 F(I_i)+\tfrac34\|E\|_F^2 .
\]
Here \(\sum |E'z|^2\le\|E'\|_F^2\).
Averaging on periodic intervals, each child mean differs from the
parent mean by at most \(d/N\) by translation and an index shift.
The upper limit \(f_*\) of the parent mean therefore satisfies
\(f_*\le(3/4) f_*+3a_0\), proving the first estimate after
restriction to the ordinary windows.

On any window of length \(h\), use relative time \(u\in(0,1]\)
and the positive matrix measure \(\mu\) with atoms
\((hA(I))^{-1/2}ww^\top(hA(I))^{-1/2}\) and density
\(c_N A(I)^{-1}\). Its total is \(I_d\). Put
\[
 X=\int(u-1/2)\,d\mu,\qquad
 Y=\int((u-1/2)^2-1/12)\,d\mu .
\]
Their norms are at most one. Let \(x_*,y_*\) denote upper limits
of root mean squares of their Frobenius norms on periodic windows.
For symmetric \(Z_i\),
\[
 \left\|\sum_i T_i Z_i T_i^\top\right\|_F^2\le
 \sum_i\|Z_i\|_F^2
\]
since the block matrix \((T_1,T_2)\) has orthonormal rows and
compresses the block diagonal matrix. On the two halves
\(u-1/2=\pm1/4+(u_i-1/2)/2\). Thus the constant parts give
\(\pm E/4\) for \(X\), and cancel for \(Y\), whose two child
terms are \(\pm X_i/4+Y_i/4\). The preceding compression,
the triangle inequality in quadratic mean and the same bounded
index shift give
\[
 x_*\le\sqrt2 b/4+x_*/\sqrt2,\qquad
 y_*\le(x_*+y_*)/(2\sqrt2).
\]
Consequently \(x_*<1.21 b,\ y_*<0.67 b\). In the expansion of
\(K_0(u)\) at \(1/2\), the linear and quadratic coefficient norms
in Frobenius norm are at most \(2\sqrt{13\cdot12}<25\) and \(12\).
Hence the discrepancy of \(\int K_0\otimes d\mu\) from \(G\)
has root mean square at most \(25x_*+12y_*<39b\), by the
two centered weights and the total mass identity. On the ordinary
\(D_1\) windows the floor term vanishes in quadratic mean as proved
above, since \(d\) is fixed. Passing from the \(D_1\) to the \(A\)
coordinates on \(g\) multiplies the discrepancy by at most \(5/3\)
and changes \(G\) by at most \(14(8/3)\phi\) in Frobenius norm.
Thus the bound is \(((5/3)39+14(8/3)\sqrt2)b<120b\).

Finally let \(\Pi\) project onto the eigenvalues greater than \(3/2\)
of \(A^{-1/2}D_1 A^{-1/2}\). By the sibling ratios this requires
\(|x|>1/5\) in \(E\), so \(\operatorname{rank}\Pi\le25\phi^2\).
In the complement of \(I_2\otimes\Pi\) each squared length of \(y\)
is at most \(42|z_D|^2\), since
\(\|(I_d-\Pi)A^{-1/2}D_1^{1/2}\|^2\le3/2\).
In \(I_2\otimes\Pi\) the selected squared lengths sum to at most
\(16\operatorname{rank}\Pi\) by the trace of \(G+I_n\) there, and
each is at most \(15\) by its norm. Adding the two parts in
quadratic mean over the selected list gives
\[
 \left(\overline{\mathbb E}\sum_{\rm sel}|y|^4\right)^{1/2}
 \le (42\sqrt{12}+\sqrt{240\cdot50})b<\sqrt{66000}\,b .
\]
This estimate alone permits a selection depending on later marks.
\end{proof}

\subsection{A record determined by earlier marks}\label{high:record}

The covariance \(A\) in \eqref{high:prediction} may be very
anisotropic. To change coordinates in a mixture we use a common
matrix for each value of a countable record. We update only
directions with large relative changes. Define
\[
 \mathcal S(P,B)=\log\det((P+B)/2)
   -\tfrac12\log\det P-\tfrac12\log\det B
   =\sum_i\log\cosh(x_i/2)
\]
where \(x_i\) are logs of eigenvalues of \(P^{-1/2}BP^{-1/2}\).
The equality follows by diagonalization and shows nonnegativity.

\begin{lemma}\label{high:update}
Given positive definite \(P,L\), one can produce a matrix \(P'\)
by a flag and, on update, a prefix-free binary description given
\(P\). Write \(x_i\) for the log eigenvalues relative to \(P\) of
\(L\), \(k\) for the number with \(|x_i|>1/2\), and \(z_0\) for the
sum of their absolute values. The flag is one precisely for \(k>0\),
and the cost after that flag in natural units is at most \(55d z_0\).
We have \(R(P',L)\le.502\), and for any positive definite \(C,B\),
\begin{equation}\label{high:updatecost}
 \mathcal S(P',B)-\mathcal S(P,B)
 \le -.02 z_0+200\big(\Psi(C,L)+\Psi(C,B)\big).
\end{equation}
\end{lemma}
\begin{proof}
In the coordinates of \(P^{-1/2}\) replace the identity eigenvalues
by \(e^{x_i}\) in the \(k\) specified directions, leaving the others
unchanged. Call the matrix in original coordinates \(H\). Then
\(k\le2z_0,\ R(H,L)\le1/2\), and
\(\mathcal S(H,L)-\mathcal S(P,L)\le-.06 z_0\).
Indeed \(\log\cosh(x/2)/x\) increases on \(x>0\) by convexity and
is greater than \(.06\) at \(1/2\), by
\(\cosh(1/4)\ge1+1/32\) and \(\log(1+u)\ge u-u^2/2\) for \(u\ge0\).

We construct \(P'\) with \(R(P',H)\le.002\) and
\(\operatorname{rank}(P'-H)\le2k\), taking \(P'=P\) if \(k=0\).
In the same normalized coordinates, group the changed directions
by \(m=\lfloor|x_i|\rfloor\) in decreasing order of \(m\).
At each step we rotate the remaining frame along with the group
being rounded, so that the next group stays orthogonal to those
already encoded.
In the orthogonal complement of the already encoded frame, encode
the current ordered orthonormal frame of size \(k_m\) in operator
norm to precision \(\delta_m=10^{-5}e^{-3m}\) by the first covering
center of a fixed net of such frames. A maximal separated set has
size at most \((1+2/\delta_m)^{d k_m}\) by disjoint balls of half
the separation in the rectangular matrix space, contained in the
ball of radius \(1+\delta_m/2\). This also proves existence by
successive selection. Use coordinates of the complement obtained
by orthogonalizing projected standard coordinate vectors and
skipping zeros. All choices are Borel. In detail the ordered
eigenvalues are continuous, since the \(i\)-th largest is the
maximum over \(i\)-dimensional subspaces of the minimum unit
quadratic form there, and hence changes by at most the perturbation
norm. The formula follows by using the top \(i\) eigenvectors
and intersecting any test subspace with the span of eigenvectors
numbered \(i\) and later. On each multiplicity pattern the spectral
projections are polynomial interpolation at the distinct eigenvalues.
Apply the projected coordinate rule to these projections.

For frames \(U_0,V_0\) at distance at most \(\delta_m\) let
\[
 Z=V_0U_0^\top+(I-V_0V_0^\top)(I-U_0U_0^\top).
\]
Then \(ZU_0=V_0,\ Z^\top V_0=U_0\) and \(\|Z-I\|\le3\delta_m\),
by subtracting the same formula with \(V_0=U_0\).
Its orthogonal factor \(O=Z(Z^\top Z)^{-1/2}\) sends \(U_0\) to
\(V_0\), and \(\|O-I\|\le6\delta_m\), since the singular values of
\(Z\) differ from one by at most \(3\delta_m\) and these bound the
change from \(Z\) to \(O\). Rotate the entire remaining frame by
\(O\), fixing previous groups. At this operation the unencoded block
has eigenvalues between \(e^{-(m+1)}\) and \(e^{m+1}\). The ordinary
change is bounded by twice its norm times \(\|O-I\|\), so the relative
operator error is at most \(12\delta_m e^{2(m+1)}\). The sum over
\(m\ge0\) is \(12\cdot10^{-5}e^2/(1-e^{-1})<.00141\).
The sum of the corresponding \(R\) errors is below \(.0015\),
by \(-\log(1-u)\le u/(1-u)\). Round the changed log eigenvalues
down in absolute value to mesh \(10^{-4}\) at the end. This gives
the required \(R\) bound after returning to the original coordinates.
Both \(P'\) and \(H\) differ from \(P\) in rank at most \(k\).

After the flag, send a continuation bit per listed eigenvalue and
an end bit, a unary \(m\) of \(m+1\) bits, one sign bit and \(14\)
fractional bits per entry. Next send each group net index with a
fixed bit length rounded up from its log cardinality in base two.
This costs at most \(d k_m(13+3m)+1\) in natural units per group,
as \(\log(1+2/\delta_m)<13+3m\). The other bits cost at most
\(\sum_i(18+m_i)\log2\) since there is at least one entry.
Thus the cost is at most \(d\sum_i(27+4m_i)\le55d z_0\),
summing only over changed directions, by \(\log2<.7\),
\(|x_i|>1/2\) for \(m_i=0\) and \(|x_i|\ge m_i\) otherwise.
The code is prefix free given \(P\), since the list determines
all later index lengths. For clarity the elementary numerical
bounds used here follow from \(2.718<e<2.719\) by the exponential
series through order seven and a geometric tail, and
\(2/3<\log2<.7\) by integrating the series for \(2/(1-t^2)\)
from zero to \(1/3\).

It remains to compare with \(B\). Replacing \(H\) by \(P'\)
costs at most \(.006 k\) in \(\mathcal S(H,B)\), since the
relative log determinants both before and after adding \(B\)
have at most \(2k\) nonzero terms bounded by \(.002\) in absolute
value. Set
\(D(X)=\log\det(H+X)-\log\det(P+X)\) locally. For
\(X=C^{1/2}\exp(uZ_0)C^{1/2},\ 0\le u\le1\), \(Z_0\) symmetric,
the derivative is \(\operatorname{tr}(J_0 Z_0)\) for
\[
 J_0=T^\top(H+X)^{-1}T-T^\top(P+X)^{-1}T,\qquad
 T=C^{1/2}\exp(uZ_0/2).
\]
Each term is a positive contraction since \(TT^\top=X\).
Their difference has norm at most one and rank at most \(k\)
by the inverse difference identity. In a basis diagonalizing \(Z_0\)
the sum of the absolute diagonal entries of \(J_0\) is at most \(k\),
by comparison with the diagonal of \(|J_0|\).
For real \(x\), \(|x|\le.005+200(e^x-1-x)\). For negative
\(x=-v\) integrate \(1-e^{-t}\ge t/(1+t)\) to obtain
\(e^{-v}-1+v\ge v^2/(2(1+v))\), and use
\(100v^2-(v-.005)(1+v)>0\) by its negative discriminant.
For positive \(x\) the series gives the same bound.
Using the absolute diagonal entries as weights and integrating
with \(Z_0=\log(C^{-1/2}L C^{-1/2})\), then with \(B\) in place of
\(L\), gives
\[
 |D(B)-D(L)|\le .01 k+200(\Psi(C,L)+\Psi(C,B)).
\]
In \(\mathcal S(H,X)-\mathcal S(P,X)\) the terms
\(-\tfrac12\log\det X\) cancel, and the terms independent of \(X\)
drop out when passing from \(L\) to \(B\). Thus the change is
\(D(B)-D(L)\). Combining the decrease at \(L\), the rounding cost
and the last estimate, we have
\[
 -.06z_0+(.006+.01)k\le-.02z_0
\]
since \(k\le2z_0\). This proves \eqref{high:updatecost}.
\end{proof}

Draw one uniform shift on \([0,1]\), independently of the list,
and use this same shift at every level of the dyadic partitions
of the real time line. In each entropy calculation hold
the shift fixed, averaging it externally. At level \(j\ge2\) let
\(I=(l,l+h]\) be the shifted cell containing \(t\), \(h=h_j\).
Call it eligible if \(l\ge3h,\ l+h\le1\). Its descendants are
eligible. Ineligible times at level \(j\) have length at most \(5h\).
For eligible cells put
\[
 B=A(I),\qquad L=A((l-3h,l-2h]),\qquad C=A((l-3h,l+h]).
\]
The cell input \(L\) is fixed. The matrix
\(A=A((t-3h,t-2h])\) in \eqref{high:prediction} slides with \(t\)
inside the cell.
Along each nested sequence begin with \(P=I_d\) at its first
eligible cell and subsequently take \(P\) from the preceding
update. Apply Lemma~\ref{high:update} using \(L\), storing the
entire record \(\mathcal L_j\) through this decision and reading
the output \(P_j\) from it. The record is constant over the cell
and known by \(\tau=t-2h\), since \(l-2h\le\tau\), and earlier
level decisions use still earlier marks. Only \(L\) enters the
decision. Use an empty predecessor initially and set
\(\mathcal L_{N+1}=\mathcal L_N\) at the final observation.
Write \(\mathcal H_2(x)=-x\log x-(1-x)\log(1-x)\).

\begin{lemma}\label{high:recordcost}
On the eligible levels the record satisfies
\begin{align*}
 \overline{\mathsf H(\mathcal L_j\mid\mathcal L_{j-1})}
 &\le \mathcal H_2(162000a_0)+4455000 d a_0,\\
 \overline{\mathbb P}\{R(A,P_j)>3/4\}&\le3000a_0,\\
 R(A,P_j)&\le5+\Psi(C,L)+\Psi(C,A),\\
 \overline{\mathbb E}(\Psi(C,L)+\Psi(C,A))&\le20a_0.
\end{align*}
\end{lemma}
\begin{proof}
First,
\(\overline{\mathbb E}(\Psi(C,L)+\Psi(C,B))\le8a_0\).
Extend to all these cells at levels \(j\ge2\) by periodization
and split \(C\)'s interval into four equal parts. Given \(t\),
\((t-l)/h\) is uniform and independent of the list. For each
fixed fractional offset the time integral is a translation on
the circle, so \eqref{high:drop} bounds the mean child divergence
by \(2a_0\), and both specified children have weight \(1/4\).
The sliding window for \(A\) begins at \(l-3h+v\), \(v=t-l\).
Complete that window to another partition of the same parent.
The remaining lengths \(v,3h-v\) allow two whole \(h\) cells and
binary decompositions of \(v,h-v\), with at most two cells of
length \(h2^{-k}\) per \(k\ge1\) for almost every offset.
The mean relative depth is at most
\(2+\sum_{k\ge1}2\cdot 2^{-k}k/4=3\). The countable form of
\eqref{high:drop} thus bounds the single \(A\) term by \(12a_0\),
proving the last line.

Sum \eqref{high:updatecost} over eligible cells through \(N\)
with length weights. For fixed output \(P_j\) on a cell, passing
from \(B\) to its two children increases the mean \(\mathcal S\)
by at most half the log determinant drop, by concavity of
\(\log\det(P_j+B)\) or \eqref{high:drop} after adding \(P_j\).
The nonnegative drops can be extended to the whole shifted
partition, costing at most \(a_0/2\) on average. Initial charges
on first eligible cells divided by \(N\) vanish. Indeed
\[
 \mathcal S(I_d,B)\le d\log(1+\operatorname{tr}B)
                         -\tfrac12\log\det B .
\]
The trace term has bounded expectation by Lemma~\ref{high:quantiles}.
At fixed \(N\), for sufficiently small caps the same lemma gives
\(\log\det B\ge d\log c_\epsilon+d\kappa\log h_j\) outside a set
of probability at most \(\epsilon\). On that set use the floor
\(\log\det B\ge-d\kappa N\log2\). Thus the expected initial cost is
at most \(C_\epsilon(1+j)+\epsilon d\kappa N\log2\). First eligible cells at level \(j\) have
total length at most \(10h_j\) by the preceding level, also true
at \(j=2\), and are disjoint across levels. Take the indicated
limits and then \(\epsilon\downarrow0\).
The final charges are nonnegative. Hence
\(.02\overline{\mathbb E}z_0\le(200\cdot8+1/2)a_0\), giving
\(\overline{\mathbb E}z_0\le81000a_0\).

The average update probability is at most \(2\overline{\mathbb E}z_0\).
The conditional entropy of a sent description is bounded by its
mean length in natural units, by comparison with \(2^{-\text{bit length}}\)
whose sum is at most one by disjoint binary intervals. Concavity
of the flag entropy, increasing up to \(1/2>162000a_0\), gives
the first line of the lemma. These entropies are finite even
before averaging. At fixed depth the relative log sizes of the
inputs are bounded in absolute mean by the floor and the upper
log moment, and each preceding output is within \(.502\) of its
own input in \(R\).

Finally \(R(A,P_j)>3/4\) implies \(R(A,L)>.24\).
One of the two distances through \(C\) then exceeds \(.12\),
forcing one divergence greater than
\(e^{-.12}-1+.12>1/150\), by the cubic Taylor lower bound.
This gives \(3000a_0\). For the pointwise bound, use \(L,A\le4C\)
and \(-\log x\le1+(x-1-\log x)\), giving each distance through
\(C\) at most \(2\) plus its divergence. Add \(.502\).
\end{proof}

\subsection{Comparing conditional laws of one flight}\label{high:laws}

For probability densities \(f,g\) against a common measure, \(g>0\),
use \(D(f\Vert g)=\int f\log(f/g)\). This is nonnegative by
\(\log x\le x-1\), and its negative part in the integral is at
most \(1/e\) by \(u\log(1/u)\le1/e\). For a bounded test \(F\),
comparison with \(g e^F/\int g e^F\) gives
\begin{equation}\label{high:variational}
 \int f F\le D(f\Vert g)+\log\int g e^F .
\end{equation}
The supremum of the left side minus the log integral equals \(D\):
truncate \(\log(f/g)\) above and below, using the negative part
bound and the dominating function \(1+f/g\) for the exponentials.
The inequality extends by truncation to integrable tests with finite
displayed exponential moment. For two joint laws with the same
mixing probabilities, the joint divergence equals the mean
conditional divergence by factoring densities relative to those
probabilities times the output measure. Dropping the mixing variable
cannot increase divergence by restricting the tests. We write
\(D\) also for divergence of the laws.

With \(M,J\) as in \eqref{eq:timecov}, use the shear
\(T_h(x,v)=(x+hv,v)\) and
\(B_h=\operatorname{diag}(h^{3/2},h^{1/2})\). For \(A>0\) put
\[
 N(h,A)=(B_h M B_h)\otimes A,\qquad N^+(h,A)=(B_h J B_h)\otimes A .
\]
Direct multiplication gives
\begin{equation}\label{high:shear}
 T_h N(2h,A) T_h^\top=N^+(h,A)+N(h,A).
\end{equation}
All Gaussians below with covariance \(C>0\) and mean zero have law
\(\mathcal N(0,C)\), the image of independent real standard
Gaussians under \(C^{1/2}\). The density is
\((2\pi)^{-n/2}(\det C)^{-1/2}e^{-x^\top C^{-1}x/2}\) in dimension
\(n\). Orthogonal invariance follows from this formula, and the
mean and second moment in one standard coordinate are zero and
one by symmetry and integration by parts.

Fix an eligible time and level, the shift and the list through
\(\tau=t-2h\), called the prefix. This determines \(A,P_j\).
Consider the outputs
\[
 \mathcal U=Z_{\tau+h}+\mathcal N(0,N(h,A')),\qquad
 \mathcal V=T_h Z_\tau+\mathcal N(0,N^+(h,A)+N(h,A)).
\]
For \(\mathcal U\) specify the noise conditionally on the physical
list through \(\tau+h\), and for \(\mathcal V\) given the prefix.
Subtract \(T_h Z_\tau\) and apply the linear map
\((M^{-1/2}B_h^{-1})\otimes A^{-1/2}\). In these coordinates
\(\mathcal V\) is centered with covariance \(G+I_n\), and
\(\mathcal U\) has displacement \(\sum y\) and noise covariance
\[
 C'=I_2\otimes A^{-1/2}A'A^{-1/2}.
\]
Indeed a mark at \(\tau+uh\) contributes \((h(1-u)w,w)\) in
physical coordinates, giving precisely the vector \(y\) of
Section~\ref{high:squares}.

\begin{lemma}\label{high:sign}
Let \(W'>0,\ W=W'+yy^\top\), \(u=y^\top W'^{-1}y\).
The log density ratio of the equal mixture of
\(\mathcal N(\pm y,W')\) to \(\mathcal N(0,W)\) is at most
\(u-\log(1+u)\le u^2/2\) pointwise.
\end{lemma}
\begin{proof}
Whitening \(W'\) and using the coordinate along the transformed
\(y\), the log ratio at \(v\) is
\[
 \tfrac12\log(1+u)-\tfrac12u+\log\cosh z-\frac{z^2}{2(1+u)},
 \qquad z=y^\top W'^{-1}v .
\]
The case \(y=0\) gives zero. For \(u>0\) the scalar \(z\) ranges over
the real line. Write
\(I(m)=((1+m)\log(1+m)+(1-m)\log(1-m))/2\) for \(|m|\le1\).
Maximizing \(mz-I(m)\) at \(m=\tanh z\) gives \(\log\cosh z\).
Maximizing next in \(z\) for fixed \(m\) gives supremum
\[
 L(u)=\tfrac12\log(1+u)-\tfrac12u+
 \max_{0\le m\le1}\big((1+u)m^2/2-I(m)\big).
\]
For positive \(u\) the maximizer is the unique \(0<m<1\) with
\[
 u=\frac{\operatorname{arctanh}m}{m}-1
 =\sum_{j\ge1}\frac{m^{2j}}{2j+1}
 \ge \frac{m^2}{3-m^2}.
\]
Indeed the series follows by integration of the geometric series
on compact subintervals, \(2j+1\le3^j\), and the middle expression
increases strictly from zero to infinity. The derivative in the
maximization changes from positive to negative. Thus
\(m^2\le3u/(1+u)\), and the maximizing \(m\) is differentiable
for \(u>0\) by the positive derivative of its defining function
and difference quotients. Differentiating at this critical point
gives \(L'(u)=-u/(2(1+u))+m^2/2\le u/(1+u)\).
By continuity \(L(0)=0\) (at zero the maximizer is zero).
Integrating gives the stated bounds.
\end{proof}

Call the prefix regular when \(R(A,P_j)\le3/4\). On a regular
prefix initialize a displacement \(\widehat S=0\) and
\(W=G+I_n\). Accept a mark in this auxiliary calculation if
\(W-yy^\top\ge I_n/2\), adding \(y\) to \(\widehat S\)
and subtracting \(yy^\top\) from \(W\). Otherwise leave both
unchanged. Keep every mark in the physical path. Recall that
\(Q_0=\sum yy^\top\) uses \emph{all} marks in the window and
\(g=\{\phi,\psi\le1/4\}\) is the event in \eqref{high:good} for
the two successive splits. Put
\[
 \delta=\|Q_0-G\|_F,\qquad E=g\cap\{\delta\le1/2\},\qquad
 F=\{\text{irregular prefix}\}\cup E^c .
\]
On a regular prefix define \(\widehat{\mathcal U}\) by
\(\widehat S\) plus a Gaussian with covariance \(W\), except on
\(E\), where we use \(C'\) and the same noise as \(\mathcal U\).
Indeed on \(E\) all marks pass since \(Q_0\le G+I_n/2\).
On irregular prefixes use a fresh copy of \(\mathcal V\) from
its prefix law. Return to physical coordinates in each case.
On \(F\) the two final noises of \(\widehat{\mathcal U},\mathcal U\)
are independent given the physical list. Off \(F\) the outputs
coincide. Lemmas~\ref{high:fourth}, \ref{high:recordcost} and
\eqref{high:good} give
\begin{equation}\label{high:flag}
 \overline{\mathbb P}(F)\le (3000+64+4\cdot120^2)a_0\le61000a_0 .
\end{equation}

\begin{lemma}\label{high:conditional}
Let \(\mathcal K\) be the divergence of the conditional law of
\(\widehat{\mathcal U}\) given the prefix against the law of
\(\mathcal V\) on that prefix. Then
\(\overline{\mathbb E}\mathcal K\le153000a_0\).
\end{lemma}
\begin{proof}
The affine coordinates fixed by the prefix preserve a density
ratio. Irregular prefixes give zero divergence. On a regular
prefix fix a bounded Borel test \(f\) in the transformed coordinates
and write
\[
 L_f(x,W)=\log\mathbb E\exp(f(x+\mathcal N(0,W))).
\]
For an accepted \(y\), \(W'=W-yy^\top\), averaging
\(L_f(x\pm y,W')\) over one fair sign gives at most
\(L_f(x,W)+2|y|^4\). Indeed move the average inside the log by
concavity and use Lemma~\ref{high:sign} with
\(y^\top W'^{-1}y\le2|y|^2\). The conditional expectation of the
final \(L_f(\widehat S,W)\) is therefore at most \(L_f(0,G+I_n)\)
plus the conditional expected sum of \(2|y|^4\) over accepted
marks. This follows by compensating successive changes, pairing
opposite marks in each row since the current acceptance test is
even. The test is bounded and the expected count finite for each
motion. No future event has been conditioned on in this estimate.

Apply \eqref{high:variational} given the physical list at the end.
Off \(E\) the noise is unchanged. On \(E\) the extra cost is
\[
 D(\mathcal N(0,C')\Vert\mathcal N(0,W))=
 \tfrac12\Psi(W,C')\le \frac{\|C'-W\|_F^2}{4(9/20)^2}.
\]
The identity follows by integrating the log ratio of Gaussian
densities. The inequality follows from the second derivative of
negative log determinant along the segment after subtraction of
the linear term, since both endpoints are at least \((9/20)I_n\)
by \eqref{high:good} and the acceptance test.
On \(E\), \(W=G+I_n-Q_0\), so
\(\|C'-W\|_F\le\delta+\sqrt2\|A^{-1/2}A'A^{-1/2}-I_d\|_F\),
with restricted root mean square at most \((120+7\sqrt2)b<130b\).
Taking the test supremum from \eqref{high:variational} on each
fixed prefix and then averaging proves
\[
 \overline{\mathbb E}\mathcal K
 \le \left(2\cdot66000+\frac{130^2}{4(9/20)^2}\right)a_0
 <153000a_0 ,
\]
by Lemma~\ref{high:fourth}. Conditional densities and divergences
are measurable by integration over the continuation lists and
Gaussian variables. The bound uses no selection of optimizing tests.
\end{proof}

\subsection{Entropy of mixtures}\label{high:mixtures}

For a density \(f\) let \(\mathfrak h(f)=-\int f\log f\),
also written with the random variable as argument. Conditional
entropy is averaged over the conditioning variable. Concavity
gives the lower bound by further conditioning, and for a discrete
label the cost of removing the label is at most its Shannon entropy,
since a mixture dominates each weighted component. The continuous
chain rule follows by factoring a joint density, taking conditional
densities by division where the marginal is positive. A common
invertible affine map adds its log absolute determinant to
differential entropy, by substitution. A Gaussian in dimension
\(n\) with covariance \(C\) has entropy
\(n\log(2\pi e)/2+(\log\det C)/2\) by the density formula.
The product of standard Cauchy densities gives the upper bound
\begin{equation}\label{high:cauchy}
 \mathfrak h(Y)\le n\log\pi+n\,\mathbb E\log(1+|Y|^2/n)
\end{equation}
by nonnegativity of divergence and concavity of log across coordinates.
Here \(\int(1+x^2)^{-1}\,dx=\pi\) over the line by the arctangent.

All these uses have finite absolute log integrals. At fixed depth
the floor and Lemma~\ref{high:quantiles} bound the log sizes of
the matrices and their inverses in mean, including \(P_j\) by
\(R(P_j,L)\le.502\), and the final auxiliary covariance lies
between \(I_n/2\) and \(G+I_n\) before any replacement. The
replacement \(C'\) has the same required log integrability by
the floor and upper log moments. The states have finite first
moment, and the accepted displacements have finite log moments
since for each positive minimum cutoff the expected sum of
physical mark lengths is finite by \(p>1\) and compensation.
Products and sums of factors with finite
\(\mathbb E\log(2+|\cdot|)\) retain this bound by multiplying
\(2+|\cdot|\) bounds. Thus all mixture means and Gaussian draws,
also after the specified coordinate maps, have finite log moments.
The positive log part under a mixture density is integrable by
convexity of \(x\log^+ x\) and the Gaussian maximum bounds.
The negative log part is bounded in integral by comparison with
the Cauchy product density \(q\), splitting at \(f=q\) and using
\(f\log(q/f)\le q/e\) below it. The same arguments hold for the
joint density on \(F\) by independent final noises given the
list, and after conditioning on countable labels with the
probability weights retained. For continuous conditioning the
corresponding conditional logs are differences of integrable
logs of joint and marginal densities. Mixture conditioning can
be performed by weighting each component by its density at the
observed point and normalizing. These operations use Borel list
and density integrals. The countable records have finite entropy
as above.

\begin{lemma}\label{high:rotation}
With the shift and time held fixed in each conditional entropy,
\[
 \overline{\mathfrak h(\mathcal V\mid\mathcal L_j)
   -\mathfrak h(\widehat{\mathcal U}\mid\mathcal L_j)}
 \le \mathcal H_2(3000a_0)+153000a_0+2710\sqrt{d a_0}.
\]
\end{lemma}
\begin{proof}
Condition on one positive-probability class of the record and
regular prefix flag, retaining the random prefix \(i\) with its
conditional law. Use the common linear map
\(\big((J+M)^{-1/2} B_h^{-1}\big)\otimes P_j^{-1/2}\).
In these coordinates \(\mathcal V\) given \(i\) has form
\(Y=m_i+B_i Z\) for standard normal \(Z\), with \(B_i\) the
positive square root of \(I_2\otimes P_j^{-1/2} A P_j^{-1/2}\).
Both \(\|B_i\|\) and \(\|B_i^{-1}\|\) are at most \(e^{3/8}\).
Let \(f\) be the mixture density of \(Y\) in this class, and
\(L=\log f\). Differentiating the positive mixture gives
\(\nabla L(Y)=-\mathbb E[B_i^{-\top}Z\mid Y]\) with posterior
weights proportional to each component density. Gaussian derivatives
are uniformly bounded in the component means at each fixed order
because of the covariance bounds.

For \(\theta>0\) with \(u=(\pi/2)^2e^{3/2}\theta^2\le.01\), we claim
\begin{equation}\label{high:rotationbound}
 \log\mathbb E e^{\theta(L(Y)-\mathbb E[L(Y)\mid i])}
 \le-\tfrac n2\log(1-u)\le6n\theta^2.
\end{equation}
By Jensen introduce an independent standard \(Z'\) at the same
prefix and subtract \(L(m_i+B_i Z')\) inside the exponential.
Rotate \(Z_v=Z\cos v+Z'\sin v\) over \(0\le v\le\pi/2\).
At each angle \(Z_v,\dot Z_v\) are independent standard Gaussian
vectors by orthogonal invariance. Express the difference of logs
as the negative integral of the derivative on the angle interval
and apply Jensen for uniform angle. Integrating out \(\dot Z_v\)
by completing the square bounds the moment by
\[
 \mathbb E\exp\big((\pi/2)^2\theta^2|B_i^\top\nabla L(Y)|^2/2\big).
\]
Remove \(B_i^\top\) by its norm bound, then use Jensen with the
posterior derivative formula and the inverse norm bound. The
result is at most \(\mathbb E e^{u|Z|^2/2}=(1-u)^{-n/2}\)
by Gaussian integration. Finally \(-\log(1-u)\le u/(1-u)\)
gives the coefficient six. For example \(\pi<22/7\) follows
by polynomial division and integration of the positive
\(x^4(1-x)^4/(1+x^2)\) on \((0,1)\), whose integral is \(22/7-\pi\).

The two joint laws of prefix and output for
\(\widehat{\mathcal U},\mathcal V\) have identical prefix
probabilities. Their divergence is the class mean \(\mathcal K_*\)
of \(\mathcal K\). The marginal divergence is at most
\(\mathcal K_*\), which is finite by the conditional proof at
fixed depth, using the deterministic bound on the accepted trace
and the bounded replacements on \(E\). Thus \(L\) is integrable
also under \(\widehat{\mathcal U}\). Indeed subtract the log density ratio
from its integrable own log density and use the negative part
bound for the ratio. The centering term in \eqref{high:rotationbound}
has the same integral under both joint laws. Applying
\eqref{high:variational} to the centered log times \(\theta\)
and using \eqref{high:rotationbound} yields, in the class,
\begin{align*}
 \mathfrak h(\mathcal V)-\mathfrak h(\widehat{\mathcal U})
 &=D(\widehat{\mathcal U}\Vert\mathcal V)
   +\mathbb E L(\widehat{\mathcal U})-\mathbb E L(\mathcal V)\\
 &\le (1+\theta^{-1})\mathcal K_*+6n\theta .
\end{align*}
This difference is unchanged on undoing the common map. On the
irregular flag the two laws coincide. Removing that flag costs
at most its binary entropy. Take \(\theta=113 b/\sqrt d\),
for which \(u\le(\pi/2)^2e^{3/2}113^2\,2^{-27}<.01\).
Average over classes, times, shifts and levels. Lemmas
\ref{high:recordcost} and~\ref{high:conditional}, flag concavity
and \(153000/113+12\cdot113<2710\) give the claim.
\end{proof}

\begin{lemma}\label{high:exception}
With \(q_*=61000a_0\),
\[
 \overline{\mathfrak h(\widehat{\mathcal U}\mid\mathcal L_j)
              -\mathfrak h(\mathcal U\mid\mathcal L_j)}
 \le80d q_*+130d a_0+\tfrac54 q_*\log(e/q_*).
\]
\end{lemma}
\begin{proof}
Use common coordinates \((M^{-1/2}B_h^{-1})\otimes P_j^{-1/2}\)
at each value of the record. A translation by the initial state
may be unknown from the record, so we cancel it only in the
difference of the two outputs. Write
\[
 r_0=R(A,P_j)+R(A,D_1)+R(A,A'),\qquad q=\mathbb P(F)
\]
at fixed time, shift and eligible level. By \eqref{high:halves},
\(R(A,D_1)\le2+L_1\) and \(R(A,A')\le3+L_1+L_2\).
Each of the split divergences \(L_1,L_2\) has barred mean at
most \(2a_0\). Together with the \(20a_0\) in
Lemma~\ref{high:recordcost} these contribute the coefficient
\(20+2\cdot2+2=26\). Using \eqref{high:flag} gives
\begin{equation}\label{high:risk}
 \overline{\mathbb E}{\bf1}_F r_0\le10 q_*+26a_0 .
\end{equation}

On \(F\) the difference \(\widehat{\mathcal U}-\mathcal U\)
in the common coordinates is a signed sum of at most four terms,
the physical displacement, its accepted part (zero on irregular
prefixes), and the two Gaussian noises. Each mark list in these
coordinates has sum of outer products bounded by \(28 e^{r_0}I_n\).
Indeed \(m(u)m(u)^\top\le28 I_2\), \(\sum ww^\top\le hD_1\)
and \(D_1\le e^{r_0}P_j\). The conditional noise covariances
on \(F\) satisfy the same bound since \(W\le G+I_n\) and the
actual noise uses \(A'\).

For any of the four terms \(W_0\) and each integer \(k\ge0\),
\begin{equation}\label{high:signtail}
 \mathbb P\{F,\ k\le r_0<k+1,\ |W_0|>x\}
 \le 5^n\exp[-x^2/(8\cdot28 e^{1+k})]\qquad(x>0).
\end{equation}
For a fixed unit direction write \(\xi_i\) for projections of the
successive displacement terms in the physical or accepted list.
For \(\theta>0\) the prefix conditional mean of
\(\exp(\theta\sum\xi_i-\theta^2\sum\xi_i^2/2)\) is at most one.
Indeed at the next mark the current acceptance rule is even and
the projection odd, and the mean of the two sign multipliers
is \(\cosh(\theta\xi_i)e^{-\theta^2\xi_i^2/2}\le1\) by the series.
If there is no next mark the multiplier is one. Iterate first
for a finite count bound, then use nonnegativity and almost sure
finiteness of the list (equivalently integrate the increasing
infima over tails). Thus the probability of projection exceeding
\(x/2\) with \(\sum\xi_i^2\le28 e^{1+k}\) is bounded by the stated
exponential by optimizing \(\theta\), before any restriction on
future events. For the Gaussian terms use the scalar exponential
moment given the list. A Euclidean \(1/2\)-net on the sphere has
size at most \(5^n\) by disjoint balls of radius \(1/4\), and one
net direction has projection at least half the length. This
proves \eqref{high:signtail}.

Set
\[
 H_0=\left(\frac{|\widehat{\mathcal U}-\mathcal U|^2}
                  {16\cdot8\cdot28 e\, e^{2r_0}}-4n\right)_+ .
\]
If the norm of the difference exceeds a threshold then some term
exceeds one quarter of it. Thus for \(z\ge0\),
\[
 \mathbb P(F,\ H_0>z)
 \le4\cdot5^n\sum_{k\ge0}\exp(-(4n+z)e^k)\le e^{-z},
\]
using \(e^k\ge1+k,\ n\ge2\). On \(F\),
\[
 \log(1+|\widehat{\mathcal U}-\mathcal U|^2/n)
 \le13+2r_0+H_0/(4n),\qquad
 \mathbb E{\bf1}_F H_0\le q\log(e/q).
\]
The first inequality uses \(1+16\cdot8\cdot28 e\cdot4<e^{13}\)
and \(\log(1+x)\le x\), the second integrates
\(\min(q,e^{-z})\), taking zero for \(q=0\).

Off \(F\) the outputs agree. On \(F\) their joint density is
available by the independent final noises. In the entropy difference
given the record and \(F\), the chain rule leaves
\[
 \mathfrak h(\widehat{\mathcal U}\mid\mathcal U,\mathcal L_j,F)
 -\mathfrak h(\mathcal U\mid\widehat{\mathcal U},\mathcal L_j,F).
\]
In the first term translate by \(-\mathcal U\) and apply
\eqref{high:cauchy}. After multiplication by \(q\) this costs at most
\[
 nq(\log\pi+13)+2n\mathbb E{\bf1}_F r_0+q\log(e/q)/4.
\]
For the second condition further on the physical list. The actual
last Gaussian in the common coordinates has covariance at least
\(e^{-r_0}I_n\), so its weighted entropy is at least
\(nq\log(2\pi e)/2-d\mathbb E{\bf1}_F r_0\).
Removing the flag costs at most \(\mathcal H_2(q)\le q\log(e/q)\),
since \(-(1-q)\log(1-q)\le q\). The term proportional to \(dq\)
before the \(r_0\) estimate has coefficient
\(2(\log\pi+13-\tfrac12\log(2\pi e))<30\).
Now use \eqref{high:risk}, \eqref{high:flag} and concavity and
monotonicity of \(q\log(e/q)\) on \([0,1]\). The coefficient on
\(\overline{\mathbb E}{\bf1}_F r_0\) is \(5d\), giving the result.
\end{proof}

\subsection{Summation and return to the fixed grid}\label{high:close}

\begin{proof}[Completion of the proof of Theorem~\ref{high:main}]
At fixed \(t\) and shift, begin at the first eligible level \(i\le N\),
omitting times with no eligible level through \(N\).
For \(i\le j\le N+1\) put
\[
 Y_j=Z_{t-2h_j}+\mathcal N(0,N(2h_j,A_j(t))),\qquad
 H_j(t)=\mathfrak h(Y_j\mid\mathcal L_j).
\]
The noise is specified conditionally on the list through the
displayed state time, and only the marginals are required.
In a transition \(j\to j+1\), \(\mathcal V\) has the law of
\(T_{h_j}Y_j\) given the current record by \eqref{high:shear}.
This shear has determinant one. The output \(\mathcal U\) has
the law of \(Y_{j+1}\) with the old record retained since
\(2h_{j+1}=h_j\) and \eqref{high:prediction} uses the correct
successor matrix. The new record includes the old one. Thus
\[
 H_{j+1}(t)\ge H_j(t)
  -\big(\mathfrak h(\mathcal V\mid\mathcal L_j)
         -\mathfrak h(\mathcal U\mid\mathcal L_j)\big)
  -\mathsf H(\mathcal L_{j+1}\mid\mathcal L_j).
\]
The final transition requires no new record. Summing over these
levels, times and shifts and dividing by \(N\), we may bound the
record term by the full cost including first records. The two
entropy differences through \(\widehat{\mathcal U}\) are bounded
by Lemmas~\ref{high:rotation} and~\ref{high:exception}.
Together with Lemma~\ref{high:recordcost} this gives total mean
loss at most
\begin{align*}
 &2710\sqrt{A_*}+
 (153000+80\cdot61000+130+4455000) A_*\\
 &\hspace{12mm}{}+13(3000+5\cdot61000/4+162000) A_*<1/3,
 \qquad A_*=2^{-27}.
\end{align*}
Indeed \(a_0\le d a_0\le A_*\). Bound each binary entropy by
\(x\log(e/x)\), evaluate this increasing function at the largest
allowed arguments \(3000 A_*,61000 A_*,162000 A_*\) with middle
weight \(5/4\), and use \(\log(e/(3000 A_*))<13\) from \(e>2.718\).
The final rational check uses \(\sqrt{A_*}<1/11585\).

The integrated initial entropies divided by \(N\) have nonnegative
lower limit uniformly in the same order of limits. Indeed
conditioning further on the prefix bounds the initial entropy
from below by
\[
 d\log(2\pi e)+(d/2)\log\det M+2d\log(2h_i)
                           +\mathbb E\log\det A_i(t).
\]
This follows by the block determinant in \(N(2h_i,A_i)\).
The times starting at \(i\) have length at most \(10h_i\),
so the integrated cost of \(1+i\) is bounded. At each such time
the window is ordinary. For small caps at fixed \(N\),
Lemma~\ref{high:quantiles} gives
\(\log\det A_i\ge d\log c_\epsilon+d\kappa\log h_i\) outside
probability \(\epsilon\), and the floor gives
\(-d\kappa N\log2\) everywhere as a lower bound. Thus the additional
loss after division by \(N\) is at most \(\epsilon d\kappa\log2\)
in the limit. Send \(\epsilon\) to zero.

At the final observation write \(r_N=h_N^{1/p}\) and let
\(C(t-h_N)\) be the grid index of the state \(Z_{t-h_N}\)
at mesh \(r_N\). We have
\begin{equation}\label{high:finalgrid}
 H_{N+1}(t)\le\mathsf H(C(t-h_N))+Q_d\log r_N+C .
\end{equation}
Drop the record, condition on the grid cell and pay its entropy.
Subtract the cell corner and divide by the mesh, \(h_Nr_N\)
in position and \(r_N\) in velocity. The rescaled state is in a
unit box and the noise has covariance \(M\otimes(A_{N+1}/c_N)\)
given the path because \(r_N^2=h_Nc_N\). The expectation of
\(\log(2+\|A_{N+1}\|/c_N)\) is bounded independently of \(N\)
by Lemma~\ref{high:quantiles} for the window of length \(h_N/2\),
since \((h_N/2)^\kappa/c_N\le1\).
Writing the noise as a matrix times an independent standard
Gaussian therefore bounds the averaged rescaled entropy by
\eqref{high:cauchy}. The log Jacobian gives exactly \(Q_d\log r_N\).

At each shift, omitted times have length at most \(5h_N\).
Integrating \eqref{high:finalgrid} and extending the nonnegative
grid entropy integral to all of \([0,1]\) is legitimate because
\(t-h_N\in[0,1]\) on the retained times and translation preserves
length. The fraction multiplying the log Jacobian tends to one.
Combining the bounds, taking the infimum over the motions and
then the cap limit at each depth gives
\[
 \liminf_{N\to\infty}\frac{S(r_N)}{N}
      \ge Q_d\frac{\log2}{p}-\frac13.
\]
As \(\log(1/r_N)=N(\log2)/p\), Lemma~\ref{high:power} gives
\(D_*\ge Q_d-p/(3\log2)>Q_d-1\) since \(p<2<3\log2\).
The condition \(d a_0\le2^{-27}\) is exactly
\(s\ge(1+2^{-27}/(d^2\log2))^{-1}\), which implies \(p>1\)
and includes the lower endpoint. Proposition~\ref{high:criterion}
gives \(\mathrm H\) for each fixed positive finite pair.
\end{proof}

\section{One smooth shape for all failing parameters}\label{shape:section}
So far the coefficient could vary from test to test. We now ask for
one function of time, phase and increment, with only the size of its
contribution changing with the ellipticity ratio. A difficulty is that
different orders may require incompatible choices on the same range of
increments. We use oscillations in velocity to distinguish the parameters,
then place successive constructions on smaller ranges of increments.

Fix the dimension \(d\). In this section write
\[
 \Theta=(0,2)\times(1,\infty),\qquad \theta=(p,K),\qquad
 \mathcal F_d=\{\theta\in\Theta:H\text{ fails at }(p,1,K)\}.
\]
By Proposition~\ref{ratio:joint} the set \(\mathcal F_d\) is relatively
closed. A shape \(A\) is a smooth function on
\(\mathbb R\times\mathbb R^{2d}\times(\mathbb R^d\setminus\{0\})\),
even in \(w\), with values in \([0,1]\). Use
\[
 a_K[A]=1+(K-1)A,\qquad m_K=(1+K)/2,\qquad \nu_p(w)=|w|^{-d-p}.
\]
We construct one shape \(A_d\) independent of both parameters.
For every \(\theta\in\mathcal F_d\) we will obtain bounded data for
this single multiplier and positive spatial gaps at arbitrarily small
distances. Regular parameters then follow by inclusion in the full
class.

\subsection{A modification on a finite range of marks}\label{shape:modify}

Call a shape a finite background if all its derivatives are bounded
and it equals \(1/2\) outside a compact range of radii in \((0,\infty)\).
For a full-space evolution on a slab of length at most one we always
use initial data in \([0,1]\) smooth with bounded phase derivatives
of all orders. In the comparisons below the reversed motion starts
at the observation, uses physical time decreasing at unit speed,
\(X'=-V\), and adds \(w\) to \(V\) at a jump.

\begin{lemma}\label{shape:parameters}
For a fixed finite background and datum the homogeneous evolution
for \(a_K[A]\) has phase derivative bounds of every fixed order
uniform over each compact \(J\subset\Theta\). Its values are continuous
in the parameters in the supremum norm on the slab.
\end{lemma}
\begin{proof}
Use \S\ref{core:sm} with constant base \(m_K\). The remainder,
including each fixed phase derivative of its coefficient, has
uniformly bounded absolute mass on \(J\), since it vanishes near
zero. Positivity for the finite iteration uses the full coefficient.
This proves the asserted bounds and the range \([0,1]\). For
continuity take a fixed evolution \(u\) at \((p,K)\) and insert it
in the equation at \((p',K')\). The new source is bounded in
absolute value by
\[
 C_u\int \min(1,|w|^2)
 \big(K|\nu_{p'}(w)-\nu_p(w)|+|K'-K|\nu_{p'}(w)\big)\,dw .
\]
This uses evenness, the Hessian of \(u\), and the range bound.
The integral tends to zero by uniform smallness of the two tails
for orders in a compact subinterval of \((0,2)\) and convergence
on the middle annulus. Linear comparison in \S\ref{core:sm} at
the new parameters proves the claim.
\end{proof}

\begin{lemma}\label{shape:local}
At fixed \(\theta\) let a sequence of continuous even multipliers
in \([1,K]\) converge locally uniformly on a slab away from \(w=0\)
to another such multiplier. Suppose each of these multipliers,
including the limit, admits the smooth homogeneous evolution of
\S\ref{core:sm} for a common initial datum. Then the evolved values
at each fixed observation converge.
\end{lemma}
\begin{proof}
Denote the varying multiplier by \(a_j\), the limit by \(a\), and
the evolution for \(a\) by \(u\). Use a reversed finite motion for
\(a_j\) at cutoff \(e>0\). By the flight and compensation identities
of \S\ref{core:law}, the difference between the expected initial
datum at the end of this motion and the value of \(u\) at the
observation is the expected integral of
\(-Tu+L_{p,e}^{a_j}u\), where \(L_{p,e}\) retains \(|w|>e\).
Its absolute value is bounded by \(C_u e^{2-p}\) for the omission
plus the expected time integral of
\[
 G_j(t,x,v)=C_u\int \min(1,|w|^2)|a_j-a|(t,x,v,w)\nu_p(w)\,dw .
\]
The bounded Hessian and range of \(u\) justify the estimate and
the integration. The \(G_j\) are uniformly bounded globally and
converge uniformly to zero on compact sets of states and slab
times by cutting off the integrable tails. For a fixed start, the
probability that the motion leaves a sufficiently large compact
phase box is uniformly small in \(j,e\), by the velocity supremum
bound of \S\ref{core:law} and the flight length bound by that same
supremum. Thus the expected integral of \(G_j\) tends to zero
uniformly in \(e\). For each fixed \(j\) let \(e\downarrow0\) first.
The expected initial value then gives the evolved value for \(a_j\)
by its own cutoff estimate in \S\ref{core:sm}. Taking \(j\to\infty\)
proves convergence without any common derivative bound for the
varying solutions.
\end{proof}

Use four disjoint time intervals. Set
\[
 T_0=1/64,\qquad t_c=9/16+3cT_0,\qquad
 I_c=(t_c-T_0/2,t_c+3T_0/2),\qquad c=0,1,2,3 .
\]
The closed observation slabs \([t_c,t_c+T_0]\) lie inside these
intervals, all contained in \((1/2,1)\).

\begin{lemma}\label{shape:extension}
Let \(A_0\) be a finite background equal to \(1/2\) for
\(0<|w|\le r\), with \(0<r<1\). Given \(\theta\in\mathcal F_d\),
a time interval index \(c\in\{0,1,2,3\}\) and \(0<\sigma<1/4\), there are a smooth
even change \(D_{\rm loc}\) compactly supported in
\(I_c\times\mathbb R^{2d}\times\{0<|w|<r\}\), a smooth compactly
supported initial position function \(\psi\) in \([0,1]\), and a
vector \(0<|y|<\sigma\) such that \(A_0+D_{\rm loc}\) is a finite background.
For every parameter in a neighborhood of \(\theta\), its evolution
\(u\) from \(\psi\) at \(t_c\) satisfies
\begin{equation}\label{shape:individual}
 u(t_c+T_0,0,0)-u(t_c+T_0,y,0)>0.90 .
\end{equation}
\end{lemma}
\begin{proof}
By Corollary~\ref{ratio:tests} take a time-one gap arbitrarily close
to one at the given parameters. Use the reflection there if needed.
Transfer the test to the observation slab by substituting
\[
 \left((t-t_c)/T_0,\ x/b^{1+p},\ v/b,\ w/b\right),\qquad
 b=T_0^{1/p},
\]
in the solution and its multiplier, with the last argument relevant
only to the multiplier. Transport and the jump operator acquire the
same factor \(b^{-p}=1/T_0\), and the displacement is multiplied by
\(b^{1+p}\), so choose it nonzero and less than \(\sigma\). Denote
the rescaled initial position function by \(\psi\), its multiplier
by \(a\). Interpolate by a smooth radial weight between \(a\) and
\(a_K[A_0]\), retaining \(a\) on \(|w|\le r/2\) and taking exactly
\(a_K[A_0]\) on \(|w|\ge3r/4\). Call this multiplier \(\widetilde a\).
It admits the evolution of \S\ref{core:sm} since it inherits the
constant small mark value and bounded phase derivatives.

\paragraph{Cost of retaining the larger marks.}\label{shape:list}
Compare the two reversed laws starting at the same point, with
common cutoff \(0<e<r/2\). On a fixed list the states agree when
the two densities are evaluated. The ratios of factors for small
marks are one, while every other ratio is at most \(K\). The
difference of total rates on the same history is bounded in
absolute value by
\[
 L=K\int_{|w|>r/2}\nu_p(w)\,dw .
\]
The survival factors and mark products therefore give the density
ratio (new over old) at most \(\exp(LT_0)K^{N}\), where \(N\) counts
marks above \(r/2\). Under the old law, writing \(N_u\) for that
count through elapsed time \(u\), compensation for the change
\((K^2-1)K^{2N_{u-}}\) gives
\[
 \mathbb E K^{2N_u}
 \le 1+L(K^2-1)\int_0^u\mathbb E K^{2N_b}\,db
 \le \exp(L(K^2-1)u).
\]
At fixed \(e\) all these expectations and iterations are justified
by the factorial bound on the total list length, also after
multiplication by \(K\) to twice that length. The final bound is
independent of \(e\). Cauchy--Schwarz now bounds the new expectation
of either payoff \(Z=\psi(X_{T_0})\) or \(1-\psi(X_{T_0})\) by
\[
 \exp\big(LT_0+L(K^2-1)T_0/2\big)
       \big(\mathbb E_{\rm old} Z\big)^{1/2},
\]
using \(Z^2\le Z\). Passing separately to each smooth evolution as
\(e\downarrow0\) is valid by \S\ref{core:sm}. The deficit from gap
one equals the sum of the two nonnegative deficits, one at each
start. With \(L,K,T_0\) fixed before the choice of the original
gap, both can thus be made small enough to leave a gap greater
than \(0.98\) for \(\widetilde a\).

\paragraph{Smoothing the change.}\label{shape:smoothing}
The difference \((\widetilde a-1)/(K-1)-A_0\) is supported on the
slab in \(|w|\le3r/4\), where \(A_0=1/2\), and lies in
\([-1/2,1/2]\). Extend it by holding the slab endpoints constant
in time and then multiply by a smooth time cutoff supported strictly
inside \(I_c\) and equal to one near the slab. Also multiply by
smooth compact phase cutoffs tending locally to one and by even
mark cutoffs vanishing below a positive radius tending to zero and
equal to one above twice that radius. Take all cutoffs in \([0,1]\).
Convolve in all variables with smooth nonnegative unit bumps even
in the mark. Choose their radii tending to zero and smaller than
half each lower mark radius, the margin to the ends of \(I_c\)
and the margin to \(r\). The resulting smooth compact changes stay
in \([-1/2,1/2]\) where the background is \(1/2\), preserve evenness
and vanish off that region. By continuity on compact sets their
multipliers at the given \(\theta\) tend locally uniformly on the
slab away from mark zero to \(\widetilde a\). Lemma~\ref{shape:local}
gives one such change with gap greater than \(0.95\). Fix it as
\(D_{\rm loc}\). Lemma~\ref{shape:parameters} yields \eqref{shape:individual}
on a neighborhood with these fixed data and positions.
\end{proof}

\begin{lemma}\label{shape:cover}
For any nonempty compact \(F\subset\mathcal F_d\) with \(A_0,r,\sigma\)
as above there is a finite cover by nonempty compact sets \(F_i\)
with assigned colors \(c_i\) indexing the time intervals, changes \(D_i\), data \(\psi_i\) and
displacements \(y_i\). Sets of each one color are pairwise disjoint,
and \eqref{shape:individual} holds on each \(F_i\) for its own
\(A_0+D_i\). There is a common \(0<\ell<r\) below all the mark
supports of the changes.
\end{lemma}
\begin{proof}
At each parameter take the four changes from
Lemma~\ref{shape:extension}, intersect their four neighborhoods
and choose a finite subcover of \(F\) by these intersections.
Use a square grid in the \((p,K)\) plane fine enough that each
closed square meeting \(F\) intersects it in a set contained in
one member of the subcover. Otherwise, taking squares of diameters
tending to zero and a converging subsequence of points in their
intersections with \(F\), the limit belongs to an open member
eventually containing the entire square. Keep all nonempty closed
intersections, finitely many by boundedness. Color each square by
the two parities of its integer grid indices, assigning the four
pairs to the four colors. Distinct squares of the same color
are separated even on their boundaries. Choose the change, datum
and displacement of this color from the member selected for each
square. Finiteness and compact support away from zero yield \(\ell\).
\end{proof}

\subsection{Measuring the two parameters in velocity}\label{shape:measure}

Changes associated with different sets of one color must be selected
by a fixed function of the state. We next construct a function of
velocity alone which, under each parameter, gives the required
selection except for a small expected amount of time.

Choose nonzero smooth even functions \(0\le\phi_i\le1\) supported
in \(1/8<|w|<1/4\) for \(i=1\) and \(9/8<|w|<5/4\) for \(i=2\).
Fix \(\gamma=1/4\). For \(i,k\in\{1,2\}\) put
\[
 \begin{aligned}
 c_k(p)&=\int (1-\cos(2\pi k z_1))\nu_p(z)\,dz,\\
 j_{ik}(p)&=\int (1-\cos(2\pi k z_1))\phi_i(z)\nu_p(z)\,dz,\\
 b_{ik}(\theta)&=\frac{\gamma(K-1)j_{ik}(p)}{m_K c_k(p)},\qquad
 b(\theta)=(b_{11}(\theta),b_{21}(\theta)).
 \end{aligned}
\]
\begin{lemma}\label{shape:inject}
The \(b_{ik}\) are continuous with \(0<b_{ik}\le1/2\), and \(b\)
is injective on \(\Theta\). In particular disjoint compact sets of
parameters have positively separated images.
\end{lemma}
\begin{proof}
The quadratic bound for \(1-\cos\) near zero and boundedness at
infinity give finiteness and continuity on compact order intervals.
Each bump is positive on an open set, which cannot be contained
in the zero hyperplanes. Thus \(0<j_{ik}\le c_k\), and
\(\gamma(K-1)/m_K<1/2\). For \(p'>p\), \(j_{11}(p')\) is at least
\(4^{p'-p} j_{11}(p)\), and \(j_{21}(p')\) is at most
\((9/8)^{-(p'-p)}j_{21}(p)\). Hence \(b_{11}/b_{21}=j_{11}/j_{21}\)
determines \(p\), after which the strictly increasing
\((K-1)/m_K\) determines \(K\). Continuity and compactness give the
last assertion for nonempty sets.
\end{proof}

\begin{lemma}\label{shape:read}
Let \(J\subset\Theta\) be nonempty and compact. Given \(r_{\rm m}>0\),
\(\eta_b>0\) and \(\varepsilon>0\), there are a bottom radius
\(0<s_0<r_{\rm m}\), finitely many decreasing positive scales
\(\rho_j\) with labels \(\iota_j\in\{1,2\}\), and a smooth bounded
function \(B:\mathbb R^d\to\mathbb R^2\) with all derivatives bounded
such that the following holds. Prescribe on \(s_0<|w|<r_{\rm m}\)
the shape
\begin{equation}\label{shape:measurement-row}
 A(v,w)=\frac12-\gamma\sum_j
       \cos(2\pi v_1/\rho_j)\phi_{\iota_j}(w/\rho_j),
\end{equation}
with disjoint mark supports compactly inside this range.
For \(\theta\in J\), any reversed finite motion using this prescription
there, any Borel even multiplier in \([1,K]\) elsewhere, any constant
cutoff \(0<e\le s_0\), starting state and deterministic duration
\(0<\tau\le1\), one has
\begin{equation}\label{shape:time-bound}
 \mathbb E\int_0^\tau
 \mathbf 1_{\{|B(V_{u-})-b(\theta)|\ge \eta_b\}}\,du\le\varepsilon .
\end{equation}
Here the prescribed multiplier is \(a_K[A]\), and the rates include
\(\nu_p\) and the cutoff. The scales and \(B\) do not depend on the
actual parameter in \(J\).
\end{lemma}

\begin{proof}
Use \(N\) scales for each label, in a fixed order. Temporarily fix
\(N\) and \(\delta>0\). At scale \(j\) let
\[
 X_j(v)=\cos(2\pi v_1/\rho_j),\quad
 Z_{j,k}(v)=\cos(2\pi k v_1/\rho_j),\quad
 R_{j,k}=Z_{j,k}(1-b_{\iota_j k} X_j).
\]
The \(R_{j,k}\) are auxiliary functions at the given parameter.
We first arrange the estimates
\begin{equation}\label{shape:covariance}
 \left|\mathbb E\int_0^\tau
       P(V_{u-})R_{j,k}(V_{u-})\,du\right|\le\delta,\qquad
 P=1\ \text{or}\ P=R_{a,k}\ (a<j),\qquad k=1,2 .
\end{equation}

\paragraph{Action on one harmonic.}\label{shape:scale}
Write \(\mathcal L\) for the actual finite jump operator at a state
and time. With the ideal full multiplier
\(m_K-\gamma(K-1)X_j(v)\phi_{\iota_j}(w/\rho_j)\) and no cutoff,
the paired action on \(Z_{j,k}\) is
\(-m_K c_k(p)\rho_j^{-p}R_{j,k}\). Indeed the half second difference
is \(Z_{j,k}(v)(\cos(2\pi k w_1/\rho_j)-1)\), and the substitution
\(w=\rho_j z\) gives the stated coefficients. Choose \(M>10\) and
arrange that the enlarged annuli
\(\rho_j/M\le|w|\le M\rho_j\) are disjoint and lie strictly inside
\((s_0,r_{\rm m})\) in radius. On each, the actual multiplier is
the ideal one for that scale by \eqref{shape:measurement-row}.
Outside the annulus the difference of the bounded multipliers,
including omission below cutoff, gives the estimate
\begin{equation}\label{shape:harmonic-error}
 \left|\rho_j^p\mathcal L Z_{j,k}
              +m_K c_k(p)R_{j,k}\right|
 \le C_J\big(M^{-(2-p)}+M^{-p}\big).
\end{equation}
In fact the half second difference is bounded by
\(C\min(1,|w|^2/\rho_j^2)\). Scaling the inner integral up to
\(1/M\) gives a multiple of \(M^{-(2-p)}/(2-p)\), and scaling the
outer one beyond \(M\) gives \(M^{-p}/p\). Both denominators are
bounded away from zero on \(J\).

\paragraph{Products with earlier scales.}\label{shape:products}
For the functions \(P\) in \eqref{shape:covariance}, the sup norm
is at most \(3/2\) and the derivatives of each fixed earlier \(P\)
are bounded uniformly over \(J\). Expand
\[
 \begin{aligned}
 \mathcal L(PZ_{j,k})-P\mathcal L Z_{j,k}
  &=Z_{j,k}\mathcal L P\\
  &\quad+\int_{|w|>e}
   (P(v+w)-P(v))(Z_{j,k}(v+w)-Z_{j,k}(v))a(w)\nu_p(w)\,dw ,
 \end{aligned}
\]
where \(a(w)\) is the actual row at the given state. The first term
is bounded by \(C_{J,P}\) by evenness and the Hessian and range
bounds. After multiplication by \(\rho_j^p\), the integral is at most
in absolute value
\[
 C_{J,P}\int \min(1,\rho_j |z|)\min(1,|z|)\nu_p(z)\,dz .
\]
For \(\rho_j\le1\) the integrand is dominated by
\(|z|^{2-d-p_+}\) at zero and \(|z|^{-d-p_-}\) at infinity, where
\(p_-,p_+\) are the extreme orders on \(J\). On any fixed intermediate
annulus it tends uniformly to zero. Both scaled errors therefore
tend to zero uniformly over \(J\) for earlier scales fixed.

Compensation in \S\ref{core:law} says that the expected integral
of \(\mathcal L(PZ_{j,k})\) equals the expected endpoint difference,
since velocity is constant on flights. After scaling it is bounded
by \(2\|P\|_\infty\rho_j^p\). Combining these estimates with
\eqref{shape:harmonic-error} and dividing by \(m_K c_k(p)\), bounded
away from zero on \(J\), gives \eqref{shape:covariance} as follows.
First take \(M\) large enough for the harmonic errors, including
the factor \(3/2\), to cost at most \(\delta/2\) after division.
Then choose \(\rho_j\le1\) successively so small that each enlarged
annulus lies below the preceding ones and below \(r_{\rm m}\), and
the endpoint and product errors cost at most \(\delta/2\) for both
harmonics and all earlier choices of \(P\). Finally take \(s_0\)
strictly below the last enlarged annulus. These choices only used
bounds outside each enlarged annulus, so all estimates hold together.

\paragraph{Recovering the two components.}\label{shape:recovery}
Write \(X^{(i)},Y^{(i)},R^{(i)}_k\) for the averages of
\(X_j,X_j^2,R_{j,k}\) over the \(N\) scales with label \(i\).
By expanding the square and using \eqref{shape:covariance} for
all pairs of distinct scales,
\[
 \mathbb E\int_0^\tau |R^{(i)}_k(V_{u-})|^2\,du
 \le\frac{9}{4N}+\delta .
\]
Indeed each of the \(N\) diagonal terms costs at most \(9/4\),
and each of the \(N(N-1)\) ordered off-diagonal terms at most
\(\delta\) in absolute expectation after integration. Pointwise,
\[
 X^{(i)}-b_{i1} Y^{(i)}=R^{(i)}_1,\qquad
 2Y^{(i)}-1\ge -1/2-|R^{(i)}_2|.
\]
The second inequality uses \(Z_{j,2}=2X_j^2-1\) and
\(|Z_{j,2}-R_{j,2}|\le1/2\). Thus \(|R^{(i)}_2|\le1/4\) implies
\(Y^{(i)}\ge1/8\). Choose a smooth scalar function \(h_*\) equal
to \(1/y\) on \([1/8,1]\) and zero near zero, using a smooth cutoff.
Set \(B_i=X^{(i)}h_*(Y^{(i)})\). These components have bounded
derivatives of every order for the fixed scales and contain no
parameter. If also \(|R^{(i)}_1|\le \eta_b/20\) then
\(|B_i-b_{i1}|\le 2\eta_b/5\). If both pairs of bounds hold, the vector
error is strictly smaller than \(\eta_b\). The expected time of the
exception is at most
\[
 2\big(16+400/\eta_b^2\big)\left(9/(4N)+\delta\right)
\]
by the square estimates and summing the four indicator bounds.
Choose \(N\) sufficiently large and then \(\delta\) sufficiently
small before arranging the scales. This proves \eqref{shape:time-bound}.
\end{proof}

\subsection{Combining the modifications}\label{shape:assembly}

\begin{lemma}\label{shape:finite}
Fix \(A_0,r\) as in Lemma~\ref{shape:extension}, a nonempty compact
\(F\subset\mathcal F_d\) and \(0<\sigma<1/4\).
There are a finite background \(A_1\), differing from \(A_0\) only
on a compact range of radii in \((0,r)\), and a number
\(0<\delta_*<r\) with the following property. For each
\((p,K)\in F\) there is one \(f\) in \([0,1]\) with
\[
 f(t_c+T_0,0,0)-f(t_c+T_0,y,0)>0.8,\qquad 0<|y|<\sigma
\]
for some \(c\in\{0,1,2,3\}\). For every shape \(A'\) agreeing with
\(A_1\) at \(|w|\ge\delta_*\), this same \(f\) is admissible with
multiplier \(a_K[A']\) and a source of norm at most
\(1+\|\chi'\|_\infty/T_0\), where \(\chi\) is a fixed smooth
function in \([0,1]\) supported in a compact subset of \((0,3/2)\)
with \(\chi(1)=1\).
\end{lemma}
\begin{proof}
Use the sets and data of Lemma~\ref{shape:cover}. Take \(J=F\)
and let \(p_+\) be its largest order. For each color, choose smooth
functions \(W_i:\mathbb R^2\to[0,1]\) with disjoint supports within
that color, equal to one near their respective \(b(F_i)\).
This is possible by Lemma~\ref{shape:inject}. For example take the
indicators of small open neighborhoods with disjoint closures and
smooth by nonnegative unit bumps of radius smaller than half the
available margins. With finitely many sets and colors one number
\(\eta_b>0\) works so that \(W_i(B)=1\) whenever
\(\operatorname{dist}(B,b(F_i))<\eta_b\).

\paragraph{The new shape.}\label{shape:selection}
Take \(0<r_{\rm m}<\ell/2\) and \(\varepsilon>0\), both to be fixed
below. Use Lemma~\ref{shape:read} on \(J\) with these numbers and
\(\eta_b\), and form
\begin{equation}\label{shape:assembled}
 A_1(t,x,v,w)=A_0(t,x,v,w)+\sum_i W_i(B(v))D_i(t,x,v,w)
 -\gamma\sum_j\cos(2\pi v_1/\rho_j)\phi_{\iota_j}(w/\rho_j).
\end{equation}
At any time the first sum uses at most one color since its intervals
are disjoint. Within a color at most one weight is nonzero at a
velocity, so that sum gives a convex interpolation between \(A_0\)
and one \(A_0+D_i\). The second sum is on strictly smaller marks
and changes \(1/2\) by at most \(\gamma\), by disjoint supports.
The prescription \eqref{shape:measurement-row} holds everywhere
on its specified mark range. Thus \(A_1\) is even, is in \([0,1]\)
and is a finite background since each summand has bounded derivatives
at these fixed scales and the changes have a compact range of
radii in \((0,r)\).

\paragraph{Gap retained for each set.}\label{shape:comparison}
Fix \(\theta\in F_i\), write \(c=c_i\), and let \(u_i\) denote the
evolution for \(A_0+D_i\) from \(\psi_i\) at \(t_c\). By
Lemma~\ref{shape:parameters} there is a finite common bound \(H_0\)
for their velocity Hessians on the observation slabs over the
finitely many \(i\) and all of \(J\), independent of \(r_{\rm m}\)
and \(\varepsilon\). Integrate \(u_i\) along the reversed finite
motion for \(A_1\) from either observation in \eqref{shape:individual}
with \(0<e<s_0\). As in Lemma~\ref{shape:local} the cutoff omission
costs at most \(C_J H_0 e^{2-p_+}\). The difference on marks of
radius below \(r_{\rm m}\) costs at most
\(C_J H_0 r_{\rm m}^{2-p_+}\) by evenness and the paired Taylor
bound. The remaining discrepancy is on \(|w|>\ell\) and is zero if
\(W_i(B(v))=1\), because no other color enters this observation
slab. Otherwise its absolute action on \(u_i\) is at most
\[
 C_J\ell^{-2}\quad\text{by}\quad
 \int_{|w|>\ell}\nu_p(w)\,dw
 =|\mathbb S^{d-1}|\,\ell^{-p}/p,\qquad 0<\ell<1 .
\]
By the common margin \(\eta_b\) and \eqref{shape:time-bound}, the expected
duration of the exception is at most \(\varepsilon\). The constants
here depend only on \(d,J\), apart from the displayed quantities.
Choose \(r_{\rm m},\varepsilon\) before the measurement construction
so that
\[
 C_J H_0 r_{\rm m}^{2-p_+}<0.02,\qquad
 C_J\ell^{-2}\varepsilon<0.02 .
\]
For the now fixed \(A_1\), sending \(e\downarrow0\) recovers its
evolution by \S\ref{core:sm}. The two evolved values differ from
the corresponding values for \(A_0+D_i\) by at most \(0.04\) each.
Equation~\eqref{shape:individual} leaves a gap exceeding \(0.8\).

\paragraph{A common source bound after later changes.}\label{shape:protect}
For this same parameter and datum evolve with \(A_1\) on
\([t_c,t_c+3T_0/2]\), writing the result as \(u\). Uniqueness in
\S\ref{core:sm} gives the same values up to the observation time.
Define
\[
 f(t,x,v)=\chi((t-t_c)/T_0)\,u(t,x,v)
\]
on the longer slab and zero elsewhere. It is identically zero
near the slab endpoints and retains the gap. With \(A_1\) its
source is \(\chi'((t-t_c)/T_0)u/T_0\) on the slab and zero off it.
The velocity Hessians of the resulting \(f\)'s have a finite bound
\(H_1\) uniform over \(J\) and the finitely many data by
Lemma~\ref{shape:parameters}, now applied after \eqref{shape:assembled}
has been fixed. Choose \(0<\delta_*<s_0\) so that
\(C_J H_1\delta_*^{2-p_+}\le1\). If \(A'\) agrees with \(A_1\) for
\(|w|\ge\delta_*\), the exact new source is the old source plus
\[
 (L_p^{a_K[A_1]}-L_p^{a_K[A']})f .
\]
The paired Taylor bound gives this extra term absolute value at
most \(C_J H_1\delta_*^{2-p_+}\), by integrating \(|w|^2\nu_p(w)\)
over the changed ball and using the uniform multiplier bound on
\(J\). Both principal values exist pointwise, with ordinary Lebesgue
truncations, by the Hessian and range bounds. Thus the asserted
source bound holds independently of any later changes in this
ball. The construction applies to each parameter by choosing any
cover member containing it.
\end{proof}

\subsection{Exhaustion of the failure set}\label{shape:exhaust}

\begin{theorem}\label{shape:universal}
For every \(d\) there is one shape \(A_d\) for which, simultaneously
at every \((p,K)\in\Theta\), the estimate \(H\) with just the
multiplier \(1+(K-1)A_d\) holds exactly when \(K<K_d(p/2)\).
At each failing parameter there is a sequence of spatial gaps
exceeding \(0.8\) at a fixed time in \((1/2,1)\), velocity zero,
and distances tending to zero, with uniformly bounded data.
\end{theorem}
\begin{proof}
For integers \(n\ge1\) let
\[
 F_n=\mathcal F_d\cap
 \left([1/(n+2),\,2-1/(n+2)]\times
       [1+1/(n+2),\, n+2]\right).
\]
These sets are compact by relative closedness, increase, and cover
\(\mathcal F_d\). Begin with the constant shape \(1/2\). Before
step \(n\), choose \(0<r_n<2^{-n}\) below every previous
\(\delta_*\) and small enough that the current finite background
equals \(1/2\) for \(0<|w|\le r_n\). At a nonempty \(F_n\) apply
Lemma~\ref{shape:finite} with \(r=r_n\) and \(\sigma=2^{-n-3}\)
and retain its new background and protection radius \(\delta_*\).
For an empty \(F_n\) leave the background unchanged. Each step
uses only finitely many choices. On any compact part of the shape
domain all sufficiently late changes vanish in a neighborhood,
since the mark is bounded away from zero there. Thus the limit
\(A_d\) is smooth on the required domain, even, and in \([0,1]\).
No limit of derivatives at mark zero is needed.

\paragraph{Application to a single multiplier.}\label{shape:criterion}
At each \(\theta\in\mathcal F_d\) every sufficiently late step
contains \(\theta\). Its function \(f_n\) still works with \(A_d\)
because all subsequent changes are below its protection radius.
The data norm is at most \(2+\|\chi'\|_\infty/T_0\). The two points
are in \(U\), their distance lies in \((0,2^{-n-3})\), and the gap
exceeds \(0.8\). Passing to one color occurring infinitely often
fixes the observation time as well as the velocity. Hence no
positive exponent with a finite constant can hold even for this
one multiplier. Conversely outside \(\mathcal F_d\) the unrestricted
estimate applies to \(a_K[A_d]\). Proposition~\ref{ratio:threshold}
identifies the criterion, including a finite endpoint.
\end{proof}

\section{Dimension and the two intervals}\label{core:combine}
\begin{lemma}\label{core:lift}
For $s\in(0,1)$ and integers $m,d\ge1$, $K_{d+m}(s)\le K_d(s)$.
\end{lemma}
\begin{proof}
For every finite $K\ge K_d(s)$ take the homogeneous witnesses of
Corollary~\ref{ratio:tests} at $(1,K)$. The claim is automatic when the right side is infinite. Extend the solution by ignoring the last $m$ position and velocity coordinates. The domains project into the corresponding lower-dimensional domains and appending zeros preserves the witnessing distances. With increment $(w,z)\in\R^d\times\R^m$, put
\[
 C=\int_{\R^m}(1+|y|^2)^{-(d+m+p)/2}dy,\qquad
 d\pi(y)=C^{-1}(1+|y|^2)^{-(d+m+p)/2}dy .
\]
Here $0<C<\infty$ by radial comparison and $\pi$ has mass one. Use the old multiplier at the projected state and increment $w$, divided by $C$, choosing $1/C$ when $w=0$. The result is Borel, even and in $[1/C,K/C]$.

At a fixed state write $I(u)$ for the old integral truncated at $u$ and $I(0)$ for its given limit. In the new integral truncated at radius $\eta>0$ make the substitution $z=|w|y$ off $w=0$. The Jacobian $|w|^m$ cancels the extra power of $|w|$, giving
\[
 \int I\!\left(\eta/\sqrt{1+|y|^2}\right)d\pi(y).
\]
The full positive cutoff makes the integral absolutely convergent. Its difference from $I(0)$ is at most $\sup_{0<u\le\eta}|I(u)-I(0)|\to0$. Transport is unchanged. Thus the same gaps defeat the estimate in dimension $d+m$ at the same ratio, and Proposition~\ref{ratio:threshold} gives the conclusion, including the finite endpoint.
\end{proof}

\begin{corollary}\label{core:edges}
Define
\[
 L_1=(7+\sqrt{217})/28,\quad L_d=5/6\ (d\ge2),\qquad
 U_d=\left(1+\frac{2^{-27}}{d^2\log 2}\right)^{-1}.
\]
Then $K_d(s)$ is finite for $0<s<L_d$ and infinite for $U_d\le s<1$. The numbers
\[
 s_-(d)=\inf\{s\in(0,1):K_d(s)=\infty\},\quad
 s_+(d)=\sup\{s\in(0,1):K_d(s)<\infty\}
\]
are nondecreasing in $d$ and satisfy $L_d\le s_-(d)\le s_+(d)\le U_d$.
\end{corollary}
\begin{proof}
Proposition~\ref{low:result} gives failure at some fixed finite ratio in dimensions one and two throughout the stated open intervals. Apply Proposition~\ref{ratio:threshold} and Lemma~\ref{core:lift} to obtain the first claim in all dimensions. Theorem~\ref{high:main} gives the second, since the estimate there holds at every finite pair. Thus both sets are nonempty. If the upper edge were smaller than the lower edge, a point strictly between them would belong to neither set. This proves the inequalities. By the lemma, increasing dimension can only shrink the set defining the infimum and enlarge the set defining the supremum.
\end{proof}
The conclusions leave open whether these two order edges coincide. The ratio criterion includes every \emph{finite ratio} endpoint on the failure side.

\appendix
\section{Elementary analytic facts}\label{ap:elementary}
\paragraph{Compact sets.} We spell out the conventions behind repeated calculations. A sequence in a bounded Euclidean cube has a convergent subsequence by successive bisection, retaining a subcube with infinitely many terms, and completeness coordinate by coordinate. A closed subset therefore contains the limits needed for extrema of continuous functions by testing a sequence approaching the supremum. Uniform continuity follows by applying the same argument to a pair of sequences with distances tending to zero. A cover by relative opens has a finite subcover by bisecting a box without one and contradicting openness at the common limit. This also applies in the closed relative topology at top time.

\paragraph{Calculus and inequalities.} The real derivative product and chain rules follow by inserting the linear part plus little-oh of the increment in a product or composition. Continuous partials give this expansion by telescoping along the coordinates. Indeed for one variable subtract the chord from a function continuous on a closed segment and differentiable inside. Unless the difference is constant it has an interior extremum of derivative zero, giving the mean value formula. A continuous derivative therefore integrates to the increment by uniform approximation on subintervals. Conversely the segment integral of a continuous function has that derivative by continuity of the averages. Iteration gives the integral Taylor remainder, with the order $k$ derivative bounded by $M$ contributing at most \(M|h|^k/k!\) at order $k$. Local applications to exponential, logarithm and trigonometric functions use their real power series or the inverse relation, with termwise derivatives by uniform convergence of the differentiated series on compact subintervals and the segment integral. The same integral identity proves passage of phase derivatives to a locally uniform limit when the derivatives converge locally uniformly. Differentiation inside integrals below uses integrable bounds on the difference quotients and dominated convergence. A tangent bound for a convex differentiable function follows from monotonicity of its derivative on segments. Integrating the bound at the mean gives the convex-mean inequality, with the reversed sign for concavity. The square inequality for a product integral follows by nonnegativity of the integral of the square of every real linear combination. In particular the square of the mean is bounded by the mean square for a probability. Comparison of a nonnegative variable to its threshold times the indicator bounds tail probabilities. A summable sequence of such probabilities bounds the probability of infinitely many events by each tail sum and thus by zero.

\paragraph{Changes of variables and completion.} Translations, permutations and diagonal dilations act on box volume with their usual factors. Extension to nonnegative Borel integrals follows by the rectangle argument of Section~\ref{core:int} after finite exhaustion. Shears have unit factor by one-dimensional translation in the iterated integrals. Gaussian elimination, by choosing a nonzero pivot at each step of an invertible map, then gives the absolute determinant rule for every invertible linear change, hence orthogonal invariance. Any exceptional Lebesgue null set in a completed section can be covered by a Borel null set. Indeed a Lebesgue measurable set agrees with a Borel set off a subset of a Borel null set by the definition of completion. Use a countable union for all rational sublevel sets of a function. No change is made at exceptional equation points. All finite and countable mixtures are integrations, with nonnegative parts handled first. For an integrable bound use the two signs separately. In particular the partial integrals needed for laws depending on histories follow by the measurable-kernel argument in Section~\ref{core:int}.

\paragraph{Measurable spectral coordinates.} A real symmetric matrix attains the maximum of its quadratic form on the unit sphere. Differentiation in each orthogonal direction there gives an eigenvector and its perpendicular space is invariant by symmetry. Induction gives an orthonormal eigenbasis, including in repeated eigenspaces. Positive definite matrices have their unique positive square roots by taking scalar roots in this basis, since any positive square root commutes with the matrix and restricts on each eigenspace to a positive matrix with scalar square. Eigenvalues in decreasing order are continuous. In fact the $j$-th is the maximum over $j$-dimensional subspaces of the minimum Rayleigh quotient there, by testing the first j eigenvectors and intersecting each subspace with the span of the last \(n-j+1\). A perturbation of operator norm $h$ changes all the quotients by at most $h$. Borel eigenvectors can be chosen by splitting according to multiplicities, forming each spectral projection by the product of the factors \((A-\mu I)/(\lambda-\mu)\) over distinct other eigenvalues \(\mu\), and orthonormalizing the first linearly independent projected coordinate vectors in order. This argument also makes the square root and inverse measurable when used below.

\medskip
\noindent\textbf{AI disclosure.}
Under the author's direction, AI developed the mathematical arguments,
conducted exploratory numerical experiments, drafted the manuscript and
performed internal proof checks. The proofs do not rely on numerical experiments.

\begin{thebibliography}{9}
\bibitem{AIM}
AIM, \emph{H\"older regularity for nondivergence kinetic jump equations},
\href{https://github.com/MColbrook/AIM/blob/b2ec0fac559f532fc0ed04fce81deea0ce07c68b/problems/365-fractional-kinetic-krylov-safonov.md}{Problem 365}.

\bibitem{HZlocal}
Z.~Hao and X.~Zhang, \emph{Harnack estimates for nondivergence kinetic equations},
\href{https://arxiv.org/abs/2609.15534v1}{arXiv:2609.15534v1} (2026).

\bibitem{HZjump}
Z.~Hao and X.~Zhang, \emph{Krylov estimates for kinetic pure-jump It\^o processes},
\href{https://arxiv.org/abs/2612.43369v1}{arXiv:2612.43369v1} (2026).

\bibitem{IS}
C.~Imbert and L.~Silvestre,
\emph{The weak Harnack inequality for the Boltzmann equation without cut-off},
J. Eur. Math. Soc. \textbf{22} (2020), 507--592.
Numbering as in \href{https://arxiv.org/abs/1608.07571}{arXiv:1608.07571}.

\bibitem{Jin}
K.~Jin, \emph{A counterexample to Silvestre's nonlocal kinetic
Krylov--Safonov conjecture},
\href{https://yuiyuiui.github.io/AI4MResearch/papers/nonlocal-kinetic-krylov-safonov/}{preprint} (2026).

\bibitem{Sil}
L.~Silvestre, \emph{Regularity estimates and open problems in kinetic
equations}, \href{https://arxiv.org/abs/2204.06401}{arXiv:2204.06401} (2022).

\bibitem{Tao}
T.~Tao, \emph{An Introduction to Measure Theory},
Graduate Studies in Mathematics \textbf{126}, American Mathematical Society, 2011.
Theorem numbers refer to the
\href{https://terrytao.wordpress.com/wp-content/uploads/2012/12/gsm-126-tao5-measure-book.pdf}{author's online version}.
\end{thebibliography}
\end{document}